\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,bm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={Quantum Jacobi transforms from a constant number of Fourier transforms}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}                  % imaginary unit
\newcommand{\Oh}{O}
\newcommand{\FT}{\mathcal F}                  % matrix of the quantum Fourier transform
\newcommand{\Rect}{\mathcal R}                % closed rectangle of parameters
\newcommand{\Ell}{\mathcal E}                 % ellipse with foci -1 and 1
\newcommand{\absnorm}[1]{\big\||#1|\big\|}    % norm of the matrix of the absolute values
\newcommand{\Udeg}{U_{\mathrm{deg}}}          % flow of the polynomials (acts on the degree)
\newcommand{\Unode}{U_{\mathrm{node}}}        % flow of the nodes
\newcommand{\Gdeg}{G_{\mathrm{deg}}}          % generators of the two flows
\newcommand{\Gnode}{G_{\mathrm{node}}}
\newcommand{\Rdeg}{R_{\mathrm{deg}}}          % remainders of the two generators
\newcommand{\Rnode}{R_{\mathrm{node}}}
\newcommand{\Ideg}{I_{\mathrm{deg}}}          % lengths of the two flows along a path
\newcommand{\Inode}{I_{\mathrm{node}}}

\makeatletter\renewcommand{\@fnsymbol}[1]{}\makeatother % no sign for the footnote on the first page
\title{\vspace{-2.6em}Quantum Jacobi transforms\\ from a constant number of Fourier transforms\thanks{\hspace{-1.8em}The Lean code for our results is available at \href{https://github.com/MyEntangled/quantum-jacobi-transform}{\nolinkurl{github.com/MyEntangled/quantum-jacobi-transform}}.}}
\author{Trong Duong, Norbert Hosters\\[2pt] {\small Chair for Computational Analysis of Technical Systems, RWTH Aachen University,}\\ {\small Schinkelstrasse 2, 52062 Aachen, Germany}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The Jacobi transform takes the values of a function at the Gauss nodes to its coefficients in a basis of Jacobi polynomials. For a few special parameters, it is a cosine or sine transform, and it costs as much as a Fourier transform. For general parameter values, however, the transform is less straightforward to compute because the Gauss nodes do not have explicit closed-form expressions. In this work, we prove that, at a fixed error, every Jacobi transform costs only a constant factor more than a Fourier transform. For all real parameters $\alpha,\beta>-1$, our circuit for $N=2^n$ nodes consists of a constant number of quantum Fourier transforms on $n+1$ qubits and $O(n)$ further gates. The number of Fourier transforms is independent of both $n$ and the approximation error. Using the standard approximate quantum Fourier transform yields a gate complexity of $O(n\log n)$, while a recent measurement-adaptive construction achieves an optimal $O(n)$ operations. The key idea is to interpret the polynomials as oscillatory waves. Away from the endpoints of the interval, the parameters affect only the phase, whose shift factorizes into degree- and node-dependent factors, allowing a single Fourier transform to handle all degrees simultaneously. Endpoint entries are corrected using an $n$-independent-size lookup table. We also investigate optimal paths in parameter space from the cosine to the target transform. In our tests, straight-line paths are nearly optimal for most parameters, yet the direct construction requires substantially fewer Fourier transforms than the path-based constructions that we consider.
\end{abstract}

\section{Introduction}\label{sec:intro}

Many problems become simple in the right basis. For functions on a circle, this basis consists of plane waves, and we can change to it with the quantum Fourier transform~\cite{Sho94,Cop94}. For functions on an interval, the natural bases consist of orthogonal polynomials. The Jacobi polynomials are the most general classical family of this kind. They are orthogonal with respect to the weight $(1-x)^\alpha(1+x)^\beta$ on $[-1,1]$, so each of the two real parameters $\alpha$ and $\beta$ belongs to one end of the interval. The Legendre, Chebyshev and ultraspherical polynomials are special cases. Such a change of basis is a central step in quantum spectral methods~\cite{CL20,DH26}, in quantum models for data~\cite{WPWEK23}, and in quantum transforms for the sphere and for groups~\cite{HIJ26,PSBC26,SH26}.

The Jacobi transform is the exact discrete version of this change of basis. We evaluate a function at the $N=2^n$ Gauss nodes, which are the zeros of the polynomial of degree $N$. With the right weights, the map from the samples to the coefficients is an orthogonal $N\times N$ matrix. For $\alpha=\beta=-\frac12$, the polynomials are cosines, and the nodes are uniform in the angle. The Jacobi transform is then a cosine transform, which costs as much as one Fourier transform on $n+1$ qubits~\cite{KR01}. For general parameters, we lose both of these properties. The polynomials are not cosines, so it is not clear how a Fourier transform can help. The nodes have no closed formula, so it is not even clear how we can compute them inside a circuit.

Several recent works contain quantum circuits for orthogonal polynomials. For the Hermite and Kravchuk polynomials and for several related families, there are circuits for samples on a uniform grid, and the number of gates is polynomial in $n$~\cite{JISBJ25,GKL26,GK26b,PSHC26}. The Hahn polynomials are closer to our problem. They are orthogonal on a finite uniform grid, and when this grid becomes finer, they turn into the Jacobi polynomials. So one can obtain a Jacobi transform from a Hahn transform~\cite{PSHC26}. For the Hahn transform, several groups recently found circuits with a polynomial number of gates~\cite{SB26,SH26,GK26a}. Two of these works contain Jacobi transforms for all real parameters~\cite{SH26,GK26a}. However, the grid then has many more points than there are degrees.

On the Gauss nodes, the number of samples is equal to the number of coefficients, and less is known. For the Hermite polynomials, there is a circuit in which the number of gates grows like $N$, up to logarithmic factors~\cite{MZ26}. For the Jacobi polynomials with $\alpha=\beta=m-\frac12$ and an integer $m\ge2$, there is a circuit in which this number is polynomial in $n$~\cite{DH26}. For general parameters, it was an open problem whether such a circuit exists~\cite{SH26,GK26a}. Moreover, all explicit counts for these Jacobi transforms grow much faster than the count for a Fourier transform (\cref{tab:routes}). We ask a stronger question:
\[
\text{\emph{Does a Jacobi transform cost more than a Fourier transform?}}
\]

In this work, we prove that it does not, up to a constant factor. For all real parameters $\alpha,\beta>-1$, we construct a circuit that contains a constant number of Fourier transforms on $n+1$ qubits (\cref{thm:main}). This number depends only on $\alpha$ and $\beta$. It does not grow with $n$, and it does not grow when we ask for a smaller error. At a fixed error, there are only $\Oh(n)$ further gates. With the standard approximate Fourier transform~\cite{Cop94,CW00}, this gives $\Oh(n\log n)$ gates. The Fourier transform is only a building block, so we can also insert a more recent circuit for it~\cite{KMPS26,MEB26}. With the circuit of linear size from Ref.~\cite{MEB26}, we need only $\Oh(n)$ operations. We also prove that no circuit can have a better dependence on $n$. We do not assume an oracle for the nodes, because we compute everything that we need inside the circuit from a small table.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_overview.pdf}
\caption{\textbf{From a cosine transform to every Jacobi transform.} \textbf{(a) Go there in one step.} The cosine transform belongs to one point in the plane of the parameters. We reach every other point in a single step. If we follow a path in many small steps (dotted line), then our circuits contain many more Fourier transforms. \textbf{(b) Shift the phase.} Away from the ends of the interval, a Jacobi polynomial (blue) is a cosine wave with a shifted phase. The dashed line is the cosine of the same degree without the shift. The shift at the degree $k$ and the node $j$ is a product of two numbers $a_k$ and $b_j$. Near the ends (shaded), we need a correction. \textbf{(c) Correct the ends.} We show the size of the entries that remain when we subtract the shifted waves from the transform. They are large only near the ends of the interval and for small degrees. \textbf{(d) Use one Fourier transform.} We apply the factors $b_j$ of the phase before the Fourier transform and the factors $a_k$ after it. In a second branch, we add the correction for the ends. The complete circuit repeats these steps a constant number of times.}
\label{fig:overview}
\end{figure}

The idea is to view the polynomials as waves. Away from the ends of the interval, a Jacobi polynomial oscillates like the cosine of the same degree, but the phase of the oscillation is shifted (\cref{fig:overview}b). The Gauss nodes are shifted as well. At first glance, we therefore need a different correction for each entry of the matrix. However, the two shifts fit together. At the degree $k$ and the node $j$, the total shift of the phase is a product $a_kb_j$, in which the first number depends only on the degree and the second one depends only on the node. So we can apply one factor before the Fourier transform and the other one after it. A single Fourier transform is then enough for the waves of all degrees.

Near the ends of the interval, the polynomials are not waves, and we have to correct the entries of the matrix. We prove that this correction matters only where a wave has made just a few oscillations between the end and the node (\cref{fig:overview}c). So the size of the whole correction does not grow with $n$, and we can add it entry by entry. The entries follow from a table whose size does not depend on $n$. The exact positions of the nodes matter only here, and we need them with a precision that depends on the error but not on $n$.

Together, the two parts give a circuit with one Fourier transform. This circuit gives the correct result only with a certain probability. However, the probability is the same for every input, because the Jacobi transform is orthogonal, and we know its value in advance. A fixed number of rounds of amplitude amplification then removes the failures exactly~\cite{BCCKS14,GSLW19}. For this reason, the number of Fourier transforms does not depend on the error. The error enters only through the precision of the numbers inside the circuit.

In fast classical algorithms for expansions in Jacobi polynomials, one uses similar facts. The polynomials are close to waves, and the Gauss nodes are close to a uniform grid~\cite{HT16,Sle18,BY20}. However, the number of operations on a classical computer is at least of the order of $N$, because there are $N$ numbers in the input. In a quantum circuit, we aim for a number of gates of the order of $\log N$. So we cannot treat all nodes near the ends one by one, and we need bounds that hold uniformly in $N$ up to the first and the last node. There are also quantum algorithms for Fourier transforms at nodes that are not uniform~\cite{AKY26,GK26c}. There, the basis consists of waves or cosines, and the transform is in general not unitary. In our case, both the basis and the nodes differ from those of the Fourier transform, but together, they give an orthogonal matrix.

There is another natural way that starts from the cosine transform. We can move the parameters along a path from $(-\frac12,-\frac12)$ to $(\alpha,\beta)$ and describe the change of the transform by time evolutions. This idea is known for the Hahn transform~\cite{SB26,SH26,GK26a}. There, the grid does not depend on the parameters, so one evolution is enough. We extend this idea to the Jacobi transform on the Gauss nodes. These nodes move with the parameters, so we need a second evolution for them. We ask which path is the best one. The length of a path is mainly determined by the parameter that is farther away from $-\frac12$, and for most of the targets that we tested, the straight line is almost as short as the best path. However, our circuits along a path contain many more Fourier transforms than the single step. The cost of these circuits is roughly proportional to the total change of the phase along the path. If we apply the same phase at once, then it lowers the amplitude of the result by a factor that grows at most like the square root of the phase. We make this comparison only for the method of simulation that we choose. We do not exclude that other circuits along a path contain fewer Fourier transforms than ours.

These results give a simple picture. Away from the ends of the interval, the parameters change only the phase of a wave, and one Fourier transform is enough for this change. Everything else happens near the ends, and a small table is enough to describe it.

Our result has three limits. We count the Fourier transforms exactly, but for the further gates, we prove only the order of their number. The number of Fourier transforms grows when a parameter becomes large, and we know its value for a given target only from a numerical calculation. Finally, the linear count depends on the Fourier transform of Ref.~\cite{MEB26}, whose circuit contains measurements.

In \cref{sec:setting}, we describe the setting and state the results. \cref{sec:waves} contains the main construction. There, we write the polynomials as waves, we split the transform into two parts, and we determine the number of Fourier transforms. We construct the circuit in \cref{sec:circuit}. In \cref{sec:path}, we study an alternative construction, in which the parameters follow a path, and we compare it with the single step. We check the circuit numerically in \cref{sec:numerics}. The appendices contain all proofs.

\section{Setting and results}\label{sec:setting}

\paragraph{The transform.} Let $\alpha,\beta>-1$, and let $w(x)=(1-x)^\alpha(1+x)^\beta$ on $[-1,1]$. We write $p_0,p_1,\dots$ for the orthonormal polynomials of this weight, where $p_k$ has degree $k$ and a positive leading coefficient. The Gauss nodes $x_0>x_1>\dots>x_{N-1}$ are the zeros of $p_N$. We write $x_j=\cos\theta_j$, so the angles $0<\theta_0<\dots<\theta_{N-1}<\pi$ increase with the label $j$. The Gauss weights $\lambda_j>0$ are the numbers for which $\sum_j\lambda_jf(x_j)=\int_{-1}^1f(x)w(x)\,\dd x$ holds for every polynomial $f$ of degree at most $2N-1$. The Jacobi transform is the $N\times N$ matrix
\begin{equation}\label{eq:transform}
V_{kj}(\alpha,\beta)=\sqrt{\lambda_j}\;p_k(x_j),\qquad 0\le k,j\le N-1 .
\end{equation}
It is orthogonal, because the products $p_kp_l$ have degree at most $2N-2$. Let $f$ be a polynomial of degree below $N$. If the input amplitudes are $\sqrt{\lambda_j}\,f(x_j)$, then the output amplitudes are the coefficients of $f$ in the basis $p_0,\dots,p_{N-1}$. We take $N=2^n$ and use a register of $n$ qubits. At the input, it contains the label $j$ of the node, and at the output, it contains the degree $k$.

\paragraph{The cost.} We count single-qubit gates, CNOT gates and Toffoli gates. A circuit implements $V$ with error $\eps$ if the block in which all ancillas start and end in $|0\rangle$ differs from $V$ by at most $\eps$ in operator norm. We compute numbers that depend only on $\alpha$, $\beta$, $N$ and $\eps$ classically in advance. By a Fourier transform on $n+1$ qubits, we mean the quantum Fourier transform with the matrix
\begin{equation}\label{eq:FT}
\FT_{\kappa j}=\frac1{\sqrt{2N}}\,e^{2\pi\ii\kappa j/2N},\qquad0\le\kappa,j<2N .
\end{equation}

\begin{samepage}
\begin{theorem}[Jacobi transforms from a constant number of Fourier transforms]\label{thm:main}
Let $\alpha,\beta>-1$ be real. There are constants $M$ and $C$ that depend only on $\alpha$ and $\beta$ such that the following holds for every $N=2^n\ge4$ and $0<\eps\le\frac14$. The Jacobi transform $V(\alpha,\beta)$ on the $N$ Gauss nodes has a circuit with error $\eps$ that consists of
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,topsep=2pt,itemsep=1pt]
\item $M$ Fourier transforms on $n+1$ qubits or their inverses, and
\item at most $C\big(n+\log^3\frac1\eps\big)$ further gates.
\end{enumerate}
It is enough to implement each Fourier transform with an error of $\eps/C$. Besides the ancillas of the Fourier transforms, $C\big(n+\log^2\frac1\eps\big)$ ancillas are enough. The classical computation in advance takes $\mathrm{poly}(n,\log\frac1\eps)$ bit operations.
\end{theorem}
\end{samepage}

The number $M$ depends neither on $n$ nor on $\eps$, and we determine it in \cref{sec:factor}. The theorem holds for all real parameters for which the polynomials exist, also in the region where the weight function is unbounded at the ends. The inverse of $V$ is its transpose, and we obtain it when we run the circuit backwards. We prove the theorem in \cref{app:circuit}. The gate count now depends only on the Fourier transform that we insert.

\begin{corollary}[Gate counts]\label{cor:gates}
Under the assumptions of \cref{thm:main}, the following holds.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,topsep=2pt,itemsep=1pt]
\item With the truncated Fourier transform~\cite{Cop94,CW00}, the circuit has $\Oh\big(n\log\frac n\eps+\log^3\frac1\eps\big)$ gates. At a fixed error, this is $\Oh(n\log n)$.
\item With the Fourier transform of linear size~\cite{MEB26}, the circuit has $\Oh\big(n+\log^3\frac1\eps\big)$ operations. At a fixed error, this is $\Oh(n)$. In this case, the circuit contains measurements, later gates depend on their outcomes, and $\eps$ is the error in diamond norm.
\end{enumerate}
\end{corollary}

A companion manuscript to Ref.~\cite{MEB26} contains a circuit of linear size without measurements~\cite{MEB26b}. With this circuit, the count in part (b) also holds without measurements, and $\eps$ is again the error in operator norm. The gate count of this circuit has been checked with the proof assistant Lean. However, the authors state that they have not checked the proofs in their companion manuscript themselves. For this reason, we state part (b) only for the circuit with measurements.

\begin{proposition}[A linear count is necessary]\label{prop:lower}
Let $\alpha,\beta>-1$ be real. There is an error $\eps_0>0$ that depends only on $\alpha$ and $\beta$ such that every circuit for $V(\alpha,\beta)$ with an error below $\eps_0$ has at least $n/3$ gates. This also holds for circuits with measurements and for the error in diamond norm.
\end{proposition}

So the dependence on $n$ in part (b) is optimal. The reason for the lower bound is simple. The Jacobi transform takes the state with the amplitudes $\sqrt{\lambda_j}\,p_0$ to the state $|0\dots0\rangle$. In this input state, every qubit is in the state $|1\rangle$ with a probability that is bounded from below. So at least one gate must act on every qubit, and a gate acts on at most three qubits.

\begin{table}[t]
\centering
\small
\caption{\textbf{Quantum circuits for the Jacobi transform.} We compare the gate counts for $2^n$ degrees and error $\eps$. The constants depend on the parameters. In the last column, the error is fixed. With $\tilde\Oh$, we omit logarithmic factors. In the first two rows, the parameters are $\alpha=\beta=m-\frac12$ with an integer $m\ge0$, and the number of nodes is $2^n-m$. In Refs.~\cite{SH26,GK26a}, the grid has more points than there are degrees, and the transform is an isometry. In the last row, we count the operations of a circuit with measurements.}
\label{tab:routes}
\begin{tabular}{@{}lllll@{}}
\toprule
Circuit & Parameters & Grid & Gates & Fixed error\\
\midrule
Cosine and sine~\cite{KR01,Cop94} & $\alpha=\beta=\mp\tfrac12$ & Gauss nodes & $\Oh(n\log\frac n\eps)$ & $\Oh(n\log n)$\\
Ultraspherical~\cite{DH26} & $\alpha=\beta=m-\tfrac12$, & Gauss nodes & $\Oh(n^3\log\frac n\eps+n\log^2\frac1\eps)$ & $\Oh(n^3\log n)$\\
 & integer $m\ge2$ & & & \\
From Hahn transforms~\cite{SH26} & real, $>-1$ & larger grid & $\mathrm{poly}(n,\log\frac1\eps)$ & $\mathrm{poly}(n)$\\
From Hahn transforms~\cite{GK26a} & real, $>-1$ & larger grid & $\tilde\Oh\big((n+\log\frac1\eps)^5\big)$ & $\tilde\Oh(n^5)$\\
\midrule
This work, with~\cite{Cop94,CW00} & real, $>-1$ & Gauss nodes & $\Oh\big(n\log\frac n\eps+\log^3\frac1\eps\big)$ & $\Oh(n\log n)$\\
This work, with~\cite{MEB26} & real, $>-1$ & Gauss nodes & $\Oh\big(n+\log^3\frac1\eps\big)$ & $\Oh(n)$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Comparison.} In \cref{tab:routes}, we compare our circuits with earlier ones. On the Gauss nodes, circuits were known only for special parameters, and we now have circuits for all real parameters. At a fixed error, the cost of every Jacobi transform is the cost of the cosine transform, up to a constant factor. For all real parameters, there is one other explicit count, which belongs to a larger grid~\cite{GK26a}. Our count is smaller for every relation between $n$ and $\eps$, up to a constant that depends on the parameters. Only for $\alpha=\beta=m-\frac12$ and for extremely small errors, with $\log\frac1\eps$ larger than about $n^{3/2}$, the count of Ref.~\cite{DH26} is smaller.

Two ideas are important for our count, and we explain them in \cref{sec:split,sec:circuit}. First, the shift of the phase in the main part of the circuit is an explicit product, in which the exact positions of the nodes do not appear. Second, we compute the correction for the ends only where it matters, with a precision that depends on $\eps$ and not on $n$. For this reason, $n$ and $\log\frac1\eps$ appear in separate terms in the number of further gates.

\section{Main construction: Jacobi polynomials as waves}\label{sec:waves}

In this section, we explain why a constant number of Fourier transforms is enough. In \cref{sec:signal}, we write the Jacobi polynomials as waves. In \cref{sec:split}, we split the transform into two parts. One Fourier transform is enough for the first part, and the second part matters only near the ends of the interval. In \cref{sec:factor}, we determine how many Fourier transforms we need in total. We describe the circuit itself in \cref{sec:circuit}.

\subsection{A Jacobi polynomial is a wave}\label{sec:signal}

A Fourier transform gives cosines. So we first ask how much a Jacobi polynomial differs from a cosine. We answer this question with an exact formula. We compare the cosines with the functions
\begin{equation}\label{eq:Sk}
S_k(\theta)=\sqrt{\frac\pi2\,w(\cos\theta)\,\sin\theta}\;\;p_k(\cos\theta),\qquad0<\theta<\pi .
\end{equation}
The square root contains the weight and the change of variables from $x$ to $\theta$. For $\alpha=\beta=-\frac12$, we have $S_k(\theta)=\cos k\theta$ for all degrees $k\ge1$. In general, we write $S_k$ as the real part of a complex signal whose phase we know. The zeros of $S_k$ are then easy to find, because there is one of them each time the phase grows by $\pi$.

We use the numbers
\begin{equation*}
\rho=\frac{\alpha+\beta+1}2,\qquad\nu_k=k+\rho,\qquad\nu=\nu_N,\qquad\chi=(2\alpha+1)\frac\pi4 .
\end{equation*}

\begin{theorem}[One signal for all degrees and all nodes]\label{thm:signal}
There is an explicit function $A(v,\theta)$ of $v\in\mathbb R$ and $\theta\in(0,\pi)$, given in \cref{eq:Adef}, that does not depend on the degree and satisfies $A(0,\theta)=1$. For every degree $k\ge0$, let
\begin{equation}\label{eq:Fintro}
F_k(\theta)=c_k\int_{-\infty}^\infty\frac{A(v,\theta)}{(1+v^2)^{\nu_k+\frac12}}\,\dd v
\end{equation}
with the constant $c_k>0$ from \cref{eq:Fk}. The following holds for all $N\ge1$.
\begin{enumerate}[label=(\alph*),leftmargin=2em,topsep=2pt,itemsep=1pt]
\item For all $k\ge0$ and $0<\theta<\pi$, $S_k(\theta)=\Re\big[e^{\ii(\nu_k\theta-\chi)}F_k(\theta)\big]$.
\item The function $F_N$ has no zeros on $(0,\pi)$, and the phase $\nu\theta+\arg F_N(\theta)$ is strictly increasing. The angles of the nodes are the solutions of
\begin{equation}\label{eq:node}
\nu\,\theta_j+\arg F_N(\theta_j)=\pi\big(j+\tfrac12\big)+\chi,\qquad j=0,\dots,N-1,
\end{equation}
where $\arg F_N$ is the branch that is continuous in $(\theta,\alpha,\beta)$ and vanishes at $\alpha=\beta=-\tfrac12$.
\item The entries of the Jacobi transform are $V_{kj}=\sqrt{2/\nu}\;|F_N(\theta_j)|\,S_k(\theta_j)$.
\end{enumerate}
\end{theorem}

These formulas have no error term. They hold for every $N$, for all degrees and all nodes, and for all real $\alpha,\beta>-1$. In \cref{eq:Fintro}, we take a weighted average of $A$, up to a constant that is close to one. The weight is a bell with a width of order $1/\sqrt k$. For a large degree, the average is therefore close to the value of $A$ at $v=0$, which is one (\cref{fig:signal}a). If $F_k$ is exactly one, then
\begin{equation}\label{eq:wave}
S_k(\theta)=\cos(\nu_k\theta-\chi) .
\end{equation}
This is the wave from the introduction. It is a cosine with a shifted phase, and the shift $\rho\theta-\chi$ is the same for all degrees.

How good is this approximation? The function $A$ varies with $v$ on the scale $\sqrt{\sin\theta}$, so the average is close to one if the bell is much narrower than this. In \cref{lem:F}, we show that $|F_k(\theta)-1|$ is at most of the order of $1/(k\sin\theta)$. The product $k\sin\theta$ has a simple meaning. Up to a constant factor, it is the number of oscillations between the angle $\theta$ and the nearer end of the interval. So a polynomial is a wave as soon as it has made several oscillations, and only the region near the ends is different.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_signal.pdf}
\caption{\textbf{Away from the ends, the signal is a simple wave.} \textbf{(a) Take an average.} The real part (solid) and the imaginary part (dashed) of $A(v,\theta)$ for $\alpha=2.3$, $\beta=1.1$ and $\theta=1.05$, together with the bells $(1+v^2)^{-\nu_k-1/2}$ for two degrees. The bell becomes narrow when the degree grows, and then only the value $A(0,\theta)=1$ matters. \textbf{(b) Deform the path.} We replace the interval by a curve through the point $e^{\ii\theta}$, on which the phase of the large power in \cref{eq:power} is constant. The curve is thick where this power is large (for $k=24$). \textbf{(c) Correct the ends.} The displacements $|\delta_j|$ of the nodes from a uniform grid for the labels $j<N/2$ and for the targets $(2.3,1.1)$, $(-0.9,-0.5)$ and $(0,0)$, with $N=2^6$ nodes (markers) and with $N=2^{40}$ nodes (lines). They decrease like $1/\ell_j$, and near the end, they are almost the same for both sizes.}
\label{fig:signal}
\end{figure}

\paragraph{Where the signal comes from.} The polynomial is the real part of the signal, up to an explicit factor. For the imaginary part, we take the function of the second kind, which is the Hilbert transform of the weighted polynomial. With Rodrigues' formula, we can write both parts as one integral over $\tau\in[-1,1]$ that contains the large power
\begin{equation}\label{eq:power}
\left[\frac{1-\tau^2}{2(\cos\theta-\tau)}\right]^k .
\end{equation}
Such an integral is a standard case for the method of steepest descent. We deform the path of integration into a curve through the point $\tau=e^{\ii\theta}$, on which the phase of the power is constant (\cref{fig:signal}b). In the usual method, we would now expand the integrand around this point, and the result would be an approximation. Here, no expansion is necessary. We can choose the coordinate $v$ on the curve such that the power is exactly $e^{\ii k\theta}(1+v^2)^{-k}$. The other factors do not depend on $k$, and together they form the function $A$. In this way, we obtain \cref{eq:Fintro} without any approximation (\cref{app:signal}). We can also derive the same formula from the generating function of the polynomials (\cref{rem:other}).

\paragraph{The nodes.} We write $\delta_j=\arg F_N(\theta_j)/\pi$. Then \cref{eq:node} becomes
\begin{equation}\label{eq:delta}
\theta_j=\frac{\pi\big(j+\frac12-\delta_j\big)+\chi}\nu ,
\end{equation}
so $\delta_j$ is the displacement of the node $j$ from a uniform grid, in units of the distance between grid points. Let
\begin{equation}\label{eq:ell}
\ell_j=\min(j+1,\,N-j)
\end{equation}
be the distance of the label $j$ from the nearer end. The displacements are at most of the order of $1/\ell_j$ (\cref{fig:signal}c), and they vary slowly with the label (\cref{prop:delta}). Near the ends, they hardly change when $N$ grows. For a fixed label $j$, the number $N\theta_j$ converges to the zero with the number $j+1$ of the Bessel function $J_\alpha$~\cite[Section~8.1]{Sze39}. At the other end, the same is true with $\beta$ in place of $\alpha$. So near each end, all large Jacobi transforms look alike, and only the parameter at this end matters.

\subsection{One Fourier transform and a remainder}\label{sec:split}

We now insert the positions of the nodes into the waves. The result is a cosine transform with a phase that has a simple form. After that, we ask what remains when we subtract this part from the Jacobi transform.

\paragraph{The phase is a product.} We consider the degree $k$ and the node $j$ in the middle of the interval. The phase of the wave \cref{eq:wave} at this node is $k\theta_j+\varphi_j$, where $\varphi_j=\rho\theta_j-\chi$ is the shift. The nodes are the zeros of the wave of degree $N$, so $N\theta_j+\varphi_j=\pi(j+\frac12)$. We eliminate $\theta_j$ from the first expression and obtain
\begin{equation}\label{eq:whyproduct}
k\,\theta_j+\varphi_j=\frac{\pi k(j+\frac12)}N+\Big(1-\frac kN\Big)\varphi_j .
\end{equation}
The first term is the phase of the cosine transform. The second term is a product of a number that depends only on the degree and a number that depends only on the node. The reason is that the nodes move together with the wave of degree $N$. A wave of low degree therefore has the full shift $\varphi_j$, a wave of degree $N$ would have no shift at all, and between them, the shift is linear in the degree. We have not used that $\varphi_j$ belongs to a Jacobi polynomial, so the same calculation works for other families of waves (\cref{sec:outlook}).

For the Jacobi polynomials, the shift is linear in the angle, and we can write it without the nodes. If we omit the small displacements $\delta_j$, then the nodes are $\theta^0_j=\frac1\nu\big[\pi(j+\frac12)+\chi\big]$, and
\begin{equation}\label{eq:phase}
\nu_k\,\theta^0_j-\chi=\frac{\pi k(j+\frac12)}N+a_k\,b_j
\end{equation}
with the numbers
\begin{equation}\label{eq:ab}
a_k=\frac{N-k}\nu,\qquad b_j=\frac{\pi\rho\,(j+\frac12)}N-\chi .
\end{equation}
The number $a_k$ decreases from about one to almost zero when the degree grows. The number $b_j$ goes from $-\chi$ at the end $\theta=0$ to $\chi'=(2\beta+1)\frac\pi4$ at the end $\theta=\pi$. So each parameter determines the shift at its own end. We define the \emph{main part}
\begin{equation}\label{eq:main}
L_{kj}=\sqrt{\frac2N}\;\cos\Big(\frac{\pi k(j+\frac12)}N+a_kb_j\Big)\quad(k\ge1),\qquad L_{0j}=\frac1{\sqrt N}\cos(a_0b_j) .
\end{equation}
For $\alpha=\beta=-\frac12$, all numbers $b_j$ are zero, and $L$ is the cosine transform. The matrix $R=V-L$ is the \emph{remainder}.

\paragraph{One Fourier transform is enough for the main part.} For $k\ge1$, the entries in \cref{eq:main} contain the cosine of a sum of two angles. We split this cosine with the identity
\begin{equation}\label{eq:cosadd}
\cos(x+y)=\cos x\cos y-\sin x\sin y
\end{equation}
and obtain
\begin{equation}\label{eq:twowaves}
L_{kj}=\sqrt{\frac2N}\,\Big[\cos\frac{\pi k(j+\frac12)}N\,\cos(a_kb_j)-\sin\frac{\pi k(j+\frac12)}N\,\sin(a_kb_j)\Big].
\end{equation}
So we need a cosine transform, a sine transform, and the numbers $\cos(a_kb_j)$ and $\sin(a_kb_j)$. We use two facts. First, a single Fourier transform on $n+1$ qubits gives both transforms at the same time. With the additional qubit, we choose which of them we obtain (\cref{lem:cossin}). Second, the two numbers are sums of products. For example, in the Taylor series
\begin{equation*}
\cos(a_kb_j)=\sum_{l\text{ even}}(-1)^{l/2}\,\frac{a_k^l\,b_j^l}{l!},\qquad\sin(a_kb_j)=\sum_{l\text{ odd}}(-1)^{(l-1)/2}\,\frac{a_k^l\,b_j^l}{l!},
\end{equation*}
each term is a function of the degree times a function of the node. We can apply the function of the node before the Fourier transform and the function of the degree after it. So all terms of the series can share the same Fourier transform.

\paragraph{The remainder.} The main part differs from the exact transform in two ways. We have replaced the signals $F_k$ by one, and we have omitted the displacements of the nodes. Both approximations are good away from the ends. The following theorem contains a bound for all degrees and all nodes.

\begin{theorem}[The remainder]\label{thm:remainder}
Let $\alpha,\beta>-1$, let $d_k=k+1$, and let $\gamma=\min(\frac12,1+\alpha,1+\beta)$. There is a constant $C$ that depends only on $\alpha$ and $\beta$ such that for all $N\ge4$, all degrees $k$ and all labels $j$,
\begin{equation}\label{eq:remainder}
|R_{kj}|\le\frac C{\sqrt{d_k\ell_j}}\,\min\Big(t,\frac1t\Big)^{\gamma}\qquad\text{with}\qquad t=\frac{d_k\ell_j}N .
\end{equation}
\end{theorem}

We prove the theorem in \cref{app:remainder}. To read the bound, we divide the degrees and the labels into dyadic blocks, on which $d_k$ and $\ell_j$ change by at most a factor of two. With the first factor in \cref{eq:remainder} alone, the norm could be of order one for every pair of blocks. The second factor is much smaller than one for almost all of these pairs. It is of order one only if $t$ is close to one. This is the region where the wave of degree $k$ has made a few oscillations between the end and the node $j$. For larger $t$, the polynomial is a wave. For smaller $t$, the entries of $V$ and of $L$ are much smaller than the first factor. So for each degree, only a few blocks of nodes matter at each end, and vice versa (\cref{fig:remainder}b). When we add the contributions of all blocks, we obtain a geometric series, and the sum does not grow with $N$. For this conclusion, we need only the sizes of the entries.

\paragraph{All ends look alike.} We can also describe the remainder in the region where it is large. A Jacobi polynomial near an end is close to a Bessel function. For $a>-1$ and $y>0$, let
\begin{equation*}
f_a(y)=J_a(y)-\sqrt{\frac2{\pi y}}\,\cos\Big(y-(2a+1)\frac\pi4\Big)
\end{equation*}
be the difference between the Bessel function and its own wave. For large $N$ and labels near the end $\theta=0$,
\begin{equation}\label{eq:universal}
R_{kj}\approx\sqrt{\frac{\pi y}N}\;f_\alpha(y)\qquad\text{with}\qquad y=\frac{\pi k\ell_j}N
\end{equation}
(\cref{lem:bessel}). At the other end, the same is true with $\beta$ in place of $\alpha$, up to a sign. So the remainder depends on the two labels only through the product $k\ell_j$, and the function $f_\alpha$ is the same for every $N$ (\cref{fig:remainder}c). This is the reason why a table of a fixed size is enough for all sizes of the transform.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_remainder.pdf}
\caption{\textbf{One Fourier transform gives the main part, and the remainder is concentrated near the ends.} We show the target $(2.3,1.1)$. \textbf{(a) Without the shift of the phase.} The size of the entries of $V-\mathsf C$, where $\mathsf C$ is the cosine transform, for $N=128$. The difference is large for almost all degrees and nodes. \textbf{(b) With the shift of the phase.} The size of the entries of the remainder $R=V-L$ on the same scale. Most of it lies outside the dashed curve, where $d_k\ell_j/N$ is smaller than one. \textbf{(c) All ends look alike.} The scaled remainder $\sqrt{N/(\pi y)}\,R_{kj}$ at the end $\theta=0$ as a function of $y=\pi k\ell_j/N$, for $N=2^{8}$ and $N=2^{12}$ (markers). For large $N$, it approaches the function $f_\alpha(y)$ (line).}
\label{fig:remainder}
\end{figure}

\subsection{The constant factor}\label{sec:factor}

By how much does a Jacobi transform cost more than a Fourier transform? At a fixed error, the truncated Fourier transform on $n+1$ qubits contains $n\log_2n+\Oh(n)$ controlled phases, and all further gates of our circuit together are only $\Oh(n)$. So for large $n$, the circuit costs $M$ times as much as one Fourier transform, where $M$ is the number of Fourier transforms in \cref{thm:main}. We first explain why this number is a constant, and then we make it as small as possible.

\paragraph{Block encodings.} The two matrices $L$ and $R$ are not orthogonal, so we cannot apply them directly. A circuit is a \emph{block encoding} of a matrix $G$ with the \emph{normalization} $\Lambda$ if the block in which all ancillas start and end in $|0\rangle$ is $G/\Lambda$. When we find all ancillas in $|0\rangle$ at the end, we have applied $G$. The normalization is the price for this. The larger it is, the smaller is the amplitude of the desired outcome. If we apply two block encodings in two branches of a superposition, then we obtain a block encoding of the sum of their matrices, and the normalizations add up. We use one branch for $L$ and one branch for $R$. In \cref{sec:circuit}, we construct both branches with normalizations that do not grow with $N$, and together, they contain only one Fourier transform. So we obtain a block encoding of $V$ with a constant normalization $\Lambda$.

\paragraph{Amplification without an error.} One use of this block encoding gives $V/\Lambda$. The matrix $V$ is orthogonal, so the amplitude of the desired outcome is $1/\Lambda$ for every input state, and we know it in advance. This is the ideal case for amplitude amplification, because we can choose the number of rounds in advance, such that no failure remains~\cite{BCCKS14,GSLW19}. We choose an odd number $M$ with $\Lambda\le1/\sin\frac\pi{2M}$, and we lower the amplitude to exactly $\sin\frac\pi{2M}$ with one additional rotation. We call the resulting circuit $W$. After one use of $W$, the state has the angle $\frac\pi{2M}$ with the space of the failures. In each round of the amplification, we use $W^\dagger$ once and $W$ once, and the angle increases by $2\cdot\frac\pi{2M}$. After $\frac{M-1}2$ rounds, the angle is $\frac\pi2$. So we obtain $V$ exactly, and we have used $W$ and $W^\dagger$ together $M$ times. Each use contains one Fourier transform.

\paragraph{The number follows from the normalization.} We take the smallest odd number $M\ge3$ with $1/\sin\frac\pi{2M}\ge\Lambda$. So three uses are enough if $\Lambda\le2$, five uses are enough if $\Lambda\le3.23$, and $M$ increases by two whenever $\Lambda$ increases by about $1.27$. We therefore look for the smallest normalization. There are two things that we can choose. For the main part, we can write the numbers $\cos(a_kb_j)$ and $\sin(a_kb_j)$ as sums of products in many ways, and the Taylor series is only one of them. For the remainder, we work with superpositions of the labels, and we can choose the weights in these superpositions. Let $\Lambda_N(\alpha,\beta)$ be the smallest normalization that is possible with these choices for the size $N$. We give the precise definition in \cref{app:factor}.

\begin{theorem}[The constant factor]\label{thm:factor}
Let $\alpha,\beta>-1$ be real, let $M\ge3$ be odd, and let $\mathcal N$ be a set of sizes $N=2^n\ge4$ with
\begin{equation}\label{eq:threshold}
\sup_{N\in\mathcal N}\Lambda_N(\alpha,\beta)<\frac1{\sin\frac\pi{2M}} .
\end{equation}
There is a constant $C$ such that for all $N\in\mathcal N$ and $0<\eps\le\frac14$, the Jacobi transform $V(\alpha,\beta)$ has a circuit with error $\eps$ that consists of $M$ Fourier transforms on $n+1$ qubits or their inverses and of at most $C\big(n+\log^3\frac1\eps\big)$ further gates. It is enough to implement each Fourier transform with an error of $\eps/C$.
\end{theorem}

The difficulty in the proof is that the best choices could depend on the labels in a complicated way. Then we would need many gates to prepare the amplitudes. We show that we can always replace these choices by simpler ones, which follow from the first bits of the labels, and that the normalization hardly changes (\cref{app:factor}). In \cref{tab:factor}, we show the resulting numbers for seven targets.

\begin{table}[t]
\centering
\small
\caption{\textbf{The constant factor for seven targets.} We show the smallest normalization $\Lambda_N$ for 10 and for 60 qubits, the lower bound $\Lambda_\infty$ for large $N$ from \cref{eq:limitfactor}, and the number $M$ of Fourier transforms. The values of $\Lambda_N$ come from a numerical optimization (\cref{sec:compute}). For $M$, we take the smallest odd number $M\ge3$ for which $1/\sin\frac\pi{2M}$ is larger than $\Lambda_\infty$ and larger than the values that we computed for all sizes between 3 and 60 qubits. For the target $(-0.9,0)$, five Fourier transforms are enough for up to 60 qubits.}
\label{tab:factor}
\begin{tabular}{@{}lcccc@{}}
\toprule
Target $(\alpha,\beta)$ & $\Lambda_N$, 10 qubits & $\Lambda_N$, 60 qubits & $\Lambda_\infty$ & $M$\\
\midrule
$(-\frac12,-\frac12)$, cosine transform & 1 & 1 & 1 & 1\\
$(0,0)$, Legendre polynomials & 1.79 & 1.96 & 1.98 & 3\\
$(0.7,-0.6)$ & 2.14 & 2.18 & 1.80 & 5\\
$(2.3,1.1)$ & 4.76 & 5.61 & 5.45 & 9\\
$(5,5)$ & 7.24 & 9.17 & 9.29 & 15\\
$(-0.9,-0.5)$ & 2.35 & 2.95 & 3.17 & 5\\
$(-0.9,0)$ & 2.45 & 3.11 & 3.33 & 7\\
$(-0.99,0)$ & 2.69 & 3.26 & 4.44 & 7\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Where the normalization comes from.} For large transforms, we can say what determines the normalization. In \cref{prop:middle}, we prove that $\Lambda_N$ is at least
\begin{equation}\label{eq:limitfactor}
\Lambda_\infty=\max_{\phi\in\{\chi,\chi'\}}\big(|\cos\phi|+|\sin\phi|\big)+\int_0^\infty\max\big(|f_\alpha(y)|,|f_\beta(y)|\big)\,\dd y ,
\end{equation}
up to a difference that vanishes for $N\to\infty$. The two terms belong to the two branches of the circuit. The first term comes from the phase. For small degrees and near one end, the shift of the phase is almost constant. There, we have to add a cosine wave and a sine wave with the amplitudes $\cos\phi$ and $\sin\phi$, where $\phi$ is the shift at this end. So the first term is at most $\sqrt2$. In the whole matrix, the price for the phase can be larger than this term, because we need one encoding for all degrees and all nodes. It grows at most like the square root of the size of the phase (\cref{sec:large}). The second term is the price for the ends. It is the area between a Bessel function and its wave. For the Legendre polynomials, this area is $0.562$, so we have $\Lambda_\infty=\sqrt2+0.562=1.976$, which is just below $2$. The values of $\Lambda_N$ that we computed for up to $60$ qubits are smaller than this number, so three Fourier transforms are enough.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_factor.pdf}
\caption{\textbf{The number of Fourier transforms.} \textbf{(a) Many qubits.} The smallest normalization $\Lambda_N$ for the seven targets in \cref{tab:factor}, for 3 to 60 qubits. When the normalization is below one of the dashed lines, the number $M$ at this line is enough. \textbf{(b) All targets.} The number $M$ for 20 qubits as a function of the parameters. In the region that we show, $-0.98\le\alpha,\beta\le5$, it lies between 3 and 17. The coloured markers are the seven targets, and the black cross is the cosine transform.}
\label{fig:factor}
\end{figure}

\paragraph{How the number depends on the parameters.} In \cref{fig:factor}b, we show the number of Fourier transforms for $20$ qubits. Close to the cosine transform, three Fourier transforms are enough. The number grows when a parameter becomes large, because the polynomials then differ from waves in a larger region near the end. For a single parameter $a$, the area between the Bessel function $J_a$ and its wave is $3.6$ for $a=2$, $7.9$ for $a=5$, and $20.4$ for $a=12$. So the growth is roughly linear. When a parameter approaches $-1$, the weight becomes singular at the end, but the area stays below $3.3$.

\paragraph{What we can and cannot prove.} For every target, \cref{thm:main} contains a proof that a constant number of Fourier transforms is enough for all sizes. The numbers in \cref{tab:factor} are smaller than those in the proof, but they rest on a numerical calculation for up to $60$ qubits. For larger sizes, the normalization still grows slowly for some targets (\cref{fig:factor}a), and we have not proved that it stays below the threshold for all $n$. With simpler choices, the number is larger. For the Legendre polynomials and $10$ qubits, we obtain $M=9$ with the Taylor series and with the simple weights in \cref{eq:profile}. For large parameters, the Taylor series is not useful, because its normalization grows exponentially with the size of the phase.

The lower bound $\Lambda_\infty$ applies only to circuits with these two branches. It does not exclude that another circuit has fewer Fourier transforms.

\section{The circuit}\label{sec:circuit}

In \cref{sec:factor}, we have used one branch for the main part $L$ and one branch for the remainder $R$. We now construct these two branches, and we combine them into the complete circuit. We list all steps in Algorithm~1 and draw the circuit in \cref{fig:circuit}.

\begin{figure}[t]
\noindent\fbox{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}{\small
\textbf{Algorithm 1: Jacobi transform on $N=2^n$ Gauss nodes.}\quad Input: parameters $\alpha,\beta>-1$, number of qubits $n$, error $\eps$.

\smallskip\noindent\emph{Classical computation in advance}
\begin{enumerate}[leftmargin=1.6em,topsep=1pt,itemsep=0pt]
\item \emph{Amplitudes.} Choose vectors $X(k)$ and $Y(j)$ that encode the phase $a_kb_j$ as in \cref{eq:phaseenc}, and weights $P_k(\sigma,i)$ and $Q_{\sigma i}(k)$ for the remainder that satisfy \cref{eq:budget} with a normalization $\Lambda$. A simple choice is given in \cref{eq:taylor,eq:profile}. Let $M\ge3$ be the smallest odd number with $\sin\frac\pi{2M}\le\frac1\Lambda$.
\item \emph{Tables.} For each of the $\Oh(\log\frac1\eps)$ dyadic blocks near each end, solve \cref{eq:node} at the Chebyshev points in the label, and store polynomials for $\delta_j$ and $\log|F_N(\theta_j)|$. Store polynomials of the same kind for the two explicit functions of the degree in \cref{eq:gk,eq:series}.
\end{enumerate}

\smallskip\noindent\emph{One use of the circuit $W$}
\begin{enumerate}[leftmargin=1.6em,topsep=1pt,itemsep=0pt,start=3]
\item \emph{Label.} Write $j$ as a pair $(e,i)$, where $e$ is the nearer end and $i=\ell_j-1$ is the position. Rotate the branch qubit by an angle that depends on $i$.
\item \emph{Before the Fourier transform.} In the main branch, prepare the amplitudes $Y(j)$ in a small register. One qubit $s$ of this register is $0$ for the cosine and $1$ for the sine. In the other branch, exchange the label register with a second one that is in $|0\rangle$.
\item \emph{Fourier transform.} Apply the Fourier transform to $s$ and the first label register, together with the $\Oh(n)$ gates of \cref{lem:cossin}. We do not have to control the Fourier transform itself. In the branch for the ends, it acts on $|0\dots0\rangle$, and we undo it there with $n+1$ Hadamard gates.
\item \emph{Ends.} In the other branch, the second label register contains $(e,i)$. Apply a Hadamard gate to $e$, which gives $\sigma$. Prepare the amplitudes $\sqrt{Q_{\sigma i}(k)}$ in the first label register. Compute the entry $R'_{k,\sigma i}$ in \cref{eq:Rprime} from the tables, rotate an ancilla, and reverse the computation. Then reverse the preparation of the amplitudes $\sqrt{P_k(\sigma,i)}$ in the second label register.
\item \emph{Waves, after the Fourier transform.} In the main branch, reverse the preparation of the amplitudes $X(k)$. Rotate the branch qubit back by an angle that depends on $k$. Rotate one more ancilla by a fixed angle, such that the block of $W$ is $V\sin\frac\pi{2M}$.
\end{enumerate}

\smallskip\noindent\emph{Complete circuit}
\begin{enumerate}[leftmargin=1.6em,topsep=1pt,itemsep=0pt,start=8]
\item Apply $W$. Then repeat the following round $\frac{M-1}2$ times: change the sign if all ancillas are in $|0\rangle$, apply $W^\dagger$, change the sign if all ancillas are in $|0\rangle$, and apply $W$.
\end{enumerate}

\smallskip\noindent Output: $V(\alpha,\beta)$ applied to the data register with error $\eps$, up to a global sign. All ancillas return to $|0\rangle$. For the inverse transform, run the circuit backwards.}}
\end{figure}

\paragraph{The branch for the waves.} In the first branch, we encode the main part $L$ in the form of \cref{eq:twowaves}. We write the numbers $\cos(a_kb_j)$ and $\sin(a_kb_j)$ as sums of products, for example with their Taylor series. Before the Fourier transform, we prepare a small register in a superposition of the values of $l$, with amplitudes that depend on $b_j$. After the Fourier transform, we reverse a preparation of the same kind, with amplitudes that depend on $a_k$. In this way, all terms of the series share the same Fourier transform. The normalization is at most $e^{\bar a\bar b}$ with $\bar a=\max a_k$ and $\bar b=\max|b_j|$. This is a constant, because both numbers are bounded. The Taylor series is only the simplest choice. For large parameters, other sums of products have a much smaller normalization, and we use them for the numbers in \cref{tab:factor}.

\paragraph{The branch for the ends.} In the second branch, we encode the remainder $R$. Here, we do not need a Fourier transform. We start with the label $j$, prepare a superposition of the degrees $k$ that matter for this label, multiply each term by the entry of the remainder, and reverse a similar preparation for the label $j$. By \cref{thm:remainder}, the degrees that matter are those for which $d_k\ell_j/N$ is not far away from one. The normalization is a constant, because the contributions of the dyadic blocks form a geometric series.

To multiply by the entry $R_{kj}$, we compute it in a register and rotate an ancilla. This is the only place where we need the nodes. The entry depends on two labels, but we can obtain it from functions of one variable. By \cref{thm:signal,eq:delta}, we need the displacement $\delta_j$, the modulus $|F_N(\theta_j)|$, and the value of $S_k$ at the angle $\theta_j$. The first two functions vary slowly with the label, and they approach zero and one away from the ends. So we store them as polynomials on $\Oh(\log\frac1\eps)$ dyadic blocks near each end. The size of this table does not depend on $N$. For $S_k(\theta_j)$, we use one of two short series. If $k\theta_j$ is small, then we use the power series of the polynomial, and if it is large, then we expand the signal in \cref{thm:signal} in powers of $1/(k\sin\theta_j)$. We need $\Oh(n)$ gates to read the labels and $\Oh(\log^3\frac1\eps)$ gates for the calculation (\cref{prop:entries}).

\paragraph{Why one branch is not enough.} Could we also correct the ends in the first branch, if we choose other amplitudes before and after the Fourier transform? If a parameter is smaller than $-\frac12$, then this is impossible with a constant normalization. After the Fourier transform, the amplitude of each node is spread evenly over the degrees. All other steps in this branch depend only on the node or only on the degree, so we cannot collect the amplitude at a single degree again. For this reason, the entries of every matrix that we encode in this way are at most $\Lambda\sqrt{2/N}$. However, for these parameters, the Jacobi transform has larger entries. For example, if $\alpha<-\frac12$, then the first node has a weight that is much larger than $1/N$, and the entry $V_{00}$ is of the order of $N^{-\alpha-1}$. So the normalization of a single branch grows at least like $N^{-\alpha-1/2}$, which is exponential in the number of qubits (\cref{prop:onebranch}). In the second branch, large entries are not a problem. There, we prepare the degrees directly, so a single degree can have a large amplitude. If both parameters are at least $-\frac12$, then all entries are at most of the order of $1/\sqrt N$, and this argument does not exclude a single branch.

\begin{figure}[t]
\centering
% The circuits are written with quantikz. The source is figures/fig5_circuit.tex.
\includegraphics[width=\textwidth]{figures/fig5_circuit.pdf}
\caption{\textbf{The circuit.} \textbf{(a) One use.} We show the steps 3 to 7 of Algorithm~1. The branch qubit is in a superposition of the branch for the waves (blue, open dots) and the branch for the ends (orange, filled dots). In the first branch, we multiply by the factors of the phase that depend on the node, apply the Fourier transform $\FT$ to the label and to the qubit $s$ of the small register, and multiply by the factors that depend on the degree. In the second branch, we multiply by the entries of the remainder, which we compute from a table. When all ancillas end in $|0\rangle$, we have applied $V/\Lambda$. A dot on a label register means that the gate depends on the label. The gates $Y(j)$ and $\sqrt Q$ are preparations of these amplitudes, and $X(k)^\dagger$ and $\sqrt P{}^{\,\dagger}$ are reversed preparations. The gate $H_e$ is a Hadamard gate on the qubit $e$ of the second label. We leave out three parts: the change from $j$ to $(e,i)$, the further gates of \cref{lem:cossin}, and the last rotation. \textbf{(b) Exact amplification.} For every input, the state after one use has the angle $\pi/2M$ with the failures. Each round consists of one use of $W^\dagger$ and one use of $W$. Before each of them, we change the sign if all ancillas are in $|0\rangle$. A round increases the angle by $2\pi/2M$, so there are no failures after $(M-1)/2$ rounds. We show the case $M=5$.}
\label{fig:circuit}
\end{figure}

\paragraph{Why a small error is cheap.} The complete circuit consists of one use of $W$ and of $\frac{M-1}2$ rounds of amplitude amplification, as we explained in \cref{sec:factor} (\cref{fig:circuit}b). The number of rounds does not depend on the error, because the amplification is exact. The error comes only from the numbers inside $W$, for which we use a finite precision, from the finite tables, and from the approximate Fourier transform. Moreover, this error is not multiplied by the number of uses. When we replace the numbers in $W$ by approximations, we still have a unitary circuit, and its inverse is exact. So we amplify a matrix that is slightly different from $V$, and the result differs from $V$ by about the same amount (\cref{lem:amplify}). For this reason, the precision that we need depends only on $\eps$ and not on $n$. The number of qubits enters only through the operations on the labels, which take $\Oh(n)$ gates.

Together, these steps give \cref{thm:main}. We give all details in \cref{app:entries,app:circuit}.

\section{Alternative construction: Evolution in the parameter space}\label{sec:path}

There is another way to construct a circuit for the Jacobi transform. We can move the parameters along a path from $(-\frac12,-\frac12)$ to $(\alpha,\beta)$ and describe the change of the transform by time evolutions. The simplest choice is a straight line. In this section, we ask for the best path, and we compare it with the single step of the main construction.

\paragraph{Two flows.} Along a path, two things change at the same time: the nodes move, and the polynomials change. We can separate these two changes exactly.

\begin{theorem}[Product formula]\label{thm:product}
Let $s\mapsto(\alpha(s),\beta(s))$ with $0\le s\le1$ be a continuous and piecewise smooth path in $(-1,\infty)^2$ that starts at $(-\frac12,-\frac12)$. For every $N\ge1$ and every $s$,
\begin{equation}\label{eq:product}
V\big(\alpha(s),\beta(s)\big)=\Udeg(s)\,\mathsf C\,\Unode(s),
\end{equation}
where $\mathsf C$ is the cosine transform, and $\Udeg$ and $\Unode$ are the orthogonal matrices that solve
\begin{equation}\label{eq:flows}
\dot U_{\mathrm{deg}}=\Gdeg(s)\,\Udeg,\qquad\dot U_{\mathrm{node}}=\Unode\,\Gnode(s),\qquad\Udeg(0)=\Unode(0)=1 .
\end{equation}
The generators $\Gdeg$ and $\Gnode$ are real and antisymmetric, and all their entries are explicit (\cref{eq:Gdeg,eq:Gnode}).
\end{theorem}

We read \cref{eq:product} from right to left. The \emph{node flow} $\Unode$ takes the samples from the Gauss nodes of the target to the uniform grid. The cosine transform gives the coefficients in the basis of cosines. The \emph{degree flow} $\Udeg$ changes them to the coefficients in the basis of the target.

\paragraph{The cost of a path.} Each generator consists of a large part that becomes simple after a Fourier transform and a remainder that matters only near the ends. In the node flow, the large part moves the samples with the velocities of the nodes. In the degree flow, it changes the phase of all waves at the same rate. We implement each flow with a truncated Dyson series~\cite{LW18,KSB19}. The number of Fourier transforms then depends on the path only through the \emph{lengths} of the two flows, which are the integrals of the normalizations along the path. We divide the two flows into $r_1$ and $r_2$ segments and use the series up to the orders $K_1$ and $K_2$. The circuit then contains
\begin{equation*}
6\,(K_1r_1+K_2r_2)+1
\end{equation*}
Fourier transforms (\cref{sec:length}). The numbers of segments are roughly proportional to the lengths, and the orders increase when we ask for a smaller error.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig6_paths.pdf}
\caption{\textbf{Our circuits along a path contain more Fourier transforms than the single step.} \textbf{(a) Three ways to the target $(3,1)$.} The straight line, the path along the diagonal that continues with only one parameter, and the single step. The shaded region contains all points through which we can go without a detour of the parameter that is farther away from $-\frac12$. \textbf{(b) How much a better path can save.} The additional length of the straight line compared with the lower bound for every path, in per cent of the bound. It is larger than $3\%$ only if the two parameters lie on different sides of $-\frac12$. \textbf{(c) The number of Fourier transforms.} We show this number as a function of the error for the targets $(5,5)$, $(2.3,1.1)$ and $(0,0)$. For the straight line (solid lines), it grows when the error becomes smaller. For the single step (dashed lines), it does not depend on the error.}
\label{fig:paths}
\end{figure}

\paragraph{The best path.} In both flows, the largest part of the length comes from the change of the phase at the two ends. At the end $\theta=0$, the phase changes at the rate $\frac\pi2|\dot\alpha|$, and at the end $\theta=\pi$, it changes at the rate $\frac\pi2|\dot\beta|$. Only the larger one of the two rates matters. We therefore measure the length in the way in which a king moves on a chessboard, where a diagonal step costs as much as a straight one. The parameter that is farther away from $-\frac12$ determines the length, and we can change the other parameter at the same time without an additional cost. So there are many paths with almost the same length (\cref{fig:paths}a). In \cref{prop:paths}, we make this precise. For every path and for large $N$, the length of each flow is at least
\begin{equation*}
\frac\pi2\,\max\big(|\alpha+\tfrac12|,\,|\beta+\tfrac12|\big),
\end{equation*}
even if we use the best possible block encodings of the generators.

For the encodings that we use, we also have lower bounds for the contributions of the remainders in the limit of many qubits. We find that a good path first follows the diagonal $\alpha=\beta$ until one of the parameters has its final value, and then changes only the other one. If both parameters lie between $-\frac12$ and $3$, then no path is shorter in this limit (\cref{sec:bestpath}). However, this path is hardly better than the straight line. For the seven targets in \cref{tab:paths}, the straight line is longer than our lower bound for all paths by at most $1.1\%$. The number of Fourier transforms changes only in steps. For all errors in the table, it is the same for the straight line and for the lower bound. So for these targets, for these errors and for large $n$, we cannot save Fourier transforms in our circuits if we choose another path. For most other targets, the possible gain is also small (\cref{fig:paths}b).

\begin{table}[t]
\centering
\small
\caption{\textbf{Paths and the single step.} For seven targets, we show the length of the straight line and the lower bound for the length of every path. Both are sums over the two flows in the limit of many qubits. For fewer qubits, the straight line is shorter (\cref{tab:finite}). In the next three columns, we show the number of Fourier transforms along the straight line for three errors $\eps$. We obtain the same numbers from the lower bound. In the last column, we show the number $M$ for the single step from \cref{tab:factor}, which holds for every error.}
\label{tab:paths}
\begin{tabular}{@{}lccrrrr@{}}
\toprule
 & \multicolumn{2}{c}{Length} & \multicolumn{4}{c}{Fourier transforms}\\
\cmidrule(lr){2-3}\cmidrule(l){4-7}
Target $(\alpha,\beta)$ & straight line & every path & $\eps=10^{-3}$ & $10^{-6}$ & $10^{-9}$ & single step\\
\midrule
$(0,0)$ & 2.03 & $\ge2.03$ & 109 & 169 & 229 & 3\\
$(0.7,-0.6)$ & 5.17 & $\ge5.17$ & 241 & 385 & 499 & 5\\
$(2.3,1.1)$ & 14.29 & $\ge14.26$ & 745 & 1093 & 1387 & 9\\
$(5,5)$ & 32.00 & $\ge32.00$ & 1693 & 2503 & 3169 & 15\\
$(-0.9,-0.5)$ & 3.89 & $\ge3.88$ & 199 & 325 & 409 & 5\\
$(-0.9,0)$ & 4.08 & $\ge4.04$ & 199 & 325 & 421 & 7\\
$(-0.99,0)$ & 8.94 & $\ge8.94$ & 469 & 703 & 889 & 7\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Why one step is better.} The difference between our circuits along a path and the single step is large. For the Legendre polynomials and an error of $10^{-3}$, there are $109$ Fourier transforms on the straight line and $3$ in the single step. There are three reasons for this.
\begin{itemize}[leftmargin=1.5em,topsep=2pt,itemsep=1pt]
\item \emph{The phase.} When we apply the whole phase at once, its contribution to the normalization grows at most like the square root of its size (\cref{sec:large}). Along a path, we apply it in many small portions, and the cost is proportional to the sum of all portions.
\item \emph{The error.} We approximate an evolution by a series, and we need more terms of this series for a smaller error. In the single step, the amplification is exact, so the number of Fourier transforms does not depend on the error.
\item \emph{The overhead.} Each segment contains at least six Fourier transforms, so there are at least $13$ of them in our circuits along a path. This is already more than the total number in the single step for six of the seven targets.
\end{itemize}
The advantage of the single step is not special to the seven targets. We consider the $561$ targets of the grid in \cref{fig:factor}b with $\beta\le\alpha$, an error of $10^{-3}$, and large $n$. For each of these targets and for every path, our circuit contains more than $12$ times as many Fourier transforms as the single step. For fewer qubits, the difference is a little smaller. With $10$ qubits, the straight lines to the seven targets have between $109$ and $1477$ Fourier transforms (\cref{sec:finite}).

\paragraph{What we compare.} We compare the single step only with circuits of one kind. They contain our block encodings of the two generators, a truncated Dyson series, and one round of amplitude amplification for each segment. For the lengths of the paths, we use our lower bounds in the limit of many qubits. We have not proved that the lengths approach these numbers. For the straight line, we have checked this only numerically (\cref{sec:finite}). We also do not exclude that other encodings or other methods of simulation lead to circuits with fewer Fourier transforms.

\paragraph{A few large steps.} We could also reach the target in a few large steps. After the first one, each further step takes one Jacobi transform to another one. The main part of such a step contains a Fourier transform and an inverse one, and we need at least three uses for the amplification. So with two or more steps, we have at least $3+2\cdot3=9$ Fourier transforms. For all targets with $M\le9$, this is no improvement. For larger parameters, we do not expect one either, because the areas in \cref{eq:limitfactor} that belong to the steps add up.

The paths remain useful in two ways. The product formula is exact for every $N$, and we can use it for families of polynomials for which we have no formula in terms of waves.

\section{Numerical tests}\label{sec:numerics}

We have proofs of all theorems above. However, the proofs contain constants that we do not know, so two questions remain. Does the circuit work when we make all approximations at the same time, with tables of a realistic size? And do the errors of the $M$ uses really not add up?

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig7_tests.pdf}
\caption{\textbf{The circuit works with all approximations.} \textbf{(a) Error of the complete circuit.} We choose a target error, and we show the error in operator norm of the matrix that Algorithm~1 implements. There are $63$ cases with seven targets, three sizes and three target errors. On the solid line, both errors are equal. The numbers next to the markers are the sizes of all tables together, in units of one stored number. \textbf{(b) Truncated Fourier transforms.} We keep only the controlled phases $2\pi/2^r$ with $r\le r_0$ in every Fourier transform. We show the error of one use of the circuit (open markers) and the error of the complete circuit (filled markers) for $N=512$ and three targets with $3$, $5$ and $11$ uses. The two errors are almost equal, so the errors do not add up.}
\label{fig:tests}
\end{figure}

\paragraph{All approximations at once.} We compute the matrix that Algorithm~1 implements for $2^5$, $2^7$ and $2^9$ nodes, for the seven targets in \cref{tab:factor} and for the target errors $10^{-3}$, $10^{-6}$ and $10^{-9}$. We include the finite tables, the two truncated series and the rounding of all numbers, and we compare the result with the exact Jacobi transform in operator norm. In all $63$ cases, the error is at most $0.26$ times the target error (\cref{fig:tests}a). The tables are small. For the error $10^{-3}$, they contain between $164$ and $452$ numbers with $16$ to $20$ bits. For the error $10^{-9}$, they contain at most $760$ numbers with at most $40$ bits.

\paragraph{All qubits.} We also simulate the state of all qubits, including all ancillas, for $8$, $16$ and $32$ nodes. The registers then contain between $14$ and $19$ qubits. We apply the Fourier transforms gate by gate, and we count them. In all $21$ cases, there are exactly $M$ Fourier transforms, and the result agrees with the Jacobi transform up to an error of less than $10^{-8}$. All ancillas return to $|0\rangle$ up to an amplitude of about $10^{-8}$.

\paragraph{The errors do not add up.} By \cref{lem:amplify}, the error of the complete circuit is at most about twice the error of a single use, no matter how many uses there are. We test this with truncated Fourier transforms (\cref{fig:tests}b). The error of the complete circuit is at most $1.04$ times the error of a single use for all seven targets, although there are up to $11$ uses.

\paragraph{Limits of these tests.} We have not compiled the circuit. So we know the number of Fourier transforms, but not the total number of gates for a given $n$. In the simulation of all qubits, we apply the rotations that depend on a label as exact matrices. For more than $10$ qubits, the values of $\Lambda_N$ in \cref{tab:factor,fig:factor} come from samples of the entries, so they are estimates. We describe all methods and further checks in \cref{app:numerics}.

\section{Outlook}\label{sec:outlook}

We have shown that, at a fixed error, every Jacobi transform costs as much as a Fourier transform, up to a constant factor. The reason is that the polynomials are waves with a shifted phase, and that the shift is a product of a number for the degree and a number for the node. We can also read our result as a statement about the matrices. A Jacobi transform on $2^n$ nodes has $4^n$ entries. Nevertheless, for each precision, a fixed amount of data is enough to describe how it differs from the cosine transform, no matter how large $n$ is. These data consist of a phase that is linear in the angle and of a table for the two ends of the interval.

Several questions remain open.
\begin{itemize}[leftmargin=1.5em,topsep=2pt,itemsep=2pt]
\item \emph{Is one Fourier transform enough?} For the Legendre polynomials, our circuit contains three Fourier transforms. In each use, a part of the amplitude is lost because the waves and the ends are encoded in two branches. Could we correct the ends with an additional rotation, such that no amplification is necessary?
\item \emph{How many further gates do we need?} We have proved only that their number is of the order of $n$. When we compile the circuit, we will learn from which size on the Fourier transforms dominate the cost.
\item \emph{What happens for large parameters?} The number of Fourier transforms grows roughly in proportion to the larger parameter. In this case, the polynomials are not waves in a large region near the end, but in a part of this region they are almost zero. A better description of this region could lower the number.
\item \emph{Which other weights can we treat in this way?} The calculation in \cref{eq:whyproduct} holds for every family of waves whose shift does not depend on the degree. By classical results on orthogonal polynomials, this is approximately true for many other weights on an interval, for example for a Jacobi weight that is multiplied by a positive analytic function~\cite[Chapter~XII]{Sze39}. One Fourier transform would then again give the main part, and we would have to find a table for the ends.
\item \emph{Where do paths remain useful?} For the polynomials of Hahn, circuits that follow a path are known~\cite{SB26,SH26,GK26a}. If these polynomials are also waves with a simple phase, then a single step could be better there, too.
\end{itemize}

Because the Fourier transform is cheap, functions on a circle are easy to handle in quantum algorithms. With transforms of this kind, functions on an interval can become equally easy, and we can choose the basis that fits the behaviour of a problem at the ends.

\appendix
% Newer versions of LaTeX need the next two lines to print "Appendix A" and not "Section A".
\crefalias{section}{appendix}
\crefalias{subsection}{subappendix}
\section*{Guide to the appendices}
\addcontentsline{toc}{section}{Guide to the appendices}

The appendices contain the complete proofs. Apart from the Fourier transform of linear size~\cite{MEB26}, we use only classical facts about Jacobi polynomials, analytic functions and circuits.
\begin{itemize}[leftmargin=1.5em,topsep=2pt,itemsep=1pt]
\item For the signal and the equation of the nodes (\cref{thm:signal}), read \cref{app:signal}. In \cref{app:bounds}, we show that the signal is close to one away from the ends, and that the nodes have small and smooth displacements.
\item For the main new step, read \cref{app:remainder}. There, we write the phase as a product, and we prove the bound on the remainder (\cref{thm:remainder}). In \cref{app:entries}, we compute the entries of the remainder from a table whose size does not depend on $N$.
\item For the complete circuit (\cref{thm:main,cor:gates,prop:lower}), read \cref{app:circuit}. For the constant factor (\cref{thm:factor}), continue with \cref{app:factor}.
\item For the product formula (\cref{thm:product}) and the best path, read \cref{app:paths}. This appendix is not necessary for the main result.
\item To reproduce the numerical tests, read \cref{app:numerics}.
\end{itemize}
A reader who wants to see only why the cost does not grow with $N$ can start with \cref{app:remainder} and then read \cref{lem:oneuse,lem:profile,lem:amplify}. We collect the notation in \cref{tab:notation}. The constants $c,C>0$ may change from line to line.

\begin{table}[!ht]
\centering
\small
\caption{\textbf{Notation.} The symbols in the last group occur only in \cref{sec:path,app:paths}, where all parameters depend on the point $s$ of a path.}
\label{tab:notation}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$n$, $N=2^n$ & number of qubits; number of nodes and of degrees\\
$\rho$, $\nu_k$, $\nu$ & $\rho=\frac{\alpha+\beta+1}2$, $\nu_k=k+\rho$, $\nu=\nu_N$\\
$\chi$, $\chi'$ & shifts at the two ends, $\chi=(2\alpha+1)\frac\pi4$ and $\chi'=(2\beta+1)\frac\pi4$\\
$w$; $p_k$; $P_k$, $h_k$ & weight; orthonormal and classical polynomials; squared norms\\
$x_j=\cos\theta_j$, $\lambda_j$ & Gauss nodes and weights, $0\le j<N$\\
$V$; $\mathsf C$, $\mathsf S$ & Jacobi transform; cosine transform and sine transform, \cref{eq:cossin}\\
$S_k(\theta)$, $F_k(\theta)$ & weighted polynomial, \cref{eq:Sk}; its signal, \cref{eq:Fk}\\
$A(v,\theta)$, $g_k$ & fixed function in the signal, \cref{eq:Adef}; its factor, \cref{eq:gk}\\
$\delta_j$ & displacement of the node $j$ from a uniform grid, \cref{eq:delta}\\
$\ell_j=\min(j+1,N-j)$, $d_k=k+1$ & distances of the labels from the ends\\
\midrule
$a_kb_j$ & phase of the main part beyond the cosine transform, \cref{eq:ab}\\
$L$, $R$ & main part and remainder of $V$, \cref{eq:main}\\
$\gamma$, $f_a$ & exponent in the bound on $R$; limit of $R$ near an end, \cref{eq:fa}\\
$j=(e,i)$; $\sigma$, $R'$ & end and position; sum or difference of both ends, \cref{eq:Rprime}\\
$X(k)$, $Y(j)$ & vectors that encode the phase, \cref{eq:phaseenc}\\
$P_k(\sigma,i)$, $Q_{\sigma i}(k)$ & weights for the remainder, \cref{lem:oneuse}\\
$\FT$; $W$, $M$ & Fourier transform; circuit for one use, number of uses\\
$\Lambda$; $\Lambda_N$, $\Lambda_\infty$ & normalization; its smallest value; lower bound for large $N$, \cref{eq:middle}\\
$\eps$; $\eta$, $\xi$ & error of the transform; errors of the numbers and of one use\\
\midrule
$\Udeg,\Unode$; $\Gdeg,\Gnode$ & two flows; their generators, \cref{eq:Gdeg,eq:Gnode}\\
$\mathsf T^\pm$; $\Rdeg,\Rnode$ & large parts of the generators, \cref{eq:Tpm}; remainders, \cref{eq:splitting}\\
$\omega_j=N\dot\theta_j$, $\psi$ & velocity of the node $j$; rate at which the phase changes, \cref{eq:psi}\\
$\absnorm G$; $\Ideg,\Inode$ & norm of the matrix with the entries $|G_{kl}|$; lengths, \cref{eq:lengths}\\
$r_1,r_2$; $K_1,K_2$ & numbers of segments; orders of the series, \cref{eq:pathcount}\\
\bottomrule
\end{tabular}
\end{table}

\section{One signal for all degrees and all nodes}\label{app:signal}

In this appendix, we prove \cref{thm:signal}. The idea is to write the polynomial and its function of the second kind as one integral, and to choose the path of integration such that the dependence on the degree becomes trivial.

We fix real $\alpha,\beta>-1$ and a degree $k\ge0$, and we recall that $\rho=\frac{\alpha+\beta+1}2$, $\nu_k=k+\rho$ and $\chi=(2\alpha+1)\frac\pi4$. Let $P_k=P_k^{(\alpha,\beta)}$ be the classical Jacobi polynomial and $h_k$ its squared norm, so that $p_k=P_k/\sqrt{h_k}$. With $P_k(1)=(\alpha+1)_k/k!$, we have~\cite{Sze39}
\begin{equation}\label{eq:hk}
h_k=\frac{2^{2\rho}}{2\nu_k}\,\frac{\Gamma(k+\alpha+1)\,\Gamma(k+\beta+1)}{k!\;\Gamma(k+2\rho)},\qquad p_k(1)^2=\frac{2\nu_k}{2^{2\rho}\,\Gamma(\alpha+1)^2}\,\frac{\Gamma(k+\alpha+1)\,\Gamma(k+2\rho)}{k!\;\Gamma(k+\beta+1)},
\end{equation}
where $2\nu_0\,\Gamma(2\rho)$ for $k=0$ means $\Gamma(2\rho+1)$. For $0<\theta<\pi$ and real $v$, let $z=e^{\ii\theta}$ and
\begin{equation}\label{eq:Adef}
\begin{gathered}
r(v)=\sqrt{1-z^2+v^2},\qquad\tau(v)=\frac{z+v\,r(v)}{1+v^2},\qquad B_\mp(v)=\sqrt{1+v^2}\;\frac{1\mp\tau(v)}{1\mp z},\\
A(v,\theta)=B_-(v)^\alpha\,B_+(v)^\beta\,\frac{r(0)}{r(v)},
\end{gathered}
\end{equation}
where the root $r(v)$ is the principal one, and the powers are continuous in $v$ and equal to one at $v=0$. So $A(0,\theta)=1$, and $A$ does not depend on the degree. The signal is
\begin{equation}\label{eq:Fk}
F_k(\theta)=c_k\int_{-\infty}^\infty\frac{A(v,\theta)}{(1+v^2)^{\nu_k+\frac12}}\,\dd v,\qquad c_k=\frac{2^\rho}{\sqrt{2\pi h_k}} .
\end{equation}

\paragraph{Step 1: Rodrigues' formula.} For $y\notin[-1,1]$, let
\begin{equation}\label{eq:qdef}
q_k(y)=\int_{-1}^1\frac{P_k(\tau)\,w(\tau)}{y-\tau}\,\dd\tau ,
\end{equation}
and for $-1<x<1$, let $q_k(x-\ii0)$ be the limit of $q_k(y)$ as $y$ approaches $x$ from the lower half-plane. By the Plemelj formula, $\Im q_k(x-\ii0)=\pi w(x)P_k(x)$, and $\Re q_k(x-\ii0)$ is the principal value of the integral. We insert $w(\tau)P_k(\tau)=\frac{(-1)^k}{2^kk!}\frac{\dd^k}{\dd\tau^k}\big[(1-\tau)^{k+\alpha}(1+\tau)^{k+\beta}\big]$ into \cref{eq:qdef} and integrate by parts $k$ times. The boundary terms vanish because $\alpha,\beta>-1$. With $\frac{\dd^k}{\dd\tau^k}\frac1{y-\tau}=\frac{k!}{(y-\tau)^{k+1}}$, we obtain
\begin{equation}\label{eq:C1}
q_k(y)=\int_{-1}^1w(\tau)\left[\frac{1-\tau^2}{2(y-\tau)}\right]^{k}\frac{\dd\tau}{y-\tau}.
\end{equation}

\paragraph{Step 2: the path of integration.} Let $x=\cos\theta$ with $0<\theta<\pi$, and let $z=e^{\ii\theta}$. The integrand of \cref{eq:C1} is analytic in $\tau$ in the upper half-plane. When $y$ approaches $x$ from below, the pole at $\tau=y$ stays below the interval, so we may replace the interval by any path from $-1$ to $1$ in the upper half-plane and then set $y=x$. The bracket has a saddle point at $\tau=z$, where its value is also $z$. We choose the path through this point on which the phase of the bracket is constant,
\begin{equation}\label{eq:path}
\frac{1-\tau^2}{2(\cos\theta-\tau)}=\frac z{1+v^2},\qquad v\in\mathbb R .
\end{equation}
With $\zeta=(1+v^2)/z$, this equation is $\zeta\tau^2-2\tau+2x-\zeta=0$. Since $2x=z+1/z$, its discriminant is $1-\zeta(2x-\zeta)=v^2(1-z^2+v^2)/z^2$, and the solutions are the functions $\tau(v)$ in \cref{eq:Adef} with $v\in\mathbb R$. Here $\Re(1-z^2)=2\sin^2\theta>0$, so the principal root $r(v)$ is analytic and even in $v$. The path has the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=2em,topsep=2pt,itemsep=1pt]
\item $\tau(v)\to\pm1$ as $v\to\pm\infty$, because $r(v)/|v|\to1$. Moreover, $\tau(0)=z$.
\item $\Im\tau(v)>0$ for all real $v$. If $\tau(v)$ were real, then the left side of \cref{eq:path} would be real, but the right side is not. So $\Im\tau(v)$ does not change its sign, and it is positive at $v=0$.
\item By implicit differentiation, $\frac{\dd\tau}{\dd v}=\frac{1-\tau^2}{r(v)}$, and with \cref{eq:path},
\begin{equation}\label{eq:dtau}
\frac{\dd\tau}{x-\tau}=\frac{2z}{1+v^2}\,\frac{\dd v}{r(v)} .
\end{equation}
\item The two solutions for $v$ and $-v$ satisfy $\big(1\mp\tau(v)\big)\big(1\mp\tau(-v)\big)=(1\mp z)^2/(1+v^2)$ by the formulas for the sum and the product of the roots. In terms of $B_\mp$, this is
\begin{equation}\label{eq:Bsym}
B_-(v)\,B_-(-v)=B_+(v)\,B_+(-v)=1 .
\end{equation}
\end{enumerate}
We insert \cref{eq:path,eq:dtau} into \cref{eq:C1} and obtain
\begin{equation}\label{eq:C2}
q_k(x-\ii0)=2z^{k+1}\int_{-\infty}^\infty\frac{\big(1-\tau(v)\big)^\alpha\big(1+\tau(v)\big)^\beta}{r(v)\,(1+v^2)^{k+1}}\,\dd v .
\end{equation}

\paragraph{Step 3: the signal.} We write $1\mp\tau(v)=(1\mp z)B_\mp(v)/\sqrt{1+v^2}$. Then the integrand of \cref{eq:C2} is the constant $(1-z)^\alpha(1+z)^\beta/r(0)$ times $A(v,\theta)(1+v^2)^{-\nu_k-\frac12}$, because $k+1+\frac{\alpha+\beta}2=\nu_k+\frac12$. By \cref{eq:Bsym} and the limits in (i), $A(v,\theta)$ is of order $|v|^{\beta-\alpha-1}$ for $v\to\infty$ and of order $|v|^{\alpha-\beta-1}$ for $v\to-\infty$. The integrand of \cref{eq:Fk} is therefore of order $|v|^{-2k-3-2\min(\alpha,\beta)}$, and the integral converges for every $k\ge0$. The constant follows from
\begin{equation*}
1-z=2\sin\tfrac\theta2\;e^{\ii(\theta-\pi)/2},\qquad1+z=2\cos\tfrac\theta2\;e^{\ii\theta/2},\qquad r(0)=\sqrt{1-z^2}=\sqrt{2\sin\theta}\;e^{\ii(\theta/2-\pi/4)} .
\end{equation*}
We collect the phases, $(k+1)\theta+\alpha\frac{\theta-\pi}2+\beta\frac\theta2-\frac\theta2+\frac\pi4=\nu_k\theta-\chi+\frac\pi2$, and the moduli, and we use $w(\cos\theta)=2^{\alpha+\beta}\sin^{2\alpha}\frac\theta2\cos^{2\beta}\frac\theta2$. The result is the exact formula
\begin{equation}\label{eq:signal}
q_k(x-\ii0)=2^\rho\sqrt{\frac{w(x)}{\sin\theta}}\;\frac{\ii\,e^{\ii(\nu_k\theta-\chi)}F_k(\theta)}{c_k} .
\end{equation}
Its imaginary part is $\pi w(x)P_k(x)$. We multiply by $\frac{c_k}{2^\rho}\sqrt{\sin\theta/w}$ and obtain part (a) of the theorem.

\paragraph{Step 4: the phase increases.} The functions $P_k$ and $q_k(x-\ii0)/w$ solve the Jacobi differential equation, whose self-adjoint form is $(w(1-x^2)f')'+k(k+2\rho)wf=0$~\cite{Sze39}. The Wronskian of two solutions is therefore a constant divided by $w(1-x^2)$. We find the constant from the behaviour at large $y$, where $P_k(y)\sim\mathsf k_k\,y^k$ and $q_k(y)\sim(h_k/\mathsf k_k)\,y^{-k-1}$ with the leading coefficient $\mathsf k_k$ of $P_k$. With $\tilde P_k=\Re q_k(x-\ii0)/w$, this gives
\begin{equation}\label{eq:wronskian}
P_k\,\tilde P_k'-P_k'\,\tilde P_k=\frac{2\nu_kh_k}{(1-x^2)\,w(x)} .
\end{equation}
Let $U(\theta)=e^{\ii(\nu_k\theta-\chi)}F_k(\theta)$. By \cref{eq:signal}, $\Re U=\sqrt{\frac{\pi w\sin\theta}{2h_k}}\,P_k$ and $\Im U=-\sqrt{\frac{w\sin\theta}{2\pi h_k}}\,\tilde P_k$. With $\frac{\dd x}{\dd\theta}=-\sin\theta$, \cref{eq:wronskian} becomes
\begin{equation}\label{eq:slope}
\Im\big(\overline U\,U'\big)=\nu_k,\qquad\text{and therefore}\qquad\frac{\dd}{\dd\theta}\big[\nu_k\theta+\arg F_k(\theta)\big]=\frac{\nu_k}{|F_k(\theta)|^2}
\end{equation}
for $k\ge1$. In this case, $\nu_k>0$, so $F_k$ has no zeros on $(0,\pi)$, and the phase in \cref{eq:slope} is strictly increasing.

\paragraph{Step 5: counting the nodes.} Let $k=N\ge1$ and $\Psi(\theta)=\nu\theta+\arg F_N(\theta)$. By part (a), $P_N(\cos\theta)$ vanishes exactly when $\Psi(\theta)-\chi$ is an odd multiple of $\frac\pi2$. Since $\Psi$ is increasing, the $N$ zeros correspond to consecutive odd multiples. Hence there is an integer $m$ such that $\Psi(\theta_j)=\pi(j+\frac12+m)+\chi$ for $0\le j<N$. We define $\arg F_N$ on the simply connected set $(0,\pi)\times(-1,\infty)^2$ of triples $(\theta,\alpha,\beta)$ as the continuous branch that vanishes at $\alpha=\beta=-\frac12$, where $F_N=1$. Then $m$ is a continuous function of $(\alpha,\beta)$ with integer values, so it is constant. At $\alpha=\beta=-\frac12$, we have $\Psi=N\theta$, $\chi=0$ and $\theta_j=\pi(j+\frac12)/N$, and therefore $m=0$. So we have proved part (b).

It remains to check that $F_k=1$ at $\alpha=\beta=-\frac12$ for $k\ge1$. There, $P_k(\cos\theta)=P_k(1)\cos k\theta$ and $h_k=\frac\pi2P_k(1)^2$, so $c_k=1/(\pi P_k(1))$. The principal value of $\int_{-1}^1\frac{P_k(\tau)w(\tau)}{x-\tau}\dd\tau$ is $-\pi P_k(1)\sin(k\theta)/\sin\theta$. Hence $q_k(x-\ii0)=\ii\pi P_k(1)\,e^{\ii k\theta}/\sin\theta$. Here $\sqrt{w/\sin\theta}=1/\sin\theta$, so \cref{eq:signal} gives $F_k=1$. For $k=0$, we have $h_0=\pi$, and the same calculation gives $F_0=1/\sqrt2$.

\paragraph{Step 6: the entries.} The Lagrange basis on the nodes gives $\lambda_j=-q_N(x_j)/P_N'(x_j)$, which is $-w\tilde P_N/P_N'$ at $x_j$. At a node, \cref{eq:wronskian} reads $-P_N'\tilde P_N=2\nu h_N/((1-x_j^2)w)$. We eliminate $P_N'$, and we use $|F_N|^2=(\Im U)^2=\frac{w\sin\theta}{2\pi h_N}\tilde P_N^2$ at the node. This gives
\begin{equation}\label{eq:weights}
\lambda_j=\frac{(1-x_j^2)\,w(x_j)^2\,\tilde P_N(x_j)^2}{2\nu h_N}=\frac\pi\nu\,w(x_j)\sin\theta_j\,|F_N(\theta_j)|^2 .
\end{equation}
Then $V_{kj}=\sqrt{\lambda_j}\,p_k(x_j)=\sqrt{2/\nu}\,|F_N(\theta_j)|\,S_k(\theta_j)$ by the definition of $S_k$. This is part (c).\qed

\paragraph{Reflection.} The map $\theta\mapsto\pi-\theta$ replaces $z$ by $-\bar z$ and $\tau(v)$ by $-\overline{\tau(-v)}$. With \cref{eq:Adef}, it follows that
\begin{equation}\label{eq:reflect}
F_k^{(\beta,\alpha)}(\pi-\theta)=\overline{F_k^{(\alpha,\beta)}(\theta)} .
\end{equation}
So a statement about the end $\theta=0$ for all $\alpha,\beta>-1$ is also a statement about the end $\theta=\pi$.

\paragraph{The signal as an average.} Let $k\ge1$. The function $(1+v^2)^{-\nu_k-\frac12}$ is integrable, and we divide it by its integral to obtain a probability density. We write $\langle\,\cdot\,\rangle_k$ for the average over this density. Then
\begin{equation}\label{eq:average}
F_k(\theta)=g_k\,\big\langle A(v,\theta)\big\rangle_k,\qquad g_k=c_k\,\frac{\sqrt\pi\,\Gamma(\nu_k)}{\Gamma(\nu_k+\frac12)},\qquad\langle v^{2m}\rangle_k=\frac{\Gamma(m+\frac12)\,\Gamma(\nu_k-m)}{\Gamma(\frac12)\,\Gamma(\nu_k)}\quad(m<\nu_k).
\end{equation}
By \cref{eq:hk},
\begin{equation}\label{eq:gk}
g_k^2=\frac{\Gamma(k+2\rho)\,\Gamma(k+1)}{\Gamma(k+\alpha+1)\,\Gamma(k+\beta+1)}\cdot\frac{\nu_k\,\Gamma(\nu_k)^2}{\Gamma(\nu_k+\frac12)^2},
\end{equation}
and by Stirling's formula, $|g_k-1|\le C/k$ with a constant $C$ that is uniform for $(\alpha,\beta)$ in compact sets.

\begin{remark}[The same signal in other forms]\label{rem:other}
The substitution $\zeta=(1+v^2)/z$ from Step 2 turns \cref{eq:C2} into an integral of the generating function $\sum_kP_k(x)\zeta^k$ along the two sides of the ray from its branch point $1/z$ to infinity. We can also start from this function. By Cauchy's formula, its coefficient $P_k(x)$ is a contour integral around $\zeta=0$. We move the contour outwards until it runs along both sides of the two rays from the branch points $z$ and $1/z$ to infinity. This gives part (a) of \cref{thm:signal} again. However, the function of the second kind gives more information. With its help, we see that the phase increases strictly, and for this reason, \cref{eq:node} holds for all nodes, also for those at the ends. The phase $\Psi$ is also a nonoscillatory phase function of the Jacobi differential equation. In the classical algorithm of Ref.~\cite{BY20}, such a function comes from the numerical solution of a differential equation. The nodes and the weights then follow from the inverse of the phase and from its derivative.
\end{remark}

\section{Bounds on the signal and on the nodes}\label{app:bounds}

In this appendix, we collect the bounds that we need for the remainder and for the circuit. We fix the target $(\alpha,\beta)$. Let $\Rect\subset(-1,\infty)^2$ be the closed rectangle in which $(-\frac12,-\frac12)$ and the target are opposite corners. The letters $C$ and $c$ denote positive constants that depend only on the target. They may change from line to line, but they never depend on $N$, on a label or on a degree.

The idea is as follows. In the average \cref{eq:average}, only values of $v$ of order $1/\sqrt k$ matter. The function $A(v,\theta)$ varies with $v$ on the scale $\sqrt{\sin\theta}$, because its singularity closest to $v=0$ is the branch point of the root $r(v)$ at $|v|=\sqrt{2\sin\theta}$. So the average differs from $A(0,\theta)=1$ by an amount of order $1/(k\sin\theta)$. The same estimate holds for complex angles within a distance of a small multiple of $\sin\theta$. A bounded analytic function varies on the scale of the radius of the disc on which it is defined, so $F_k$ varies slowly.

\subsection{The signal}

\begin{lemma}[The fixed function]\label{lem:A}
There are constants $C$ and $p$ such that the following holds for every $\theta_*\in(0,\pi)$ with $\Delta=\sin\theta_*$, for all $(\alpha,\beta)\in\Rect$, and for all complex $\theta$ with $|\theta-\theta_*|\le\Delta/16$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,topsep=2pt,itemsep=1pt]
\item $A(v,\theta)$ is analytic in $\theta$, and $|A(v,\theta)|\le C(1+v^2/\Delta)^p$ for all real $v$.
\item $A(v,\theta)$ is analytic in $v$ for complex $v$ with $|v|^2<\Delta/16$, and $|A(v,\theta)|\le C$ there.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $z=e^{\ii\theta}$ and $z_*=e^{\ii\theta_*}$.

\emph{The numbers $1\mp z$.} We have $\Delta=\frac12|1-z_*||1+z_*|$ and $|1\pm z_*|\le2$, so $\Delta\le|1\mp z_*|$. On the disc, $|z-z_*|\le\Delta/15$. Hence $1\mp z=(1\mp z_*)(1+\epsilon_\mp)$ with $|\epsilon_\mp|\le\frac1{15}$. Since $|1-z_*^2|=2\Delta$ and $|\arg(1-z_*^2)|<\frac\pi2$, it follows that
\begin{equation}\label{eq:D1}
|1\mp z|\ge\tfrac{14}{15}\Delta,\qquad1.7\,\Delta\le|1-z^2|\le2.3\,\Delta,\qquad|\arg(1-z^2)|\le\tfrac\pi2+0.14 .
\end{equation}

\emph{The root.} By the last bound, $1-z^2+v^2$ does not meet the negative real axis for real $v$, so the principal root $r(v)$ is analytic in $\theta$. The same bound gives $|r(v)|^2\ge0.9\max(v^2,|1-z^2|)$, and hence $|r(0)/r(v)|\le2$.

\emph{The two factors.} From $(1+v^2)(1\mp\tau(v))=1\mp z+v^2\mp v\,r(v)$, we obtain
\begin{equation*}
\sqrt{1+v^2}\;B_\mp(v)=1+\frac{v^2\mp v\,r(v)}{1\mp z},\qquad|v\,r(v)|\le|v|\big(|v|+|1-z^2|^{1/2}\big)\le\tfrac32v^2+\tfrac12|1-z^2| ,
\end{equation*}
and $|1-z^2|\le2.2\,|1\mp z|$. Hence $|B_\mp(v)|\le\frac52(1+v^2/|1\mp z|)\le3(1+v^2/\Delta)$ by \cref{eq:D1}. This upper bound at $-v$ and \cref{eq:Bsym} give a lower bound at $v$. Together,
\begin{equation}\label{eq:D3}
\big|\log|B_\mp(v)|\big|\le\log\big[3(1+v^2/\Delta)\big].
\end{equation}
By \cref{eq:Bsym}, $B_\mp$ has no zeros, so its powers are analytic in $\theta$. Since $\alpha$ and $\beta$ are real, \cref{eq:D3} gives $|B_-^\alpha B_+^\beta|\le[3(1+v^2/\Delta)]^{|\alpha|+|\beta|}$. So we have proved (i).

\emph{Small complex $v$.} Let $|v|^2<\Delta/16$. By \cref{eq:D1}, $|v^2/(1-z^2)|\le\frac1{27}$, so $r(v)=r(0)\big(1+\frac{v^2}{1-z^2}\big)^{1/2}$ is analytic in $v$. Moreover, $|\sqrt{1+v^2}\,B_\mp(v)-1|=|v^2\mp v\,r(v)|/|1\mp z|\le\frac12$. So the logarithms of $B_\mp$ are analytic and bounded by a constant, and (ii) follows.
\end{proof}

\begin{lemma}[The signal is close to one]\label{lem:F}
Let $c_0>0$. There are constants $K_0,C,c$, which also depend on $c_0$, such that the following holds for all $k\ge K_0$, all $(\alpha,\beta)\in\Rect$ and all $\theta_*\in(0,\pi)$ with $k\Delta\ge c_0$, where $\Delta=\sin\theta_*$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,topsep=2pt,itemsep=1pt]
\item $F_k$ is analytic in $\theta$ for $|\theta-\theta_*|<\Delta/16$, and $|F_k(\theta)-1|\le C/(k\Delta)$ there.
\item $c\le|F_k(\theta_*)|\le C$, and the derivative of $\nu_k\theta+\arg F_k(\theta)$ at $\theta_*$ lies between $ck$ and $Ck$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $A_{\mathrm{ev}}(v,\theta)=\frac12[A(v,\theta)+A(-v,\theta)]$. The density in \cref{eq:average} is even, so $F_k/g_k$ is the average of $A_{\mathrm{ev}}$. By \cref{lem:A}(ii), $A_{\mathrm{ev}}$ is an analytic and bounded function of $v^2$ for $|v^2|<\Delta/16$, and $A_{\mathrm{ev}}(0,\theta)=1$. The Schwarz lemma gives $|A_{\mathrm{ev}}-1|\le Cv^2/\Delta$ there. For larger real $v$, we use \cref{lem:A}(i). For all real $v$, we obtain
\begin{equation}\label{eq:D5}
|A_{\mathrm{ev}}(v,\theta)-1|\le C\,\frac{v^2}\Delta\Big(1+\frac{v^2}\Delta\Big)^p .
\end{equation}
By \cref{eq:average}, $\langle v^{2m}\rangle_k\le C_mk^{-m}$ for $k\ge2m+1$. Hence $|F_k/g_k-1|\le C\big[(k\Delta)^{-1}+(k\Delta)^{-p-1}\big]\le C/(k\Delta)$ for $k\ge2p+3$, because $k\Delta\ge c_0$. With $|g_k-1|\le C/k$, we obtain (i). The integral converges uniformly in $\theta$, so $F_k$ is analytic.

For (ii), let $U=e^{\ii(\nu_k\theta-\chi)}F_k$. By (i), $|F_k|\le C$, and by Cauchy's estimate, $|F_k'(\theta_*)|\le C/\Delta\le Ck$. So $|U'(\theta_*)|\le Ck$. On the other hand, $\Im(\overline UU')=\nu_k\ge ck$ by \cref{eq:slope}. Hence $|F_k|=|U|\ge\nu_k/|U'|\ge c$. The derivative of the phase is $\nu_k/|F_k|^2$, and its bounds follow.
\end{proof}

For the finitely many degrees $1\le k<K_0$, $F_k$ is analytic in a complex neighbourhood of $(0,\pi)$, and it has no zeros on $(0,\pi)$ by \cref{app:signal}. Hence the bounds of \cref{lem:F}(ii) hold on every compact subset of $(0,\pi)$, with constants that depend on $k$ and on the subset.

\subsection{The nodes}

For a real label $t\in[0,N-1]$, let $\theta(t)$ be the solution of $\Psi(\theta)=\pi(t+\frac12)+\chi$ with $\Psi(\theta)=\nu\theta+\arg F_N(\theta)$, and let $\ell_t=\min(t+1,N-t)$ be the distance of $t$ from the nearer end.

\begin{lemma}[Positions]\label{lem:nodes}
For all $N\ge2$ and all real labels $t\in[0,N-1]$, the following holds.
\begin{enumerate}[label=(\roman*),leftmargin=2em,topsep=2pt,itemsep=1pt]
\item $\theta(t)$ lies between $c\,\frac{t+1}N$ and $C\,\frac{t+1}N$, and $\pi-\theta(t)$ lies between $c\,\frac{N-t}N$ and $C\,\frac{N-t}N$. Consequently, $c\,\ell_t\le N\sin\theta(t)\le C\,\ell_t$.
\item $\Psi'(\theta(t))$ lies between $cN$ and $CN$, and $|\arg F_N(\theta(t))|\le C$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The first and the last node.} With $y=\sin^2\frac\theta2$, we have
\begin{equation}\label{eq:hyper}
\frac{P_k(\cos\theta)}{P_k(1)}=\sum_{m=0}^k\frac{(-k)_m\,(k+2\rho)_m}{(\alpha+1)_m\,m!}\,y^m .
\end{equation}
For $1\le m\le k$, the coefficient of $y^m$ has a modulus of at most $C(Ck^2)^m/m!$. We set $k=N$. The sum differs from one by at most $C(e^{CN^2y}-1)$, which is less than one if $N\theta$ is small enough. Hence $\theta_0\ge c/N$. By the reflection $x\mapsto-x$, which exchanges $\alpha$ and $\beta$, $\pi-\theta_{N-1}\ge c/N$ as well. Therefore, there is a constant $c_0>0$ such that $N\sin\theta\ge c_0$ for all $\theta\in[\theta_0,\theta_{N-1}]$. This holds uniformly on $\Rect$. With this constant in \cref{lem:F}, and with the remark after \cref{lem:F} for $N<K_0$, we obtain the bounds on $\Psi'$ and $|F_N|\ge c$ on $[\theta_0,\theta_{N-1}]$ for all $N\ge2$.

\emph{The branch of the argument.} By \cref{lem:F}(i), there is a constant $C'$ such that $|F_N-1|\le\frac12$ when $N\sin\theta\ge C'$ and $N\ge K_0$. This set of triples $(\theta,\alpha,\beta)$ with $(\alpha,\beta)\in\Rect$ is connected and contains the point $\alpha=\beta=-\frac12$, where $\arg F_N=0$. So $|\arg F_N|\le\frac\pi6$ on this set, and $\arg F_N$ is the argument of the principal logarithm there. The remaining angles in $[\theta_0,\theta_{N-1}]$ lie within a distance of order $1/N$ from this set. Since $|\frac\dd{\dd\theta}\arg F_N|=|\Psi'-\nu|\le CN$, the phase $\arg F_N$ is bounded there as well.

\emph{The positions.} From $\nu\theta(t)=\pi(t+\frac12)+\chi-\arg F_N$, we obtain $\theta(t)\le C(t+1)/N$. From $\theta(t)=\theta_0+\int_0^t\pi/\Psi'\,\dd t'$, we obtain $\theta(t)\ge c(t+1)/N$. The bounds on $\pi-\theta(t)$ follow by reflection. Since $\sin\theta$ lies between $\frac2\pi\min(\theta,\pi-\theta)$ and $\min(\theta,\pi-\theta)$, we have proved (i) for $N\ge K_0$. Compactness gives the claims for the remaining $N$.
\end{proof}

\begin{proposition}[Corrections are small and smooth]\label{prop:delta}
Let $N\ge2$ and $t_0\in[0,N-1]$. The functions
\begin{equation*}
\delta(t)=\tfrac1\pi\arg F_N(\theta(t))\qquad\text{and}\qquad\log|F_N(\theta(t))|
\end{equation*}
extend to analytic functions for complex $t$ with $|t-t_0|\le c\,\ell_{t_0}$, and there both of them have a modulus of at most $C/\ell_{t_0}$. The derivatives with respect to $t$ are at most $C/\ell_t^2$ for real $t$.
\end{proposition}

\begin{proof}
We first assume that $N\ge K_0$ with the constant from \cref{lem:F}. Let $\theta_*=\theta(t_0)$ and $\Delta=\sin\theta_*$. By \cref{lem:nodes}(i), $N\Delta$ lies between two constants times $\ell_{t_0}$.

\emph{The phase for complex angles.} By \cref{lem:F} and Cauchy's estimate, there is a constant $c$ such that $F_N(\theta)$ differs from $F_N(\theta_*)$ by at most half of $|F_N(\theta_*)|$ for $|\theta-\theta_*|\le c\,\Delta$. So $\log F_N$ is analytic there, and we choose the branch with $\Im\log F_N(\theta_*)=\arg F_N(\theta_*)$. The functions
\begin{equation}\label{eq:Phi}
\Phi(\theta)=\frac1{2\ii}\Big[\log F_N(\theta)-\overline{\log F_N(\bar\theta)}\,\Big],\qquad\Phi_1(\theta)=\frac12\Big[\log F_N(\theta)+\overline{\log F_N(\bar\theta)}\,\Big]
\end{equation}
are analytic and bounded by a constant. At real angles, they are equal to $\arg F_N$ and to $\log|F_N|$.

\emph{The equation in scaled variables.} For complex $\theta=\theta_*+\Delta\,\xi$ and $t=t_0+N\Delta\,y$, let
\begin{equation*}
\mathcal G(\xi,y)=\frac1{N\Delta}\Big[\nu\,\theta+\Phi(\theta)-\pi\big(t+\tfrac12\big)-\chi\Big] .
\end{equation*}
By the choice of $\theta_*$, $\mathcal G(0,0)=0$. For $|\xi|\le c$ and $|y|\le1$, $\mathcal G$ is analytic and bounded by a constant. The derivative $\partial_\xi\mathcal G(0,0)=\Psi'(\theta_*)/N$ lies between two positive constants. By Rouch\'e's theorem, there are constants $c'$ and $c''$ such that, for $|y|\le c'$, the equation $\mathcal G=0$ has exactly one solution $\xi$ with $|\xi|\le c''$, and this solution is analytic in $y$. At real arguments, it is the real solution $\theta(t)$. It follows that $\theta(t)$ extends analytically to $|t-t_0|\le c'N\Delta$, and so do $\delta(t)=\Phi(\theta(t))/\pi$ and $\log|F_N(\theta(t))|=\Phi_1(\theta(t))$. Both functions are bounded by a constant.

\emph{The size.} By \cref{lem:F}(i), $|F_N-1|\le C/\ell_{t_0}$ for all angles that occur in $\Phi$ and $\Phi_1$. If $\ell_{t_0}$ is larger than a certain constant, then $|F_N-1|\le\frac12$, and the logarithm in \cref{eq:Phi} is the principal one by the proof of \cref{lem:nodes}. Hence $|\log F_N|\le2\,|F_N-1|\le C/\ell_{t_0}$. If $\ell_{t_0}$ is smaller than this constant, then a constant is already a bound of this form. For each of the finitely many $N<K_0$, the implicit function theorem and compactness give the claim. The last statement is Cauchy's estimate.
\end{proof}

At an integer label $t=j$, $\delta(j)$ is the correction $\delta_j$ of \cref{eq:delta}. So we have proved that
\begin{equation}\label{eq:decay}
|\delta_j|\le\frac C{\ell_j}\qquad\text{and}\qquad\big||F_N(\theta_j)|-1\big|\le\frac C{\ell_j}\qquad\text{for all labels }j .
\end{equation}

\begin{lemma}[Interpolation on dyadic blocks]\label{lem:interp}
Let $f$ be a function on $[0,N-1]$ that extends analytically to $|t-t_0|\le c\,\ell_{t_0}$ for every $t_0$, with $|f|\le C$ there. On each side, we divide the labels into the dyadic blocks $2^m\le\ell_t\le2^{m+1}$ with $m=0,\dots,n-2$. There is a constant $\varrho>1$ that depends only on $c$ such that, on every block, the polynomial of degree $d$ that interpolates $f$ at the $d+1$ Chebyshev points of the block differs from $f$ by at most $C\varrho^{-d}$.
\end{lemma}

\begin{proof}
The length of a block is at most $2^m$. We write $t=t_{\mathrm{mid}}+hu$ with $u\in[-1,1]$ and $h\le2^{m-1}$ for the labels in the block. For $\varrho>1$, let $\Ell_\varrho$ be the interior of the ellipse with foci $\pm1$ whose semi-axes add up to $\varrho$. Every point of $\Ell_\varrho$ lies within a distance of $\varrho-1$ of $[-1,1]$, so its image in the variable $t$ lies within a distance of $2^{m-1}(\varrho-1)$ of the block. If $\varrho-1\le c$, then $f$ is analytic and bounded on $\Ell_\varrho$. The coefficient of the Chebyshev polynomial $T_{m'}$ in the expansion of $f$ is then at most $2C\varrho^{-m'}$. On the $d+1$ Chebyshev points, every $T_{m'}$ with $m'>d$ coincides up to its sign with a $T_{m''}$ with $m''\le d$, or it vanishes. So the error is at most twice the sum of the coefficients with $m'>d$, and this is a geometric series.
\end{proof}

\section{The remainder}\label{app:remainder}

In this appendix, we prove \cref{thm:remainder}, and we describe the remainder near the ends. We use the constants $C$ and $c$ in the same way as in \cref{app:bounds}.

\paragraph{The phase is a product.} Let $\theta^0_j=\frac1\nu[\pi(j+\frac12)+\chi]$ be the solutions of \cref{eq:node} without the correction, so that $\theta_j=\theta^0_j-\pi\delta_j/\nu$. Since $\nu_k/\nu=1-a_k$ with $a_k=(N-k)/\nu$,
\begin{equation*}
\nu_k\theta^0_j-\chi-\frac{\pi k(j+\frac12)}N=\pi\Big(j+\frac12\Big)\Big[1-a_k-\frac kN\Big]-a_k\chi=a_k\Big[\frac{\pi\rho(j+\frac12)}N-\chi\Big]=a_kb_j ,
\end{equation*}
because $1-\frac kN=\frac{N-k}N=a_k\big(1+\frac\rho N\big)$. So we have proved \cref{eq:phase}.

\paragraph{Reflection.} We have $p_k^{(\beta,\alpha)}(-x)=(-1)^kp_k^{(\alpha,\beta)}(x)$, so the Gauss nodes for $(\beta,\alpha)$ are $-x_{N-1-j}$ with the same weights. Moreover, $b_{N-1-j}^{(\alpha,\beta)}=\frac\pi4(2\beta+1)-\frac{\pi\rho(j+1/2)}N=-b_j^{(\beta,\alpha)}$. With $V$, $L$ and $R$ for the two orders of the parameters, we obtain
\begin{equation}\label{eq:reflectV}
G^{(\alpha,\beta)}_{k,\,N-1-j}=(-1)^k\,G^{(\beta,\alpha)}_{k,\,j}\qquad\text{for }G=V,\,L,\,R .
\end{equation}
So it is enough to study the labels $j<\frac N2$, for which $\ell_j=j+1$.

\begin{proof}[Proof of \cref{thm:remainder}]
Let $t=d_k\ell_j/N$ and $j<\frac N2$. Since $d_k\le N$ and $\ell_j\le\frac N2$, both $d_k$ and $\ell_j$ are at least $t$, and $N\ge t$ as well.

\emph{Large products.} Let $t\ge t_0$ with a large constant $t_0$. By \cref{lem:nodes}, $k\sin\theta_j\ge c\,t$. If $t_0$ is large enough, then \cref{lem:F} applies to the degree $k$ and gives $|F_k(\theta_j)-1|\le C/t$. By \cref{eq:decay}, $|F_N(\theta_j)|$ differs from one by at most $C/\ell_j$, and $\nu_k\theta_j-\chi$ differs from $\frac{\pi k(j+1/2)}N+a_kb_j$ by $\pi|\delta_j|\nu_k/\nu\le C/\ell_j$. Finally, $\sqrt{2/\nu}=\sqrt{2/N}\,(1+\Oh(1/N))$. We insert these four approximations into \cref{thm:signal}(c). All errors are at most $C/t$, and we obtain
\begin{equation*}
|R_{kj}|\le\frac C{\sqrt N\,t}=\frac{C}{\sqrt{d_k\ell_j}}\,t^{-1/2} .
\end{equation*}

\emph{Small products.} Let $t\le t_0$. Then $d_k\theta_j\le C$ by \cref{lem:nodes}, and by \cref{eq:hyper}, $|p_k(x_j)|\le C\,p_k(1)$. By \cref{eq:hk}, $p_k(1)\le C\,d_k^{\alpha+1/2}$. The angle $\theta_j$ is at most $\pi-c$, so $w(x_j)\sin\theta_j=2^{2\rho}\sin^{2\alpha+1}\frac{\theta_j}2\cos^{2\beta+1}\frac{\theta_j}2$ is at most $C\,\theta_j^{2\alpha+1}$. With \cref{eq:weights}, it follows that
\begin{equation*}
|V_{kj}|=\sqrt{\lambda_j}\,|p_k(x_j)|\le\frac C{\sqrt N}\,(d_k\theta_j)^{\alpha+\frac12}\le\frac C{\sqrt N}\,t^{\alpha+\frac12} ,
\end{equation*}
because $\theta_j$ lies between two constants times $\ell_j/N$. Since $|L_{kj}|\le\sqrt{2/N}$, we obtain
\begin{equation*}
|R_{kj}|\le\frac C{\sqrt N}\big(1+t^{\alpha+\frac12}\big)=\frac C{\sqrt{d_k\ell_j}}\big(t^{\frac12}+t^{1+\alpha}\big) .
\end{equation*}
With \cref{eq:reflectV}, the same bounds hold for $j\ge\frac N2$ with $\beta$ in place of $\alpha$. For $t_0^{-1}\le t\le t_0$, all powers of $t$ are bounded by constants, and the claim follows with $\gamma=\min(\frac12,1+\alpha,1+\beta)$.
\end{proof}

\paragraph{The remainder near an end.} The following series is useful both for the limit of large $N$ and for the computation of the entries. By \cref{eq:hyper} and $(k-i)(k+2\rho+i)=\nu_k^2-(i+\rho)^2$,
\begin{equation}\label{eq:series}
S_k(\theta)=f_k\Big((k+1)\sin\frac\theta2\Big)^{\alpha+\frac12}\Big(\cos\frac\theta2\Big)^{\beta+\frac12}\,\sum_{m=0}^k\frac{(-1)^m}{(\alpha+1)_m\,m!}\prod_{i=0}^{m-1}\Big(\nu_k^2-(i+\rho)^2\Big)\Big(\sin\frac\theta2\Big)^{2m},
\end{equation}
where $f_k=\sqrt{\pi/2}\;2^\rho\,p_k(1)\,(k+1)^{-\alpha-\frac12}$. By \cref{eq:hk} and Stirling's formula, $|\log f_k-\log\frac{\sqrt\pi}{\Gamma(\alpha+1)}|\le\frac C{k+1}$. If $k\to\infty$ and $k\theta\to y$, then the term with the index $m$ converges to $(-1)^m(\frac y2)^{2m}/((\alpha+1)_mm!)$, and it is at most $C_y^m/(m!)^2$ with a constant $C_y$. So the sum converges to $\Gamma(\alpha+1)(\frac y2)^{-\alpha}J_\alpha(y)$ with the Bessel function $J_\alpha$, and
\begin{equation}\label{eq:mehler}
S_k(\theta)\;\longrightarrow\;\sqrt{\frac{\pi y}2}\;J_\alpha(y)\qquad\text{if }k\to\infty\text{ and }k\theta\to y .
\end{equation}
The convergence is uniform for $y$ in compact subsets of $(0,\infty)$. This is a form of the formula of Mehler and Heine~\cite[Section~8.1]{Sze39}. For $a>-1$ and $y>0$, let
\begin{equation}\label{eq:fa}
f_a(y)=J_a(y)-\sqrt{\frac2{\pi y}}\,\cos\Big(y-(2a+1)\frac\pi4\Big).
\end{equation}

\begin{lemma}[The remainder near an end]\label{lem:bessel}
Let $N\to\infty$, and let $k$ and $j<\frac N2$ depend on $N$ such that $k\to\infty$, $\ell_j\to\infty$ and $y=\pi k\ell_j/N$ stays in a compact subset of $(0,\infty)$. Then
\begin{equation*}
\sqrt{\frac N{\pi y}}\;R_{k,\,j}-f_\alpha(y)\;\longrightarrow\;0\qquad\text{and}\qquad(-1)^k\sqrt{\frac N{\pi y}}\;R_{k,\,N-1-j}-f_\beta(y)\;\longrightarrow\;0 .
\end{equation*}
\end{lemma}

\begin{proof}
In this limit, $k/N\to0$ and $\ell_j/N\to0$. By \cref{eq:node,eq:decay}, $N\theta_j=\pi\ell_j(1+o(1))$, so $k\theta_j-y\to0$, and $|F_N(\theta_j)|\to1$. By \cref{thm:signal}(c) and \cref{eq:mehler}, $\sqrt N\,V_{kj}-\sqrt{\pi y}\,J_\alpha(y)\to0$. Moreover, $a_k\to1$, $b_j\to-\chi$ and $\frac{\pi k(j+1/2)}N-y\to0$, so $\sqrt N\,L_{kj}-\sqrt2\cos(y-\chi)\to0$. The difference gives the first claim, and \cref{eq:reflectV} gives the second one.
\end{proof}

We also need that the remainder varies slowly with $\log d_k$ and with $\log\ell_j$.

\begin{lemma}[The remainder varies slowly]\label{lem:smooth}
Let $T\ge1$. There is a constant $C_T$ that depends only on $T$ and on the target such that the following holds for all $N\ge4$. Let $k,k'\ge1$ be degrees with the same parity, let $j,j'$ be labels in the same half of the interval, and suppose that $d_k\ell_j/N$ and $d_{k'}\ell_{j'}/N$ lie in $[\frac1T,T]$. Then
\begin{equation*}
\sqrt N\,|R_{kj}-R_{k'j'}|\le C_T\left(\Big|\log\frac{d_k}{d_{k'}}\Big|+\Big|\log\frac{\ell_j}{\ell_{j'}}\Big|\right).
\end{equation*}
For $k=k'=0$, the same is true.
\end{lemma}

\begin{proof}
By \cref{thm:remainder}, $\sqrt N\,|R_{kj}|\le C_T$, so we may assume that both logarithms are at most one. By \cref{eq:reflectV}, we may also assume that $j,j'<\frac N2$. We first change the label and then the degree, and the products $d\ell/N$ stay in $[\frac1{2T},2T]$.

\emph{Change of the label.} We regard all quantities as functions of a real label $t$. By \cref{prop:delta}, the derivative of $\log|F_N(\theta(t))|$ is at most $C/\ell_t^2$. By \cref{lem:nodes}, $\theta'(t)=\pi/\Psi'\le C/N$, and $\theta(t)\ge c\,\ell_t/N$. So $\log\theta(t)$ has a derivative of at most $C/\ell_t$. By \cref{eq:series}, the derivative of $S_k(\theta)$ with respect to $\log\theta$ is at most $C_T$, because the sum converges like $\sum_mC_T^m/(m!)^2$. The phase of $L_{kj}$ has a derivative of at most $Cd_k/N\le C_T/\ell_t$. So $\sqrt N\,R_{kj}$ changes by at most $C_T/\ell_t$ per unit of $t$, and the integral over $t$ is at most $C_T|\log(\ell_j/\ell_{j'})|$.

\emph{Change of the degree.} We compare the degrees $k$ and $k+1$ for the same label, with $k\ge1$. The factors $f_k$ and $(k+1)^{\alpha+1/2}$ in \cref{eq:series} change by a relative amount of at most $C/k$. Let $T_m(k)$ be the term with the index $m$ in the sum. For $m\le k$,
\begin{equation*}
\frac{T_m(k+1)}{T_m(k)}=\frac{(k+1)(k+2\rho+m)}{(k+1-m)(k+2\rho)} .
\end{equation*}
For $m\le\frac{k+1}2$, this ratio differs from one by at most $Cm/k$. For $m>\frac{k+1}2$, both terms are at most $C_T^m/(m!)^2$, and the sum of these bounds is at most $C_T/k$. So $S_k(\theta_j)$ changes by at most $C_T/k$. The phase of $L_{kj}$ changes by $\frac{\pi(j+1/2)}N-\frac{b_j}\nu$, which is at most $C_T/k$. We add these changes from $k$ to $k'$.
\end{proof}

\section{How we compute the entries}\label{app:entries}

In the circuit, we rotate a qubit by an angle that depends on the entry $R_{kj}$. In this appendix, we show how to compute this entry from the two labels without a list of the nodes and without an oracle. We need the entries only for pairs of labels whose product $d_k\ell_j/N$ is neither very small nor very large.

\begin{proposition}[Entries of the remainder]\label{prop:entries}
Let $\alpha,\beta>-1$. There is a constant $C$ that depends only on $\alpha$ and $\beta$ such that the following holds for all $N=2^n\ge4$ and $0<\eta\le\frac14$. With a reversible circuit that consists of at most $C(n+\log^3\frac1\eta)$ gates and $C(n+\log^2\frac1\eta)$ ancillas, we can compute $\sqrt N\,R_{kj}$ with an error of at most $\eta$ for all labels with $\eta\le d_k\ell_j/N\le\frac1\eta$. The classical computation of this circuit takes $\mathrm{poly}(n,\log\frac1\eta)$ bit operations.
\end{proposition}

By \cref{eq:reflectV}, it is enough to consider labels $j<\frac N2$, if we do this for both orders of the parameters. For $j\ge\frac N2$, we use the label $N-1-j$, exchange $\alpha$ and $\beta$, and multiply the result by $-1$ if $k$ is odd. By \cref{thm:signal}(c), the number that we need is
\begin{equation}\label{eq:entry}
\sqrt N\,R_{kj}=\sqrt{\tfrac{2N}\nu}\;|F_N(\theta_j)|\;S_k(\theta_j)-\sqrt2\,\cos\Big(\frac{\pi k(j+\frac12)}N+a_kb_j\Big)\qquad(k\ge1),
\end{equation}
and for $k=0$, the last term is $\cos(a_0b_j)$. The difficult part is $S_k(\theta_j)$. We compute it with two series, one for small and one for large $k\theta_j$.

\subsection{Tables of one variable}

\paragraph{Floating-point numbers.} All steps below are stable, and there are at most $C\log\frac1\eta$ steps. All intermediate results have a modulus of at most $\eta^{-C}$. So floating-point numbers with $C\log\frac1\eta$ bits are enough. In particular, we need only the first $C\log\frac1\eta$ bits of $k+1$ and of $\ell_j$, starting from the leading one, and the last bit of $k$ for the sign. We find the leading one and move it to the front in steps of $2^r$ positions, where $r$ decreases from $\lfloor\log_2n\rfloor$ to $0$. After the step with the number $r$, only the first $2^r+C\log\frac1\eta$ bits are still necessary. So this step takes at most $C(n+\log\frac1\eta\,\log n)\le C(n+\log^3\frac1\eta)$ gates.

\paragraph{What the tables contain.} We need the corrections $\delta_j$ and the moduli $\log|F_N(\theta_j)|$ as functions of the label, and the numbers $\log g_k$ and $\log f_k$ in \cref{eq:gk,eq:series} as functions of the degree. All of these are functions of one variable, and near a label or a degree with the distance $\ell$ from the end, they differ from their limits by at most $C/\ell$. The limits are $0$, $0$, $0$ and $\log(\sqrt\pi/\Gamma(\alpha+1))$. We replace the functions by their limits for all distances above $\eta^{-C}$. For smaller distances, there are at most $C\log\frac1\eta$ dyadic blocks. By \cref{prop:delta,lem:interp}, a polynomial of degree at most $C\log\frac1\eta$ is enough on each block for the first two functions. The other two functions are combinations of $\log\frac{\nu_k}{k+1}$ and of differences $\log\Gamma(k+a)-\log\Gamma(k+a')-(a-a')\log(k+1)$. By Stirling's formula, they are analytic and bounded for complex $k$ with $\Re k\ge1$. So polynomials of the same degree are enough, and for the degrees $k\le2$, we store the values. Altogether, the tables contain at most $C\log^2\frac1\eta$ numbers, and their size does not depend on $N$.

\paragraph{Gates.} We read the coefficients of the current block into a register of $C\log^2\frac1\eta$ qubits. There are at most $C\log\frac1\eta$ blocks. With a selection of the block by Toffoli gates, this takes $C\log^3\frac1\eta$ gates~\cite{BGBetal18}. We evaluate the polynomial with the recurrence of Clenshaw. It consists of $C\log\frac1\eta$ multiplications of numbers with $C\log\frac1\eta$ bits, and hence of $C\log^3\frac1\eta$ gates. An elementary function such as $\exp$, $\log$, $\sin$ or $\cos$ takes the same number of gates, up to a constant, with its Taylor series.

\paragraph{The classical computation.} We need $\delta(t)$ and $\log|F_N(\theta(t))|$ at the Chebyshev points of each block. We solve the equation $\Psi(\theta)=\pi(t+\frac12)+\chi$ with bisection followed by Newton's method. The slope of $\Psi$ is explicit by \cref{eq:slope}, and it lies between two constants times $N$, so $\Oh(\log\frac N\eta)$ evaluations of $F_N$ are enough. For each evaluation, we substitute $v=\sinh y$ in \cref{eq:average}. The singularities of the integrand in $y$ have imaginary parts of at least a constant times $\sqrt{\sin\theta}$, and $\sin\theta\ge c/N$. In a strip $|\Im y|\le c/\sqrt N$, the bounds of \cref{lem:A} hold by the same proof. Therefore, the trapezoidal rule converges exponentially~\cite{TW14}, and $\Oh(\log^2\frac1\eta)$ points give an error of $\eta$. We find the branch of $\arg F_N$ by continuity, starting from an angle in the middle of the interval. All numbers have $\Oh(\log\frac N\eta)$ bits.

\subsection{Two series for the polynomials}

By \cref{eq:node}, $\theta_j=\frac1\nu[\pi(j+\frac12-\delta_j)+\chi]$. We compute $\delta_j$ from the table, then $\theta_j$, and then the product $\nu_k\theta_j$, which is at most $C/\eta$. Let $T=C_1\log\frac1\eta$ with a constant $C_1$ that we choose below.

\paragraph{Small products.} If $k\theta_j\le T$, then we use the finite sum in \cref{eq:series}. The quotient of the terms with the indices $m$ and $m-1$ is
\begin{equation*}
-\frac{\nu_k^2-(m-1+\rho)^2}{m\,(\alpha+m)}\,\sin^2\frac{\theta_j}2 .
\end{equation*}
The terms are at most $e^{CT}\le\eta^{-C}$, and they are smaller than $\eta^C$ for $m\ge CT$. So $C\log\frac1\eta$ terms are enough, and the cancellations in the sum cost only $C\log\frac1\eta$ bits.

\paragraph{Large products.} If $k\theta_j>T$, then we use $S_k=\Re[e^{\ii(\nu_k\theta-\chi)}F_k]$, and we expand the function $A(v,\theta)$ in powers of $v$ before we take the average in \cref{eq:average}. The coefficients follow from a recurrence.

\begin{lemma}[Series for large products]\label{lem:asymptotic}
Let $z=e^{\ii\theta}$, $D=1-z^2$, $c_0=(\beta-\alpha)-(\alpha+\beta)z$ and $c_1=(\beta-\alpha)D$. Let $\hat e_0=1$ and $\hat e_{-1}=\hat s_{-1}=0$, and for $m\ge0$,
\begin{equation}\label{eq:recurrence}
\begin{aligned}
(2m+1)\,\hat s_m&=c_0\,\hat e_m+c_1\,\hat e_{m-1}-(2m-1)\,D\,\hat s_{m-1},\\
(2m+2)\,\hat e_{m+1}&=c_0\,\hat s_m+c_1\,\hat s_{m-1}-(2m+1+2mD)\,\hat e_m-(2m-1)\,D\,\hat e_{m-1}.
\end{aligned}
\end{equation}
There is a constant $C$ that depends only on $\alpha$ and $\beta$ such that $|\hat e_m|\le C\,32^m$ and
\begin{equation}\label{eq:asymptotic}
\Big|F_k(\theta)-g_k\sum_{m=0}^{M_0-1}\frac{\hat e_m}{D^m}\,\langle v^{2m}\rangle_k\Big|\le C\,2^{-M_0}\qquad\text{if }M_0\ge C\text{ and }k\sin\theta\ge C\,M_0 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{The recurrence.} We differentiate $\log A$ with $\tau'=(1-\tau^2)/r$ and $\frac{\tau}{r}=\frac z{(1+v^2)r}+\frac v{1+v^2}$. This gives
\begin{equation*}
\frac{A'(v)}{A(v)}=\frac1{r(v)}\Big[(\beta-\alpha)-\frac{(\alpha+\beta)z}{1+v^2}\Big]-\frac v{r(v)^2} .
\end{equation*}
We write $A=\mathcal A_0(v^2)+\frac v{r(v)}\,\mathcal A_1(v^2)$, where the first term is the even part of $A$. The functions $\mathcal A_0$ and $\mathcal A_1$ are analytic near zero. We separate the even and the odd part of the differential equation. With $x=v^2$, we obtain
\begin{equation*}
\begin{aligned}
(1+x)\big[\mathcal A_1+2x\mathcal A_1'\big]&=\big[c_0+(\beta-\alpha)x\big]\mathcal A_0,\\
(1+x)\big[2(D+x)\mathcal A_0'+\mathcal A_0\big]&=\big[c_0+(\beta-\alpha)x\big]\mathcal A_1 .
\end{aligned}
\end{equation*}
Let $\hat e_mD^{-m}$ and $\hat s_mD^{-m}$ be the coefficients of $x^m$ in $\mathcal A_0$ and in $\mathcal A_1$. We compare the coefficients of $x^m$ on both sides and multiply by $D^m$. This is \cref{eq:recurrence}.

\emph{The error.} Let $\Delta=\sin\theta$, so that $|D|=2\Delta$. By \cref{lem:A}(ii), $\mathcal A_0$ is analytic and bounded for $|x|<\Delta/16$. Hence its coefficients are at most $C(16/\Delta)^m$, and $|\hat e_m|\le C\,32^m$. Let $M_0$ be larger than the number $p$ in \cref{lem:A}(i). For real $v$ with $v^2\le\Delta/32$, the difference between $\mathcal A_0(v^2)$ and the first $M_0$ terms of its series is at most $2C(16v^2/\Delta)^{M_0}$. For $v^2>\Delta/32$, both $\mathcal A_0(v^2)$ and the sum of these terms are at most $C(32v^2/\Delta)^{M_0}$. So the difference is at most $C(32v^2/\Delta)^{M_0}$ for all real $v$. By \cref{eq:average},
\begin{equation*}
\Big(\frac{32}\Delta\Big)^{M_0}\langle v^{2M_0}\rangle_k=\prod_{m=0}^{M_0-1}\frac{32\,(m+\frac12)}{\Delta\,(\nu_k-1-m)}\le\Big(\frac{32\,M_0}{\Delta\,(\nu_k-M_0)}\Big)^{M_0},
\end{equation*}
and this is at most $2^{-M_0}$ if $k\Delta\ge C\,M_0$. The factor $g_k$ is bounded.
\end{proof}

We choose $M_0=C\log\frac1\eta$. For $j<\frac N2$, $\sin\theta_j\ge c\,\theta_j$, so the condition in \cref{eq:asymptotic} holds for $k\theta_j>T$ if the constant $C_1$ in $T$ is large enough. The quotients of successive moments are $\langle v^{2m+2}\rangle_k/\langle v^{2m}\rangle_k=(m+\frac12)/(\nu_k-1-m)$. The coefficients in \cref{eq:recurrence} are bounded after a division by $2m+1$ or $2m+2$. So an error in one step grows by a factor of at most $C$ in each later step, and $C\log\frac1\eta$ additional bits are enough.

\begin{proof}[Proof of \cref{prop:entries}]
For each of the two series, we need at most $C\log\frac1\eta$ multiplications of numbers with $C\log\frac1\eta$ bits. Together with the tables and the elementary functions, this gives at most $C(n+\log^3\frac1\eta)$ gates. We keep all intermediate results until the end and then reverse the computation. They are $C\log\frac1\eta$ numbers with $C\log\frac1\eta$ bits. With the labels, we need at most $C(n+\log^2\frac1\eta)$ ancillas.
\end{proof}

\section{The complete circuit}\label{app:circuit}

In this appendix, we construct the circuit and prove \cref{thm:main}, \cref{cor:gates} and \cref{prop:lower}. At the end, we show that a single branch is not enough if a parameter is smaller than $-\frac12$. A circuit is a \emph{block encoding} of a matrix $G$ with normalization $\Lambda$ if the block in which all ancillas start and end in $|0\rangle$ is $G/\Lambda$.

\subsection{One Fourier transform is a cosine transform and a sine transform}

Let $\mathsf C$ and $\mathsf S$ be the $N\times N$ matrices with the entries
\begin{equation}\label{eq:cossin}
\mathsf C_{kj}=\sqrt{\frac2N}\cos\frac{\pi k(j+\frac12)}N,\qquad\mathsf S_{kj}=\sqrt{\frac2N}\sin\frac{\pi k(j+\frac12)}N\qquad(k\ge1),
\end{equation}
and $\mathsf C_{0j}=1/\sqrt N$, $\mathsf S_{0j}=(-1)^j/\sqrt N$. Both matrices are orthogonal, and $\mathsf C$ is the discrete cosine transform. The first row of $\mathsf S$ belongs to the frequency $N$ and not to the frequency $0$, and we exclude it below. It is well known that both transforms follow from a Fourier transform~\cite{KR01}. For our purpose, we need them in a superposition.

\begin{lemma}[Two transforms for one]\label{lem:cossin}
There is a circuit that takes $|0\rangle|j\rangle$ to $|0\rangle\sum_k\mathsf C_{kj}|k\rangle$ and $|1\rangle|j\rangle$ to $|1\rangle\sum_k\mathsf S_{kj}|k\rangle$. It consists of one Fourier transform on $n+1$ qubits and $\Oh(n)$ further gates.
\end{lemma}

\begin{proof}
Let $s\in\{0,1\}$ be the value of the first qubit, which is also the leading bit of the label for the Fourier transform. We first prepare $\big(|j\rangle+(-1)^s|2N-1-j\rangle\big)/\sqrt2$ from $|s\rangle|j\rangle$, with a Hadamard gate on the first qubit and $n$ CNOT gates that flip all bits of $j$ if this qubit is one. After the Fourier transform, the amplitude at $\kappa$ is
\begin{equation*}
\frac{e^{-\ii\pi\kappa/2N}}{\sqrt N}\cos\frac{\pi\kappa(j+\frac12)}N\quad\text{for }s=0,\qquad\frac{\ii\,e^{-\ii\pi\kappa/2N}}{\sqrt N}\sin\frac{\pi\kappa(j+\frac12)}N\quad\text{for }s=1 .
\end{equation*}
We compare the values at $k$ and at $2N-k$. The state is $\sum_k\mathsf C_{kj}\,\mathsf u^0_k$ for $s=0$ and $\sum_k\mathsf S_{kj}\,\mathsf u^1_k$ for $s=1$ with the orthonormal vectors
\begin{equation*}
\mathsf u^s_k=\frac{\ii^s}{\sqrt2}\Big(e^{-\ii\pi k/2N}|k\rangle+(-1)^s\,e^{\ii\pi k/2N}|2N-k\rangle\Big)\quad(k\ge1),\qquad\mathsf u^0_0=|0\rangle,\qquad\mathsf u^1_0=|N\rangle .
\end{equation*}
Finally, we take $\mathsf u^s_k$ to $|s\rangle|k\rangle$. For this step, we multiply $|\kappa\rangle$ by the phase $e^{\ii\pi\kappa/2N}$, which is a product of phases on single qubits, and we replace the last $n$ bits by $N-k$ if the leading bit is one. Then we apply a Hadamard gate to the leading qubit if the last $n$ bits are not all zero, and we correct the sign and the phase $\ii^s$. These are $\Oh(n)$ gates.
\end{proof}

\subsection{The phase}

By \cref{eq:cosadd}, the main part \cref{eq:main} is
\begin{equation*}
L_{kj}=\mathsf C_{kj}\cos(a_kb_j)-\mathsf S_{kj}\sin(a_kb_j)\quad(k\ge1),\qquad L_{0j}=\mathsf C_{0j}\cos(a_0b_j) .
\end{equation*}
So we need the numbers $\cos(a_kb_j)$ and $-\sin(a_kb_j)$ as sums of products. A \emph{phase encoding} consists of real vectors $X(k)$ and $Y(j)$ with finite norms. We denote their entries by $X^s_c(k)$ and $Y^s_c(j)$, where $s\in\{0,1\}$ and $c$ runs through a finite or countable set. For all labels, we require that
\begin{equation}\label{eq:phaseenc}
\sum_cX^0_c(k)\,Y^0_c(j)=\cos(a_kb_j)\qquad\text{and}\qquad\sum_cX^1_c(k)\,Y^1_c(j)=-\sin(a_kb_j) .
\end{equation}
If there are infinitely many values of $c$, as for a Taylor series, then we can always replace them by at most $N$ values. For each $s$, we project the vectors $Y^s(j)$ orthogonally on the span of the $N$ vectors $X^s(k)$. We then use the coordinates in an orthonormal basis of this span as the new entries. The sums in \cref{eq:phaseenc} do not change, and no norm increases.

For the degree zero, we do not need the sine. So let $\hat X^1_c(k)=X^1_c(k)$ for $k\ge1$ and $\hat X^1_c(0)=0$. In terms of diagonal matrices, we then have
\begin{equation}\label{eq:Lsum}
L=\sum_c\Big[\mathrm{diag}(X^0_c)\,\mathsf C\,\mathrm{diag}(Y^0_c)+\mathrm{diag}(\hat X^1_c)\,\mathsf S\,\mathrm{diag}(Y^1_c)\Big].
\end{equation}

\begin{lemma}[Taylor series of the phase]\label{lem:taylor}
Let $\bar a$ and $\bar b$ be numbers with $0\le a_k\le\bar a$ and $|b_j|\le\bar b$ for all labels, and let $w_l=(\bar a\bar b)^l/l!$. The index $c$ is an integer $l\ge0$, which belongs to $s=l\bmod2$, and
\begin{equation}\label{eq:taylor}
X_l(k)=\sqrt{w_l}\,\Big(\frac{a_k}{\bar a}\Big)^l,\qquad Y_l(j)=(-1)^{\lceil l/2\rceil}\sqrt{w_l}\,\Big(\frac{b_j}{\bar b}\Big)^l .
\end{equation}
This is a phase encoding, and $\|X(k)\|^2$ and $\|Y(j)\|^2$ are at most $e^{\bar a\bar b}$. If we keep only the terms with $l\le l_0$, then $L$ changes by at most $\sum_{l>l_0}w_l$ in operator norm.
\end{lemma}

\begin{proof}
The products $X_l(k)Y_l(j)$ are the terms of the Taylor series of $\cos(a_kb_j)$ and of $-\sin(a_kb_j)$. Each term in \cref{eq:Lsum} has a norm of at most $w_l$, because $\mathsf C$ and $\mathsf S$ are orthogonal.
\end{proof}

By \cref{eq:ab}, $0<a_k\le\frac N\nu\le\frac87$, and $b_j$ lies between $-\chi$ and $\chi'$. So $\bar a\bar b$ is a constant, and $C\log\frac1\eta$ terms give an error of $\eta$.

\subsection{One use of the circuit}

We write a label $j$ as a pair $(e,i)$, where $e=0$ and $i=j$ if $j<\frac N2$, and $e=1$ and $i=N-1-j$ otherwise. So $e$ is the nearer end, and $i=\ell_j-1$ is the position. This takes $n$ CNOT gates. For the remainder, we apply a Hadamard gate to the qubit $e$, because $R$ is of a similar size at both ends. We obtain the matrix with the entries
\begin{equation}\label{eq:Rprime}
R'_{k,\sigma i}=\tfrac1{\sqrt2}\big[R_{k,\,i}+(-1)^\sigma R_{k,\,N-1-i}\big],\qquad\sigma\in\{0,1\},\quad0\le i<\tfrac N2 .
\end{equation}

\begin{lemma}[One use]\label{lem:oneuse}
Let $X$ and $Y$ be a phase encoding. For all $k$, $\sigma$ and $i$, let $P_k(\sigma,i)\ge0$ and $Q_{\sigma i}(k)\ge0$ be numbers with $|R'_{k,\sigma i}|\le\sqrt{P_k(\sigma,i)\,Q_{\sigma i}(k)}$. Suppose that
\begin{equation}\label{eq:budget}
\|X(k)\|^2+\sum_{\sigma,i}P_k(\sigma,i)\le\Lambda\quad\text{for all }k,\qquad\|Y(j)\|^2+\sum_kQ_{\sigma i}(k)\le\Lambda\quad\text{for all }\sigma\text{ and all }j=(e,i) .
\end{equation}
Then $V$ has a block encoding with normalization $\Lambda$ that contains one Fourier transform on $n+1$ qubits.
\end{lemma}

\begin{proof}
We may assume that $c$ takes only finitely many values, as we explained after \cref{eq:phaseenc}. Let $B_k=\|X(k)\|^2$, and let $A_i$ be the larger one of $\|Y(j)\|^2$ for the two labels $j$ with the position $i$. The circuit has two branches. In the main branch, we encode $L$, and in the other branch, we encode $R$. We use one qubit for the branch, one qubit for the entry of $R$, a register for the pair $(s,c)$, and two label registers. The first one contains $j$ at the beginning. When a list of amplitudes below has a norm smaller than one, we add an amplitude for a further state that we exclude at the end.
\begin{enumerate}[leftmargin=1.8em,topsep=2pt,itemsep=1pt]
\item We rotate the branch qubit such that the main branch has the amplitude $\sqrt{A_i/\Lambda}$.
\item In the main branch, we prepare the amplitudes $Y^s_c(j)/\sqrt{A_i}$ in the register $(s,c)$. In the other branch, we exchange the two label registers, so that the first one is in $|0\rangle$.
\item We apply the circuit of \cref{lem:cossin} to $s$ and the first label register. We control only the further gates, and we apply the Fourier transform in both branches. In the other branch, it acts on $|0\dots0\rangle$, and we return to this state with $n+1$ Hadamard gates.
\item In the other branch, the second label register contains $j=(e,i)$. We apply a Hadamard gate to $e$ and obtain $\sigma$. We prepare the amplitudes $\sqrt{Q_{\sigma i}(k)/(\Lambda-A_i)}$ in the first label register. We rotate the qubit for the entry such that $|0\rangle$ has the amplitude $R'_{k,\sigma i}/\sqrt{P_k(\sigma,i)\,Q_{\sigma i}(k)}$. Then we reverse the preparation of the amplitudes $\sqrt{P_k(\sigma,i)/(\Lambda-B_k)}$ in the second label register.
\item In the main branch, we exclude the value $s=1$ for $k=0$, and we reverse the preparation of the amplitudes $X^s_c(k)/\sqrt{B_k}$. Finally, we reverse the rotation of the branch qubit for which the main branch has the amplitude $\sqrt{B_k/\Lambda}$.
\end{enumerate}
When all ancillas start and end in $|0\rangle$, the main branch contributes
\begin{equation*}
\sqrt{\frac{B_k}\Lambda}\,\sum_c\bigg[\frac{X^0_c(k)}{\sqrt{B_k}}\,\mathsf C_{kj}\,\frac{Y^0_c(j)}{\sqrt{A_i}}+\frac{\hat X^1_c(k)}{\sqrt{B_k}}\,\mathsf S_{kj}\,\frac{Y^1_c(j)}{\sqrt{A_i}}\bigg]\sqrt{\frac{A_i}\Lambda}=\frac{L_{kj}}\Lambda
\end{equation*}
by \cref{eq:Lsum}. In the other branch, the four square roots of $P$ and $Q$ cancel in the same way, and we obtain $\frac1\Lambda\sum_\sigma R'_{k,\sigma i}\,(-1)^{\sigma e}/\sqrt2=R_{kj}/\Lambda$. The sum of the two branches is $V_{kj}/\Lambda$.
\end{proof}

A normalization of this kind is also a bound on the norm. If a matrix $G$ satisfies $|G_{k,\sigma i}|\le\sqrt{P_k(\sigma,i)\,Q_{\sigma i}(k)}$, and if all sums of $P_k$ and of $Q_{\sigma i}$ are at most $\Lambda$, then $\|G\|\le\Lambda$ by the Cauchy--Schwarz inequality.

\begin{lemma}[A simple profile for the remainder]\label{lem:profile}
Let $\gamma$ and $C_R$ be the exponent and the constant in \cref{thm:remainder}. For a degree $k$ and a position $i$, let $m=\lfloor\log_2d_k\rfloor$, $m'=\lfloor\log_2(i+1)\rfloor$ and $q=m+m'-n$. The numbers
\begin{equation}\label{eq:profile}
P_k(\sigma,i)=C_2\,2^{-\gamma|q|}\,2^{-m'},\qquad Q_{\sigma i}(k)=C_2\,2^{-\gamma|q|}\,2^{-m},\qquad C_2=2^{2\gamma+\frac12}\,C_R,
\end{equation}
satisfy $|R'_{k,\sigma i}|\le\sqrt{P_k(\sigma,i)\,Q_{\sigma i}(k)}$, and all sums of $P_k$ and of $Q_{\sigma i}$ are at most $2C_2Z_\gamma$ with $Z_\gamma=\frac{1+2^{-\gamma}}{1-2^{-\gamma}}$. If we replace $R'$ by zero for all pairs with $|q|>q_0$, then it changes by at most $C2^{-\gamma q_0}$ in operator norm. The amplitudes $\sqrt{P_k(\sigma,i)}$ and $\sqrt{Q_{\sigma i}(k)}$, divided by a constant, can be prepared with $\Oh(n)$ gates.
\end{lemma}

\begin{proof}
The product $t=d_k(i+1)/N$ lies between $2^q$ and $2^{q+2}$, so $\min(t,\frac1t)^\gamma\le2^{2\gamma}2^{-\gamma|q|}$. Moreover, $(d_k(i+1))^{-1/2}\le2^{-(m+m')/2}$. With \cref{thm:remainder} and \cref{eq:Rprime}, this gives the bound on $|R'_{k,\sigma i}|$. A dyadic block with the number $m'$ contains at most $2^{m'}$ positions, and $\sum_q2^{-\gamma|q|}\le Z_\gamma$. So the sum over $\sigma$ and $i$ is at most $2C_2Z_\gamma$, and the sum over $k$ is at most $C_2Z_\gamma$. For the omitted pairs, we restrict these sums to $|q|>q_0$.

For the preparation of $\sqrt{Q_{\sigma i}(k)}$, we compute $m'$, which is the position of the leading one of $i+1$, in a unary register. We prepare a superposition of the numbers $m$ with the amplitudes $2^{-\gamma|m+m'-n|/2}$ in a second unary register. We start at $m=n-m'$, choose a direction, and move by one position in each step with a fixed rotation. Then we prepare the uniform superposition of all $k+1$ whose leading one is at the position $m$, with one Hadamard gate for each lower bit, and we erase $m$. If there is no degree with this number $k+1$, then we mark the state as a further state. All steps take $\Oh(n)$ gates. The preparation of $\sqrt{P_k(\sigma,i)}$ is the same with the two labels exchanged, and with one Hadamard gate for $\sigma$.
\end{proof}

\subsection{Amplitude amplification}

One use of the circuit gives $V/\Lambda$, so the outcome is correct only with the probability $1/\Lambda^2$. Since $V$ is orthogonal, all columns of $V/\Lambda$ have the same norm. In this case, a fixed number of rounds of amplitude amplification gives $V$ exactly.

\begin{lemma}[Exact amplification]\label{lem:amplify}
Let $M\ge3$ be odd. Let $W$ be a unitary circuit whose block is $\tilde V\sin\frac\pi{2M}$ with a real matrix $\tilde V$, and let $\|\tilde V-V\|\le\xi\le\frac14$ for an orthogonal matrix $V$. Let $\Pi$ be the projection onto the states in which all ancillas are in $|0\rangle$. The circuit
\begin{equation}\label{eq:amplify}
\big[-W(1-2\Pi)\,W^\dagger(1-2\Pi)\big]^{(M-1)/2}\,W
\end{equation}
contains $W$ and $W^\dagger$ together $M$ times. Its block differs from $V$ by at most $2\xi+2.1\,\xi^2$ in operator norm, and it is equal to $V$ if $\xi=0$.
\end{lemma}

\begin{proof}
Let $\tilde V=GH$ be the polar decomposition, where $H$ is positive and $G$ is orthogonal. All eigenvalues of $H$ lie in $[1-\xi,1+\xi]$, so $\|\tilde V-G\|\le\xi$ and $\|G-V\|\le2\xi$. Let $u$ be a unit eigenvector of $H$ with the eigenvalue $h$, and let $\sin\varphi=h\sin\frac\pi{2M}$ with $0<\varphi<\frac\pi2$. Then $W|0\rangle|u\rangle=\sin\varphi\,|0\rangle|Gu\rangle+\cos\varphi\,|\perp\rangle$, where $|\perp\rangle$ is orthogonal to the range of $\Pi$. In the same way, the block of $W^\dagger$ takes $Gu$ to $\sin\varphi\,u$. So the plane that is spanned by $|0\rangle|Gu\rangle$ and $|\perp\rangle$ is invariant under $1-2\Pi$ and under $W(1-2\Pi)W^\dagger$. In this plane, the bracket in \cref{eq:amplify} is the product of two reflections, and hence a rotation by the angle $2\varphi$. The circuit therefore takes $|0\rangle|u\rangle$ to a state in which $|0\rangle|Gu\rangle$ has the amplitude $\sin M\varphi$ and all other states with ancillas in $|0\rangle$ have the amplitude zero.

For $h=1$, we have $M\varphi=\frac\pi2$ and the amplitude is one. In general, $\sin\frac\pi{2M}\le\frac12$, so the derivative of $\arcsin$ is at most $1.281$ on the interval between $\sin\frac\pi{2M}$ and $h\sin\frac\pi{2M}\le\frac58$. Hence $|M\varphi-\frac\pi2|\le1.281\,M\,\xi\sin\frac\pi{2M}\le2.02\,\xi$, and $1-\sin M\varphi\le2.1\,\xi^2$. The block is $G\sin(M\varphi)$ as a function of $H$, and it differs from $G$ by at most $2.1\,\xi^2$.
\end{proof}

This is a form of oblivious amplitude amplification~\cite{BCCKS14,GSLW19}. The error $\xi$ enters only once, although the circuit contains $W$ and $W^\dagger$ several times. The reason is that every approximation inside $W$ gives another unitary circuit, and the same circuit and its exact inverse occur in \cref{eq:amplify}.

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{the main theorem}}

\paragraph{The number of Fourier transforms.} We use the Taylor series of \cref{lem:taylor} and the profile of \cref{lem:profile}. The condition \cref{eq:budget} holds with $\Lambda=e^{\bar a\bar b}+2C_2Z_\gamma$, which is a constant. Let $M\ge3$ be the smallest odd number with $\sin\frac\pi{2M}\le\frac1\Lambda$. By \cref{lem:oneuse} and the rotation of one more ancilla, there is a circuit $W$ with the block $V\sin\frac\pi{2M}$ that contains one Fourier transform. With \cref{lem:amplify}, we obtain $V$ with $M$ Fourier transforms or their inverses. The number $M$ depends only on $\alpha$ and $\beta$. This is Algorithm~1 with exact numbers.

\paragraph{Errors.} We now replace the exact numbers by approximations with an error that is a small power of $\eps$. By \cref{lem:amplify}, it is enough that the block of the approximate circuit $\tilde W$, divided by $\sin\frac\pi{2M}$, differs from $V$ by at most $\xi=\frac\eps3$, because $2\xi+2.1\,\xi^2\le\eps$. Let $\eta=(c\,\eps)^{C}$ with suitable constants. There are four sources of errors.
\begin{itemize}[leftmargin=1.5em,topsep=2pt,itemsep=1pt]
\item \emph{The Taylor series.} We keep the terms with $l\le C\log\frac1\eta$. By \cref{lem:taylor}, $L$ changes by at most $\eta$.
\item \emph{The phase.} We compute $a_k$ and $b_j$ with an error of $\eta$. For this purpose, the first $C\log\frac1\eta$ bits of $k$ and of $j$ are enough. The term with the index $l$ in \cref{eq:Lsum} changes by at most $Cl\,w_l\,\eta$, so $L$ changes by at most $C\eta$.
\item \emph{The remainder.} We omit the pairs with $|q|>q_0=C\log\frac1\eps$. By \cref{lem:profile}, this changes the encoded matrix by at most $\eps/C$. For all other pairs, $d_k\ell_j/N$ lies between $\eta$ and $\frac1\eta$. By \cref{eq:profile}, $\sqrt{N\,P_k(\sigma,i)\,Q_{\sigma i}(k)}\ge\eta$. So by \cref{prop:entries} with $\eta^2$ in place of $\eta$, we can compute the amplitudes $R'_{k,\sigma i}/\sqrt{P_k(\sigma,i)\,Q_{\sigma i}(k)}$ with an error of $C\eta$. The encoded matrix then changes by at most $C\eta$, because the errors have the same profile.
\item \emph{The Fourier transform.} Suppose that a unitary circuit takes every state $|\phi\rangle|0\rangle$, where the ancillas start in $|0\rangle$, to a state within a distance of $\eps'$ of $(\FT|\phi\rangle)|0\rangle$. We call it an approximate Fourier transform with error $\eps'$. If we use it in $W$, then the block of $W$ changes by at most $\eps'$ in operator norm. So $\eps'=\eps/C$ is enough. The ancillas of this circuit are now ancillas of $W$.
\end{itemize}

\paragraph{Gates.} In \cref{tab:resources}, we list the resources of one use of $W$. For the Taylor series, we use a register with $C\log\frac1\eta$ qubits, in which the first $l$ qubits are in $|1\rangle$. We prepare the amplitudes $\sqrt{w_l/\sum w_l}$ with one rotation for each qubit. For the factor $(a_k/\bar a)^l$, we compute $a_k$ and an angle once. Then, for each qubit of the register, we rotate a further ancilla by this angle if the qubit is in $|1\rangle$, and we require that this ancilla ends in $|0\rangle$. This takes $C\log^2\frac1\eta$ gates. The number $s$ is the parity of the register, and the signs are phases on it. For $k=0$, we exclude the value $s=1$, which takes $\Oh(n)$ gates. The entries of $R'$ take $C(n+\log^3\frac1\eta)$ gates by \cref{prop:entries}, and all operations on labels take $\Oh(n)$ gates. The reflection $1-2\Pi$ takes $\Oh(1)$ gates for each ancilla. We multiply by $M$ and obtain at most $C(n+\log^3\frac1\eps)$ further gates and $C(n+\log^2\frac1\eps)$ ancillas. The number of ancillas of the approximate Fourier transform is at most three times the number of its gates.\qed

\begin{table}[t]
\centering
\small
\caption{\textbf{Resources of one use of the circuit.} The complete circuit contains $M$ uses. The approximate Fourier transform on $n+1$ qubits has an error of $\eps/C$.}
\label{tab:resources}
\begin{tabular}{@{}lll@{}}
\toprule
Step & Gates & Ancillas\\
\midrule
Fourier transform & as chosen in \cref{cor:gates} & as chosen in \cref{cor:gates}\\
Other gates of \cref{lem:cossin} & $\Oh(n)$ & $\Oh(n)$\\
Phase: Taylor series on both sides & $\Oh(n+\log^3\frac1\eps)$ & $\Oh(n+\log^2\frac1\eps)$\\
Remainder: preparation of the profiles & $\Oh(n)$ & $\Oh(n)$\\
Remainder: tables & $\Oh(n+\log^3\frac1\eps)$ & $\Oh(n+\log^2\frac1\eps)$\\
Remainder: two series and rotation & $\Oh(n+\log^3\frac1\eps)$ & $\Oh(n+\log^2\frac1\eps)$\\
Reflection about the ancillas & $\Oh(n+\log^2\frac1\eps)$ & $\Oh(n+\log^2\frac1\eps)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of \texorpdfstring{\cref{cor:gates}}{the gate counts}}

\paragraph{The truncated Fourier transform.} In the standard circuit for the Fourier transform on $m$ qubits, there are at most $m$ controlled phases with the angle $2\pi/2^r$, for each $r$ with $2\le r\le m$. If we omit all phases with $r>r_0$, then the error in operator norm is at most $m\sum_{r>r_0}2\pi2^{-r}\le2\pi m\,2^{-r_0}$. With $r_0=\lceil\log_2(2\pi m/\eps')\rceil$, we need $\Oh(m\log\frac m{\eps'})$ gates~\cite{Cop94}. So we have proved part (a).

\paragraph{The Fourier transform of linear size.} Mele, Eisert and Bittel approximate the Fourier transform on $m$ qubits with $\Oh(m+\log^3\frac m{\eps'})$ operations, where $\eps'$ is the error in diamond norm~\cite{MEB26}. Their circuit contains measurements, and later gates depend on their outcomes. So we have to compare quantum channels and not unitary matrices. Let $U$ be the circuit in \cref{thm:main} with the exact Fourier transform and with an error of at most $\eps''$. Then $\|U|\psi\rangle|0\rangle-(V|\psi\rangle)|0\rangle\|^2\le2\eps''$ for every state $|\psi\rangle$, and the same is true if $|\psi\rangle$ is entangled with other qubits. Therefore, the channel that belongs to $U$ differs from the one that belongs to $V$ by at most $2\sqrt{2\eps''}$ in diamond norm. We choose $\eps''=\eps^2/32$, so that this is $\frac\eps2$. The circuit $U$ contains $M$ Fourier transforms or their inverses. An inverse Fourier transform is a Fourier transform followed by the map $|\kappa\rangle\to|{-\kappa}\bmod2N\rangle$. None of the Fourier transforms is controlled. So we can replace each of them by the circuit of Ref.~\cite{MEB26} with $\eps'=\eps/2M$, and the total error is at most $\eps$. Since $\log^3\frac n{\eps'}\le C(n+\log^3\frac1\eps)$, we have proved part (b).\qed

The circuit in the companion manuscript~\cite{MEB26b} is unitary, and it has $\Oh(m+\log\frac1{\eps'})$ gates. It is an approximate Fourier transform in the sense of the proof of \cref{thm:main}. So with this circuit, \cref{thm:main} gives the same count as in part (b), without the comparison of channels.

\subsection{Proof of \texorpdfstring{\cref{prop:lower}}{the lower bound}}

Let $|\psi\rangle=\sum_j\sqrt{\lambda_j}\,p_0\,|j\rangle$. These amplitudes are the first row of $V$, so the Jacobi transform takes $|\psi\rangle$ to $|0\dots0\rangle$. By \cref{eq:weights} and \cref{lem:nodes}, $\lambda_j\,p_0^2\ge\frac cN$ for $\frac N4\le j<\frac{3N}4$. For each of the $n$ bits of $j$, there are $\frac N4$ such labels in which this bit is one. So each data qubit of $|\psi\rangle$ is in the state $|1\rangle$ with a probability of at least $\frac c4$.

The output register of the circuit consists of $n$ qubits. Suppose that no gate acts on one of them. There are two cases. If it is a data qubit of the input, then we choose the input $|\psi\rangle$. The probability of $|1\rangle$ on this qubit is still at least $\frac c4$ at the end, although it is zero for the exact output $|0\dots0\rangle$. If it is an ancilla that starts in $|0\rangle$, then we choose the input $V^{\!\top}|k\rangle$ for a degree $k$ in which the bit of this qubit is one. The exact output is $|k\rangle$, but the qubit is still in the state $|0\rangle$. A measurement of the qubit in the computational basis does not change these probabilities. So in both cases, the error is at least a positive constant $\eps_0$, for the error in operator norm and for the error in diamond norm. If the error is smaller, then at least one gate acts on each of the $n$ output qubits. A gate acts on at most three qubits, so there are at least $\frac n3$ gates.\qed

\subsection{One branch is not enough}

In the main branch of \cref{lem:oneuse}, all steps apart from the Fourier transform depend only on the label or only on the degree. We now consider circuits that consist only of such a branch.

\begin{proposition}[One branch is not enough]\label{prop:onebranch}
Suppose that a block encoding of $V$ with normalization $\Lambda$ consists of three steps. First, we apply a unitary operation to the ancillas, and this operation depends only on the label $j$. Second, we apply the circuit of \cref{lem:cossin} to one of the ancillas and to the label register. Third, we apply another unitary operation to the ancillas, and this operation depends only on the degree $k$. Then
\begin{equation*}
\Lambda\ge\sqrt{\frac N2}\;\max_{k,j}|V_{kj}| .
\end{equation*}
If $\alpha<-\frac12$, then $\Lambda\ge c\,N^{-\alpha-1/2}$ for all $N\ge4$, with a constant $c>0$ that depends only on $\alpha$ and $\beta$. If $\beta<-\frac12$, then the same is true with $\beta$ in place of $\alpha$.
\end{proposition}

\begin{proof}
Let $|Y_j\rangle$ be the state of the ancillas after the first step if the label is $j$. Let $|X_k\rangle$ be the state of the ancillas that the third step takes to $|0\dots0\rangle$ if the degree is $k$. Let $\mathsf E_0$ and $\mathsf E_1$ be the projections onto the values $0$ and $1$ of the ancilla in the second step. By \cref{lem:cossin}, the second step takes $|Y_j\rangle|j\rangle$ to $\sum_k\big(\mathsf C_{kj}\,\mathsf E_0+\mathsf S_{kj}\,\mathsf E_1\big)|Y_j\rangle|k\rangle$. Therefore,
\begin{equation*}
\frac{V_{kj}}\Lambda=\mathsf C_{kj}\,\langle X_k|\mathsf E_0|Y_j\rangle+\mathsf S_{kj}\,\langle X_k|\mathsf E_1|Y_j\rangle .
\end{equation*}
All entries of $\mathsf C$ and $\mathsf S$ have a modulus of at most $\sqrt{2/N}$. By the Cauchy--Schwarz inequality, the moduli of the two scalar products add up to at most $\|\mathsf E_0X_k\|\,\|\mathsf E_0Y_j\|+\|\mathsf E_1X_k\|\,\|\mathsf E_1Y_j\|\le\|X_k\|\,\|Y_j\|=1$. So $|V_{kj}|\le\Lambda\sqrt{2/N}$, and we have proved the first claim.

Now let $\alpha<-\frac12$. We consider the entry $V_{00}=\sqrt{\lambda_0}\,p_0$, where $p_0$ is a positive constant. By \cref{eq:weights},
\begin{equation*}
\lambda_0=\frac\pi\nu\,w(x_0)\sin\theta_0\,|F_N(\theta_0)|^2=\frac\pi\nu\,2^{2\rho}\,\Big(\sin\frac{\theta_0}2\Big)^{2\alpha+1}\Big(\cos\frac{\theta_0}2\Big)^{2\beta+1}\,|F_N(\theta_0)|^2 .
\end{equation*}
By \cref{lem:nodes}(i), we have $\theta_0\le C/N$ and $\pi-\theta_0\ge c$. The exponent $2\alpha+1$ is negative, so the power of the sine is at least $c\,N^{-2\alpha-1}$. The power of the cosine lies between two positive constants. By \cref{eq:slope} and \cref{lem:nodes}(ii), $|F_N(\theta_0)|^2=\nu/\Psi'(\theta_0)\ge c$. So $\lambda_0\ge c\,N^{-2\alpha-2}$ and $V_{00}\ge c\,N^{-\alpha-1}$, and the second claim follows. For $\beta<-\frac12$, we use \cref{eq:reflectV}. By this equation, the entries for $(\alpha,\beta)$ and for $(\beta,\alpha)$ have the same moduli, up to the order of the labels.
\end{proof}

For example, let $\alpha=-0.9$ and $\beta=0$. For $60$ qubits, we obtain $V_{00}=0.016$ from \cref{eq:weights}, although $1/\sqrt N$ is only about $10^{-9}$. The normalization of a single branch is therefore at least $1.2\times10^7$. For $10$ qubits, it is at least $11.6$. With the second branch, the normalization is only $3.11$ for $60$ qubits and $2.45$ for $10$ qubits (\cref{tab:factor}). If both parameters are at least $-\frac12$, then all entries of $V$ are at most $C/\sqrt N$ by \cref{thm:remainder}. In this case, the proposition gives only a constant, and it does not exclude a single branch.

\section{The constant factor}\label{app:factor}

In this appendix, we prove \cref{thm:factor}, we give a lower bound for the normalization of large transforms, and we explain how we compute the normalization. We recall the definition.

\paragraph{Definition.} For $N=2^n\ge4$, let $\Lambda_N(\alpha,\beta)$ be the infimum of all numbers $\Lambda$ for which there are a phase encoding $X,Y$ as in \cref{eq:phaseenc} and numbers $P_k(\sigma,i)$ and $Q_{\sigma i}(k)$ that satisfy the conditions of \cref{lem:oneuse}.

By \cref{lem:taylor,lem:profile}, $\Lambda_N$ is bounded by a constant that depends only on $\alpha$ and $\beta$. The vectors and the numbers in the definition may depend on all labels in a complicated way. So we cannot insert them directly into a circuit with $\Oh(n)$ gates. We show that a simple choice is almost as good.

\subsection{Proof of \texorpdfstring{\cref{thm:factor}}{the theorem on the constant factor}}

Let $\Lambda_*=1/\sin\frac\pi{2M}$, and let $\varsigma\in(0,\frac14)$ be a small constant that we choose at the end. In this proof, the letter $C$ denotes constants that depend only on $\alpha$ and $\beta$, and $C_\varsigma$ denotes constants that also depend on $\varsigma$. For each $N\in\mathcal N$, we choose $X,Y,P,Q$ that satisfy \cref{eq:budget} with $\Lambda=\sup_{N\in\mathcal N}\Lambda_N+\varsigma$. We change these numbers in six steps. In each step, the normalization increases by at most $C\varsigma$.

\paragraph{Step 1: a window.} We use the numbers $m$, $m'$ and $q=m+m'-n$ of \cref{lem:profile}. For all pairs with $|q|>q_0$, we replace $P$ and $Q$ by the simple profile \cref{eq:profile}. If $q_0$ is a large enough constant $C_\varsigma$, then the sums of the simple profile over these pairs are at most $\varsigma$. In the window $|q|\le q_0$, $d_k(i+1)/N$ lies in $[\frac1T,T]$ with $T=2^{q_0+2}$.

\paragraph{Step 2: classes of labels.} Let $u$ be a large integer. We collect the degrees into classes. All degrees with $d_k<2^{u+1}$ and the degree $N-1$ are classes of their own. For $u<m<n$, we divide the dyadic block $2^m\le d_k<2^{m+1}$ into $2^u$ intervals of equal length, and we divide each interval into its even and its odd degrees. We collect the positions $i$ in the same way into classes, with $i+1$ in place of $d_k$ and without a separation of even and odd numbers. There are at most $C_\varsigma n$ classes, and in the window, each class of degrees meets at most $C_\varsigma$ classes of positions, and vice versa. For a class $\mathcal K$ of degrees and a class $\mathcal I$ of positions, let
\begin{equation*}
\bar P(\mathcal K;\sigma,\mathcal I)=\frac1{|\mathcal K|}\sum_{k\in\mathcal K}\sum_{i\in\mathcal I}P_k(\sigma,i),\qquad\bar Q(\sigma,\mathcal I;\mathcal K)=\frac1{|\mathcal I|}\sum_{i\in\mathcal I}\sum_{k\in\mathcal K}Q_{\sigma i}(k) .
\end{equation*}
By the Cauchy--Schwarz inequality, the average of $|R'_{k,\sigma i}|$ over $\mathcal K\times\mathcal I$ is at most $\big(\bar P\,\bar Q/|\mathcal K||\mathcal I|\big)^{1/2}$. By \cref{lem:smooth}, $\sqrt N\,R'_{k,\sigma i}$ varies by at most $C_T\,2^{-u}$ on $\mathcal K\times\mathcal I$. Hence for all $k\in\mathcal K$ and $i\in\mathcal I$ in the window,
\begin{equation*}
|R'_{k,\sigma i}|\le\sqrt{\frac{\bar P(\mathcal K;\sigma,\mathcal I)}{|\mathcal I|}\cdot\frac{\bar Q(\sigma,\mathcal I;\mathcal K)}{|\mathcal K|}}+\frac{C_T\,2^{-u}}{\sqrt N} .
\end{equation*}
So we may replace $P_k(\sigma,i)$ and $Q_{\sigma i}(k)$ in the window by
\begin{equation*}
\frac{\bar P(\mathcal K;\sigma,\mathcal I)}{|\mathcal I|}+C_T\,2^{-u}\,\sqrt T\,\frac{d_{\mathcal K}}N\qquad\text{and}\qquad\frac{\bar Q(\sigma,\mathcal I;\mathcal K)}{|\mathcal K|}+C_T\,2^{-u}\,\sqrt T\,\frac{\ell_{\mathcal I}}N ,
\end{equation*}
where $d_{\mathcal K}$ and $\ell_{\mathcal I}$ are the largest values of $d_k$ and of $i+1$ in the two classes. This is possible because $\sqrt{(x+x')(y+y')}\ge\sqrt{xy}+\sqrt{x'y'}$ and $d_{\mathcal K}\,\ell_{\mathcal I}\ge N/T$. For a fixed $k$, there are at most $2TN/d_k$ positions in the window, so the second terms contribute at most $C_T2^{-u}\,8\,T^{3/2}$ to each sum. This is at most $\varsigma$ if $u\ge C_\varsigma$.

\paragraph{Step 3: one vector for each class.} In each class $\mathcal K$, we choose a degree $k_{\mathcal K}$ for which $\|X(k)\|$ is smallest. The first condition in \cref{eq:budget} holds for every $k\in\mathcal K$, so it also holds for the average over $\mathcal K$. Hence $\|X(k_{\mathcal K})\|^2$ plus the sum of $\bar P(\mathcal K;\sigma,\mathcal I)$ over all $\sigma$ and $\mathcal I$ is at most $\Lambda$ plus the contributions of the first two steps. In the same way, we choose in each class $\mathcal I$ a position $i_{\mathcal I}$ for which the larger one of $\|Y(j)\|$ at the two labels $j=(0,i),(1,i)$ is smallest.

\paragraph{Step 4: a constant number of vectors.} We divide the ranges of $a_k$ and $b_j$ into intervals of length at most $\varsigma$. Two classes of degrees belong to the same group if the values of $a_k$ at $k=k_{\mathcal K}$ lie in the same interval. Similarly, two pairs $(e,\mathcal I)$ belong to the same group if the values of $b_j$ at $j=(e,i_{\mathcal I})$ lie in the same interval. There are at most $C_\varsigma$ groups. In each group, we choose the vector $X(k_{\mathcal K})$ or $Y(e,i_{\mathcal I})$ that has the smallest norm. We denote these vectors by $X_g$ and $Y_h$, and the corresponding values of $a_k$ and $b_j$ by $\bar a_g$ and $\bar b_h$. By \cref{eq:phaseenc}, the products of $X_g$ and $Y_h$ for $s=0$ and $s=1$ are exactly $\cos(\bar a_g\bar b_h)$ and $-\sin(\bar a_g\bar b_h)$. As we did after \cref{eq:phaseenc}, we project the vectors $Y_h$ orthogonally on the span of the vectors $X_g$. So we may assume that all vectors have at most $C_\varsigma$ entries.

\paragraph{Step 5: the correct phase.} Let $k$ belong to a class $\mathcal K$ in the group $g$. Let $j=(e,i)$, where $i$ belongs to a class $\mathcal I$ and the pair $(e,\mathcal I)$ is in the group $h$. If $u$ is large enough, then $a_k$ and $b_j$ vary by at most $\varsigma$ in each class. So
\begin{equation*}
a_kb_j=\bar a_g\,\bar b_h+\bar a_g\,(b_j-\bar b_h)+(a_k-\bar a_g)\,b_j\qquad\text{with}\quad|b_j-\bar b_h|\le2\varsigma,\quad|a_k-\bar a_g|\le2\varsigma .
\end{equation*}
Each of the last two terms is a product of a number that depends on $k$ and a number that depends on $j$. As in \cref{lem:taylor}, we encode it with a Taylor series, and the squared norms are at most $e^{C\varsigma}$. It remains to add phases. If $X_1,Y_1$ encode the phase $\varphi_1$ and $X_2,Y_2$ encode the phase $\varphi_2$, then the vectors with the entries
\begin{equation}\label{eq:addphase}
X^{s}_{(s_1,c_1,s_2,c_2)}=X^{s_1}_{1,c_1}\,X^{s_2}_{2,c_2},\qquad Y^{s}_{(s_1,c_1,s_2,c_2)}=(-1)^{s_1s_2}\,Y^{s_1}_{1,c_1}\,Y^{s_2}_{2,c_2}\qquad(s=s_1+s_2\bmod2)
\end{equation}
encode the phase $\varphi_1+\varphi_2$, and the squared norms are the products of the squared norms. For $s=0$, this follows from \cref{eq:cosadd}, and for $s=1$, it follows from $\sin(x+y)=\sin x\cos y+\cos x\sin y$. So we obtain vectors that encode $a_kb_j$ exactly, and their squared norms are at most $\|X_g\|^2\,e^{C\varsigma}$ and $\|Y_h\|^2\,e^{C\varsigma}$. Since we have chosen the smallest norm in each group, these bounds are at most $\|X(k_{\mathcal K})\|^2+C\varsigma$ and $\|Y(e,i_{\mathcal I})\|^2+C\varsigma$.

\paragraph{Step 6: a constant number of values.} In the window, we round the numbers $|\mathcal I|\,P_k(\sigma,i)$ and $|\mathcal K|\,Q_{\sigma i}(k)$ up to integer multiples of $\varsigma/C_\varsigma$. Since each class meets at most $C_\varsigma$ other classes in the window, the sums increase by at most $\varsigma$. After this step, these numbers have at most $C_\varsigma$ different values. The same is true for the bounds $\|X_g\|^2\,e^{C\varsigma}$ and $\|Y_h\|^2\,e^{C\varsigma}$ in Step 5, which we use in place of the squared norms.

\paragraph{The circuit.} After the six steps, the conditions \cref{eq:budget} hold with the normalization $\sup_{N\in\mathcal N}\Lambda_N+C\varsigma$. We choose $\varsigma$ so small that this is at most $\Lambda_*$. With the rotation of one more ancilla, we obtain a block encoding with normalization $\Lambda_*$, and \cref{lem:amplify} gives $V$ with $M$ Fourier transforms. It remains to count the gates in one use. We find the class of a label from the position of its leading one, from the next $u$ bits, and from the last bit. This takes $\Oh(n)$ gates. For each class, we need its group, the bound on the squared norm, and the numbers $P$ or $Q$ for the at most $C_\varsigma$ classes that it meets in the window. This is a constant number of bits. So the tables for all classes have $\Oh(n)$ bits, and we read them with $\Oh(n)$ gates. For the preparation of the amplitudes $\sqrt P$ and $\sqrt Q$, we choose between the window and the simple profile, we choose one of a constant number of classes, and then we prepare the uniform superposition of all labels in this class. All other steps are as in the proof of \cref{thm:main}, with the same errors. In particular, we keep only $C_\varsigma\log\frac1\eps$ terms of each Taylor series in Step 5. In total, we need at most $C_\varsigma(n+\log^3\frac1\eps)$ further gates.\qed

\subsection{A lower bound for large transforms}\label{sec:large}

For large $N$, most pairs of labels are far from the ends of both lists. In this part of the matrix, we can compute the normalization that is necessary.

\begin{proposition}[Normalization for large transforms]\label{prop:middle}
Let $f_a$ be the function in \cref{eq:fa}. Then
\begin{equation}\label{eq:middle}
\liminf_{N\to\infty}\Lambda_N\ge\Lambda_\infty,\qquad\Lambda_\infty=\max_{\phi\in\{\chi,\chi'\}}\big(|\cos\phi|+|\sin\phi|\big)+\int_0^\infty\max\big(|f_\alpha(y)|,|f_\beta(y)|\big)\,\dd y .
\end{equation}
\end{proposition}

\begin{proof}
Let $X,Y,P,Q$ satisfy \cref{eq:budget} with $\Lambda$. Let $\mathsf p_k$ and $\mathsf q_i$ be probabilities on the degrees and on the positions. We choose one end $e$. We take the average of the first condition over $k$, and the average of the second condition over $i$ and over $\sigma$ with equal weights, and we add half of both. This gives
\begin{equation*}
\Lambda\ge\sum_{k,i}\mathsf p_k\mathsf q_i\,\tfrac12\Big(\|X(k)\|^2+\|Y(e,i)\|^2\Big)+\tfrac12\sum_{k,\sigma,i}\Big(\mathsf p_k\,P_k(\sigma,i)+\tfrac12\,\mathsf q_i\,Q_{\sigma i}(k)\Big).
\end{equation*}
In the first sum, $\frac12(\|X(k)\|^2+\|Y(j)\|^2)\ge|\cos(a_kb_j)|+|\sin(a_kb_j)|$ by \cref{eq:phaseenc}. In the second sum, we use the inequality between the arithmetic and the geometric mean and $\sqrt{P_k(\sigma,i)\,Q_{\sigma i}(k)}\ge|R'_{k,\sigma i}|$. By \cref{eq:Rprime}, $\sum_\sigma|R'_{k,\sigma i}|=\sqrt2\max(|R_{k,i}|,|R_{k,N-1-i}|)$. So the second part is at least
\begin{equation}\label{eq:lowersum}
\sum_{k,i}\sqrt{\mathsf p_k\mathsf q_i}\;\max\big(|R_{k,\,i}|,\,|R_{k,\,N-1-i}|\big).
\end{equation}
Now let $\mathsf p_k$ be proportional to $\frac1k$ for $N^{1/3}\le k\le N^{2/3}$, let $\mathsf q_i$ be proportional to $\frac1{i+1}$ for $N^{1/3}\le i+1\le N^{2/3}$, and let both be zero otherwise. For $N\to\infty$, $a_k\to1$ and $b_j\to-\chi$ at the end $e=0$ and $b_j\to\chi'$ at the end $e=1$, uniformly for these labels. So the first part converges to $|\cos\phi|+|\sin\phi|$ with $\phi=\chi$ or $\phi=\chi'$, and we choose the end with the larger value. For the second part, both normalization factors are $\frac3{\ln N}(1+o(1))$. By \cref{lem:bessel}, the terms of \cref{eq:lowersum} are
\begin{equation*}
\frac{3+o(1)}{\ln N}\cdot\frac1{\sqrt{k(i+1)}}\cdot\sqrt{\frac{\pi y}N}\,\max\big(|f_\alpha(y)|,|f_\beta(y)|\big)=\frac{3+o(1)}{\ln N}\cdot\frac\pi N\,\max\big(|f_\alpha(y)|,|f_\beta(y)|\big)
\end{equation*}
with $y=\pi k(i+1)/N$, uniformly for $y$ in a compact subset $[\frac1Y,Y]$ of $(0,\infty)$. For a fixed $k$, the numbers $y$ have the distance $\pi k/N$, so the sum over $i$ converges to $\frac1k\int_{1/Y}^Y\max(|f_\alpha|,|f_\beta|)\,\dd y$. For all but a vanishing fraction of the values of $\ln k$, the positions in this sum lie in the range of $\mathsf q_i$. The sum over $k$ of $\frac3{k\ln N}$ is $1+o(1)$. Finally, $Y$ is arbitrary. The integral over $(0,\infty)$ is finite, because $f_a(y)$ is of order $y^{\min(a,-1/2)}$ for small $y$ and of order $y^{-3/2}$ for large $y$.
\end{proof}

\paragraph{The price for the phase.} The normalization of a phase encoding is the largest one of its squared norms $\|X(k)\|^2$ and $\|Y(j)\|^2$. The first term of $\Lambda_\infty$ is at most $\sqrt2$, because it belongs to labels for which the phase is almost constant. In the whole matrix, the phase changes, and the normalization can be larger than $\sqrt2$. We first show that we can always choose an encoding for which it grows at most like the square root of the size of the phase. Let $\bar a$ and $\bar b$ be the numbers in \cref{lem:taylor}, and let $m\ge1$ be an integer with $m\ge\bar a\bar b$. We divide the interval $[0,\bar a]$ into $m$ equal parts with the midpoints $\bar a_1,\dots,\bar a_m$. Let $g(k)$ be the number of the part that contains $a_k$. We write the phase as a sum of two phases,
\begin{equation*}
a_kb_j=\bar a_{g(k)}\,b_j+\big(a_k-\bar a_{g(k)}\big)\,b_j .
\end{equation*}
For the first one, the index $c$ runs from $1$ to $m$. We choose $X^0_c(k)=X^1_c(k)=(\frac m2)^{1/4}$ if $c=g(k)$, and we choose $X^0_c(k)=X^1_c(k)=0$ otherwise. Moreover, we choose
\begin{equation*}
Y^0_c(j)=\big(\tfrac2m\big)^{1/4}\cos(\bar a_c\,b_j),\qquad Y^1_c(j)=-\big(\tfrac2m\big)^{1/4}\sin(\bar a_c\,b_j) .
\end{equation*}
These vectors encode the first phase, and all their squared norms are $\sqrt{2m}$. The modulus of the second phase is at most $\bar a\bar b/2m\le\frac12$. As in \cref{lem:taylor}, we encode it with a Taylor series, and the squared norms are at most $e^{1/2}$. We add the two phases as in \cref{eq:addphase}, and the squared norms are multiplied. So we obtain a phase encoding of $a_kb_j$ for which all squared norms are at most $\sqrt{2m}\,e^{1/2}<2.34\,\sqrt m$.

We now give an example in which every phase encoding has a normalization that is larger than $\sqrt2$. Let $N=32$ and $\alpha=\beta=\frac{31}2$. We consider the degrees $k=1+6r$ and the nodes $j=8t$ with $0\le r,t\le3$. By \cref{eq:ab}, $a_k$ decreases by $\frac18$ when $r$ increases by one, and $b_j$ increases by $4\pi$ when $t$ increases by one. So up to phases that depend only on $r$ or only on $t$, the numbers $e^{\ii a_kb_j}$ are equal to $e^{-\ii\pi rt/2}$. They form a Fourier matrix of size four whose entries have the modulus one, and all its singular values are $2$. Now we take any phase encoding, and we denote its normalization by $\Lambda$. By \cref{eq:phaseenc}, $e^{\ii a_kb_j}$ is the product of the vectors $X(k)$ and $Y(j)$ when we multiply the entries $Y^1_c(j)$ by $-\ii$. By the Cauchy--Schwarz inequality, the sum of the four singular values is then at most $4\Lambda$. Since this sum is $8$, we have $\Lambda\ge2$.

\subsection{How we compute the normalization}\label{sec:compute}

\paragraph{Upper and lower bounds.} The normalization $\Lambda_N$ is the minimum of a convex problem. For given numbers $x_k=\|X(k)\|^2$ and $y_i=\max_e\|Y(e,i)\|^2$, the best choice of $P$ and $Q$ has the form $P_k(\sigma,i)=|R'_{k,\sigma i}|\,v_{\sigma i}/u_k$ and $Q_{\sigma i}(k)=|R'_{k,\sigma i}|\,u_k/v_{\sigma i}$ with positive numbers $u_k$ and $v_{\sigma i}$. Every choice of a phase encoding and of $u$ and $v$ gives an upper bound for $\Lambda_N$. As in the proof of \cref{prop:middle}, all probabilities $\mathsf p_k$ and $\mathsf q_{\sigma i}$ give a lower bound. For the main part, the lower bound contains the trace norms of the two matrices with the entries $\sqrt{\mathsf p_k}\cos(a_kb_j)\sqrt{\mathsf q_j}$ and $\sqrt{\mathsf p_k}\sin(a_kb_j)\sqrt{\mathsf q_j}$. We improve both sides in turn until they agree up to a small gap. In all cases that we report, the upper bound is less than $0.006$ above the lower bound.

\paragraph{Many qubits.} For more than ten qubits, we use classes of labels as in the proof of \cref{thm:factor}. The first $16$ labels are classes of their own, and we divide each larger dyadic block into four intervals. We replace the entries $|R'_{k,\sigma i}|$ by their averages over two classes, which we estimate from eight labels in each class. The size of the problem then grows only linearly in $n$, and we can treat $60$ qubits. These values are numerical estimates and not rigorous bounds. For ten qubits, they differ from the values for the exact matrix by at most $0.009$. We also repeat the calculation for $60$ qubits with eight intervals in each block. The values then change by at most $0.003$. In \cref{tab:factor}, we show these values for $60$ qubits.

\section{Paths in the parameter space}\label{app:paths}

In this appendix, we study circuits that follow a path from the cosine transform to the target. We prove the product formula, we define the length of a path, and we prove a lower bound that holds for every path. We also describe the best path.

A \emph{path} is a continuous and piecewise smooth map $s\mapsto(\alpha(s),\beta(s))$ from $[0,1]$ to $(-1,\infty)^2$ that starts at $(-\frac12,-\frac12)$ and ends at the target. The polynomials, the nodes, the weights and the transform $V$ now depend on $s$, and a dot denotes the derivative with respect to $s$. We write $\hat p_k$ for the orthonormal polynomials with the exchanged parameters $(\beta,\alpha)$.

\subsection{Proof of the product formula}

The generators in \cref{thm:product} are the real antisymmetric matrices with the entries
\begin{align}
(\Gdeg)_{kl}&=\frac12\left[\dot\alpha\,\frac{p_l(1)}{p_k(1)}+(-1)^{k-l}\dot\beta\,\frac{\hat p_l(1)}{\hat p_k(1)}\right]\left[\frac1{k-l}+\frac1{k+l+2\rho}\right],\qquad k>l,\label{eq:Gdeg}\\
(\Gnode)_{ij}&=-\frac{(-1)^{i-j}}4\left[(\dot\theta_i+\dot\theta_j)\cot\frac{\theta_i-\theta_j}2+(\dot\theta_j-\dot\theta_i)\cot\frac{\theta_i+\theta_j}2\right],\qquad i\ne j.\label{eq:Gnode}
\end{align}
The idea of the proof is to compare two rotations. The first one is the rotation of the infinite family of orthonormal functions, and the second one is the rotation of the $N$ eigenvectors of a finite matrix. They differ only because we cut the infinite family at the degree $N$.

\begin{proof}[Proof of \cref{thm:product}]
Let $\mathsf f_k=\sqrt w\,p_k$. These functions are orthonormal in $L^2(-1,1)$, and they satisfy a recurrence $x\,\mathsf f_k=\mathsf a_{k+1}\mathsf f_{k+1}+\mathsf b_k\mathsf f_k+\mathsf a_k\mathsf f_{k-1}$~\cite{Sze39}. The coefficients are smooth functions of the parameters, and for $k\ge1$,
\begin{equation}\label{eq:akbk}
\mathsf a_k=\frac2{2k+2\rho-1}\sqrt{\frac{k\,(k+\alpha)(k+\beta)(k+2\rho-1)}{(2k+2\rho-2)(2k+2\rho)}}\;>0 ,
\end{equation}
where the factors $k+2\rho-1$ and $2k+2\rho-2$ cancel for $k=1$. Let $J$ be the infinite tridiagonal matrix of these coefficients, and let $J_N$ be its $N\times N$ corner. The columns of $V$ are the unit eigenvectors of $J_N$, and the eigenvalues are the nodes~\cite{GW69}.

\emph{The rotation of the eigenvectors.} The eigenvalues of $J_N$ are simple, so $V$ and $\mathsf X=\mathrm{diag}(x_j)$ are smooth in $s$. The matrix $H=V^{\!\top}\dot V$ is antisymmetric. We differentiate $J_NV=V\mathsf X$ and multiply by $V^{\!\top}$ from the left. This gives
\begin{equation}\label{eq:rot1}
V^{\!\top}\dot J_NV=H\mathsf X-\mathsf XH+\dot{\mathsf X} .
\end{equation}

\emph{The rotation of the functions.} We may differentiate under the integral sign, because the functions $|\log(1\pm x)|$ times any polynomial are integrable against $w$, uniformly on compact sets of parameters. So the matrix $G^\infty_{kl}=\langle\dot{\mathsf f}_k,\mathsf f_l\rangle$ is antisymmetric. Here $\dot{\mathsf f}_k=\frac12(\partial_s\log w)\,\mathsf f_k+\sqrt w\,\dot p_k$, and the degree of $\dot p_k$ is at most $k$. We compare the entries $(k,l)$ and $(l,k)$ and find that
\begin{equation}\label{eq:Ginf}
\langle\dot p_k,p_l\rangle_w=2\,G^\infty_{kl}\quad\text{for }k>l .
\end{equation}
We differentiate $x\,\mathsf f_k=\sum_lJ_{kl}\,\mathsf f_l$ and take the inner product with $\mathsf f_m$. This gives $\dot J=G^\infty J-JG^\infty$, where all products are finite sums.

\emph{The cut.} Let $\Gdeg$ be the $N\times N$ corner of $G^\infty$. In this corner, the only entries of $J$ outside of $J_N$ that enter the products are $J_{N-1,N}=J_{N,N-1}=\mathsf a_N$. With $r_k=G^\infty_{kN}$ for $k<N$ and the last basis vector $e$ of $\mathbb R^N$, we obtain
\begin{equation}\label{eq:rot2}
\dot J_N=\Gdeg J_N-J_N\Gdeg+\mathsf a_N\big(r\,e^{\!\top}+e\,r^{\!\top}\big) .
\end{equation}
Now let $\Gnode=H-V^{\!\top}\Gdeg V$, so that $\dot V=VH=\Gdeg V+V\Gnode$. We insert \cref{eq:rot2} into \cref{eq:rot1}. For $i\ne j$, the result is
\begin{equation*}
(x_j-x_i)\,(\Gnode)_{ij}=\mathsf a_N\,(y_iu_j+u_iy_j)\qquad\text{with}\quad u=V^{\!\top}e,\quad y=V^{\!\top}r .
\end{equation*}
Here $u_j=\sqrt{\lambda_j}\,p_{N-1}(x_j)$. By \cref{eq:Ginf}, $r_k=-\frac12\langle\dot p_N,p_k\rangle_w$, and since $p_N(x_i)=0$, we have $y_i=\sqrt{\lambda_i}\sum_{k<N}r_kp_k(x_i)=-\frac12\sqrt{\lambda_i}\,\dot p_N(x_i)$. We differentiate the equation $p_N(x_i)=0$ with respect to $s$ and obtain $\dot p_N(x_i)=-\dot x_i\,p_N'(x_i)$. With the formula $\lambda_i=1/\big(\mathsf a_Np_N'(x_i)\,p_{N-1}(x_i)\big)$ of Christoffel and Darboux~\cite{Sze39}, it follows that $y_i=\dot x_i/(2\mathsf a_Nu_i)$, and
\begin{equation}\label{eq:Eraw}
(\Gnode)_{ij}=\frac1{2(x_j-x_i)}\left(\dot x_i\,\frac{u_j}{u_i}+\dot x_j\,\frac{u_i}{u_j}\right),\qquad i\ne j .
\end{equation}
So far, we have used no special property of the Jacobi weight.

\emph{The last row.} At a zero of $p_N$, the classical formula for the derivative of a Jacobi polynomial~\cite{Sze39} is $(1-x_j^2)\,p_N'(x_j)=\mathsf c\,p_{N-1}(x_j)$ with a number $\mathsf c>0$ that does not depend on $j$. Hence $u_j^2=\lambda_jp_{N-1}(x_j)^2=\sin^2\theta_j/(\mathsf a_N\mathsf c)$. The sign of $u_j$ is $(-1)^j$, because the zeros of $p_{N-1}$ and $p_N$ interlace. So the ratios in \cref{eq:Eraw} are $u_i/u_j=(-1)^{i-j}\sin\theta_i/\sin\theta_j$. We insert them and $\dot x_j=-\sin\theta_j\,\dot\theta_j$, and we obtain
\begin{equation*}
(\Gnode)_{ij}=-(-1)^{i-j}\,\frac{\dot\theta_i\sin\theta_j+\dot\theta_j\sin\theta_i}{4\sin\frac{\theta_i+\theta_j}2\,\sin\frac{\theta_i-\theta_j}2} .
\end{equation*}
With $\sin(x\pm y)=\sin x\cos y\pm\cos x\sin y$ for $x=\frac{\theta_i+\theta_j}2$ and $y=\frac{\theta_i-\theta_j}2$, this is \cref{eq:Gnode}. We prove \cref{eq:Gdeg} in \cref{prop:closedform}.

\emph{Conclusion.} On each smooth piece of the path, $V$ solves $\dot Y=\Gdeg Y+Y\Gnode$, and so does $\Udeg\,\mathsf C\,\Unode$. The two solutions agree at $s=0$, and the solution of this linear equation is unique. Finally, $\Udeg$ and $\Unode$ are orthogonal, because the generators are antisymmetric.
\end{proof}

The derivatives of the classical polynomials with respect to a parameter are known~\cite{Fro94,Szm09}. For the orthonormal polynomials, we give a short proof.

\begin{proposition}[Generator of the degree flow]\label{prop:closedform}
For $k>l\ge0$, the entries $G^\infty_{kl}$ are given by \cref{eq:Gdeg}.
\end{proposition}

\begin{proof}
It is enough to consider the direction $(\dot\alpha,\dot\beta)=(1,0)$. The polynomials $(-1)^kp_k(-x)$ are orthonormal for the weight with exchanged parameters, and this gives the direction $(0,1)$. By \cref{eq:Ginf}, we need $\langle\dot p_k,p_l\rangle_w$. The polynomials $p_k$ are eigenfunctions of
\begin{equation*}
\mathcal T=-(1-x^2)\,\partial_x^2-\big[\beta-\alpha-(\alpha+\beta+2)\,x\big]\,\partial_x
\end{equation*}
with the eigenvalues $k(k+2\rho)$, and $\mathcal T$ is symmetric with respect to $\langle\cdot,\cdot\rangle_w$. We differentiate $\mathcal Tp_k=k(k+2\rho)\,p_k$ with respect to $\alpha$ and take the inner product with $p_l$. This gives
\begin{equation*}
\langle\dot p_k,p_l\rangle_w=\frac{\langle f,p_l\rangle_w}{(k-l)(k+l+2\rho)},\qquad f=(1+x)\,p_k'-k\,p_k .
\end{equation*}
The degree of $f$ is at most $k-1$. For every polynomial $q$ of degree at most $k-2$, we integrate by parts and find that $\langle f,(1-x)q\rangle_w=\langle p_k',(1-x^2)q\rangle_w=0$. So $f$ is a multiple of the kernel $\sum_{m<k}p_m(x)p_m(1)$, and $\langle f,p_l\rangle_w=\mathsf c_k\,p_l(1)$ with a number $\mathsf c_k$ that does not depend on $l$. We compare the values at $x=1$. The differential equation gives $p_k'(1)=\frac{k(k+2\rho)}{2(\alpha+1)}\,p_k(1)$. With the formula of Christoffel and Darboux, we obtain
\begin{equation*}
f(1)=\frac{k(k+\beta)}{\alpha+1}\,p_k(1),\qquad\sum_{m<k}p_m(1)^2=\frac{2k+2\rho-1}{2(\alpha+1)}\,\mathsf a_k\,p_k(1)\,p_{k-1}(1) .
\end{equation*}
By \cref{eq:hk,eq:akbk}, the quotient of these two numbers is $\mathsf c_k=(2k+2\rho)/p_k(1)$. Since $\frac{2k+2\rho}{(k-l)(k+l+2\rho)}=\frac1{k-l}+\frac1{k+l+2\rho}$, we have proved the claim.
\end{proof}

\subsection{The length of a path}\label{sec:length}

\paragraph{Large parts and remainders.} The entries of both generators decrease only like $1/|i-j|$ away from the diagonal. As in \cref{sec:split}, a Fourier transform removes this part. Let $\mathsf T^+$ and $\mathsf T^-$ be the $N\times N$ matrices with zero diagonal and with the entries
\begin{equation}\label{eq:Tpm}
\mathsf T^+_{ij}=\frac1{2N}\cot\frac{\pi(i-j)}{2N},\qquad\mathsf T^-_{ij}=(-1)^{i-j}\,\mathsf T^+_{ij},\qquad i\ne j .
\end{equation}
Each of them is a corner of a circulant matrix of size $2N$. This matrix is diagonal after a Fourier transform on $n+1$ qubits, and its eigenvalues have a modulus of at most one.\footnote{For $\mathsf T^+$, the eigenvalues are $0$ and $\ii(1-\kappa/N)$ with $1\le\kappa<2N$. This follows from $\sum_{\kappa=1}^{2N-1}\kappa\,\zeta^\kappa=2N/(\zeta-1)$ for every $\zeta\ne1$ with $\zeta^{2N}=1$. The signs in $\mathsf T^-$ shift the list of eigenvalues by $N$ positions.} Let $\omega_j=N\dot\theta_j$ be the velocities of the nodes in units of $1/N$, and let $\Omega=\mathrm{diag}(\omega_j)$. We write
\begin{equation}\label{eq:splitting}
\Gnode=-\tfrac12\big(\Omega\,\mathsf T^-+\mathsf T^-\,\Omega\big)+\Rnode,\qquad\Gdeg=\tfrac\pi2\big(\dot\alpha\,\mathsf T^++\dot\beta\,\mathsf T^-\big)+\Rdeg .
\end{equation}
The large parts have a simple meaning. Up to a factor of $N$, $\mathsf T^-$ is the derivative on a uniform grid~\cite{Tre00}. So in the node flow, the samples move with the velocities of the nodes. In the degree flow, the phase of all waves changes at the same rate
\begin{equation}\label{eq:psi}
\psi(\theta)=\dot\chi-\dot\rho\,\theta=\tfrac12\big[\dot\alpha\,(\pi-\theta)-\dot\beta\,\theta\big].
\end{equation}
The circulant matrix for $\frac\pi2(\dot\alpha\,\mathsf T^++\dot\beta\,\mathsf T^-)$ has the eigenvalues $\pm\ii\,\psi(\pi\kappa/N)$ with $1\le\kappa<N$, and its two other eigenvalues are zero.

\paragraph{Normalizations.} We encode the large parts with one Fourier transform and its inverse. The normalizations are $\max_j|\omega_j|$ and $\frac\pi2\max(|\dot\alpha|,|\dot\beta|)$. We encode the remainders entry by entry. The smallest normalization of such an encoding is the norm of the matrix of the absolute values of the entries, by the theorem of Perron and Frobenius. We denote it by $\absnorm{\Rnode}$ and $\absnorm{\Rdeg}$. The \emph{lengths} of the two flows are
\begin{equation}\label{eq:lengths}
\Inode=\int_0^1\!\Big(\max_j|\omega_j|+\absnorm{\Rnode}\Big)\dd s,\qquad\Ideg=\int_0^1\!\Big(\tfrac\pi2\max\big(|\dot\alpha|,|\dot\beta|\big)+\absnorm{\Rdeg}\Big)\dd s .
\end{equation}
They do not depend on the speed with which we pass through the path.

\paragraph{The number of Fourier transforms.} We implement each flow with a truncated Dyson series~\cite{LW18,KSB19}. We divide a flow of length $I$ into $r$ segments of the length $h=I/r<\ln2$. On each segment, we use the series up to the order $K$ and one step of oblivious amplitude amplification, and the error is at most $\mathsf t+2\mathsf t^2$ with $\mathsf t=\sum_{l>K}h^l/l!$. A segment contains $3K$ block encodings with two Fourier transforms each. So with $r_1$ segments and the order $K_1$ for the node flow, and with $r_2$ segments and the order $K_2$ for the degree flow, there are
\begin{equation}\label{eq:pathcount}
6\,(K_1r_1+K_2r_2)+1
\end{equation}
Fourier transforms, where the last one belongs to the cosine transform. We choose the four integers such that this number is smallest and the sum of all errors is at most $\eps$. All four integers are at least one, so there are always at least $13$ Fourier transforms.

\subsection{A lower bound for every path}

For $a>-1$, let $z_0(a)<z_1(a)<\dots$ be the positive zeros of the Bessel function $J_a$, and let $z_i'(a)$ be their derivatives with respect to $a$. We need the following functions.
\begin{itemize}[leftmargin=1.5em,topsep=2pt,itemsep=1pt]
\item $\mathsf v(a)=\max\big(\frac\pi2,z_0'(a)\big)$.
\item $\mathsf h(a)$ is the norm of the infinite matrix with zero diagonal and with the entries
\begin{equation}\label{eq:corner}
\frac12\,\bigg|\big(z_i'+z_j'\big)\Big[\frac1{\pi(i-j)}-\frac1{z_i-z_j}\Big]+\frac{z_i'-z_j'}{z_i+z_j}\bigg|,\qquad i\ne j .
\end{equation}
\item $\mathsf h_0$ is the norm of the integral operator on $L^2(0,\pi)$ with the kernel $\frac1{8\pi}\,|\theta-\theta'|\,\big|\cot\frac{\theta+\theta'}2\big|$. Numerically, $\mathsf h_0=0.0738$.
\item $\displaystyle\Phi_a(x)=\frac{2x^{a+1/2}-1-x}{1-x^2}$ for $0<x<1$, and $\displaystyle\mathsf s(a)=\int_0^1|\Phi_a(x)|\,\frac{\dd x}{\sqrt x}$.
\end{itemize}

\begin{proposition}[Length of every path]\label{prop:paths}
For every path, the following holds.
\begin{enumerate}[label=(\alph*),leftmargin=2em,topsep=2pt,itemsep=2pt]
\item $\displaystyle\liminf_{N\to\infty}\int_0^1\|\Gnode\|\,\dd s$ and $\displaystyle\liminf_{N\to\infty}\int_0^1\|\Gdeg\|\,\dd s$ are at least $\frac\pi2\max\big(|\alpha+\frac12|,|\beta+\frac12|\big)$.
\item $\displaystyle\liminf_{N\to\infty}\Inode\ge\Inode^\infty$ and $\displaystyle\liminf_{N\to\infty}\Ideg\ge\Ideg^\infty$ with
\begin{align}
\Inode^\infty&=\int_0^1\Big[\max\big(|\dot\alpha|\,\mathsf v(\alpha),|\dot\beta|\,\mathsf v(\beta)\big)+\max\big(|\dot\alpha|\,\mathsf h(\alpha),|\dot\beta|\,\mathsf h(\beta),\mathsf h_0\,|\dot\alpha+\dot\beta|\big)\Big]\dd s,\label{eq:nodelength}\\
\Ideg^\infty&=\int_0^1\left[\frac\pi2\max\big(|\dot\alpha|,|\dot\beta|\big)+\int_0^1\max\big(|\dot\alpha\,\Phi_\alpha(x)|,|\dot\beta\,\Phi_\beta(x)|\big)\,\frac{\dd x}{\sqrt x}\right]\dd s .\label{eq:degreelength}
\end{align}
\item For a function $\mathsf g$, let $\mathsf g^*(a)=\big|\int_{-1/2}^a\mathsf g(a')\,\dd a'\big|$. For the target $(\alpha,\beta)$,
\begin{equation}\label{eq:everypath}
\begin{aligned}
\Inode^\infty&\ge\max\big(\mathsf v^*(\alpha),\mathsf v^*(\beta)\big)+\max\big(\mathsf h^*(\alpha),\mathsf h^*(\beta),\mathsf h_0\,|\alpha+\beta+1|\big),\\
\Ideg^\infty&\ge\tfrac\pi2\max\big(|\alpha+\tfrac12|,|\beta+\tfrac12|\big)+\max\big(\mathsf s^*(\alpha),\mathsf s^*(\beta)\big) .
\end{aligned}
\end{equation}
\end{enumerate}
\end{proposition}

By part (a), the normalization of \emph{every} block encoding of the generators has an integral of at least $\frac\pi2\max(|\alpha+\frac12|,|\beta+\frac12|)$, because a normalization is never smaller than the norm. Part (c) is a sharper statement for the encodings that we use here.

\begin{proof}
We consider a point $s$ at which the path is differentiable, and we determine the limits of the normalizations for $N\to\infty$. The proof of (a) and (b) then follows from Fatou's lemma.

\emph{Velocities in the interior.} Let $\theta$ be close to a compact subset of $(0,\pi)$. The proof of \cref{lem:F} also works for complex parameters near $(\alpha,\beta)$, because the arguments of $B_\mp$ are bounded. So $F_N(\theta)\to1$, uniformly for complex $\theta$ and for complex parameters. Hence all derivatives of $\arg F_N$ converge to zero. We differentiate \cref{eq:node} with respect to $s$, and we find that $\omega_j\to\psi(\theta)$ if $\theta_j\to\theta\in(0,\pi)$.

\emph{The nodes at the end.} By \cref{eq:series} with $k=N$, the function $P_N(\cos\frac yN)/P_N(1)$ converges to $\Gamma(\alpha+1)(\frac y2)^{-\alpha}J_\alpha(y)$, uniformly for complex $y$ in compact sets and for complex parameters near $(\alpha,\beta)$. So for a fixed label $i$, $N\theta_i\to z_i(\alpha)$ and $\omega_i\to\dot\alpha\,z_i'(\alpha)$. By reflection, $N(\pi-\theta_{N-1-i})\to z_i(\beta)$ and $\omega_{N-1-i}\to-\dot\beta\,z_i'(\beta)$. Since $|\psi(\theta)|$ is close to $\frac\pi2|\dot\alpha|$ for small $\theta$ and close to $\frac\pi2|\dot\beta|$ for $\theta$ near $\pi$, the limit of $\max_j|\omega_j|$ is at least the first term in \cref{eq:nodelength}.

\emph{The remainder of the node flow.} From \cref{eq:Gnode,eq:Tpm,eq:splitting}, we obtain
\begin{equation}\label{eq:Rnode}
(\Rnode)_{ij}=-\frac{(-1)^{i-j}}{4N}\Big[(\omega_i+\omega_j)\Big(\cot\frac{\theta_i-\theta_j}2-\cot\frac{\pi(i-j)}{2N}\Big)+(\omega_j-\omega_i)\cot\frac{\theta_i+\theta_j}2\Big].
\end{equation}
For fixed labels $i$ and $j$, the absolute value converges to $|\dot\alpha|$ times \cref{eq:corner} with $a=\alpha$. The norm of a matrix with nonnegative entries is at least the norm of each of its corners. So the limit of $\absnorm{\Rnode}$ is at least $|\dot\alpha|\,\mathsf h(\alpha)$, and by reflection, it is at least $|\dot\beta|\,\mathsf h(\beta)$. Now let $\theta_i\to\theta$ and $\theta_j\to\theta'$ with $\theta\ne\theta'$ in $(0,\pi)$. The first difference in \cref{eq:Rnode} converges to zero, and $\omega_j-\omega_i\to\dot\rho\,(\theta-\theta')$. So $4N|(\Rnode)_{ij}|$ converges to $|\dot\rho|\,|\theta-\theta'|\,|\cot\frac{\theta+\theta'}2|$. The neighbouring angles have the distance $\frac\pi N(1+o(1))$, and $\dot\rho=\frac12(\dot\alpha+\dot\beta)$. We test the matrix with the values of a continuous nonnegative function on $(0,\pi)$, and we omit the entries with small $|\theta_i-\theta_j|$. This gives the lower bound $\mathsf h_0\,|\dot\alpha+\dot\beta|$.

\emph{The remainder of the degree flow.} We fix a number $t>0$ and consider degrees $k>l$ between $P$ and $Pe^t$, where $P\to\infty$ and $N/P\to\infty$. Let $x=l/k$. By \cref{eq:hk} and Stirling's formula, $p_l(1)/p_k(1)=x^{\alpha+1/2}\big(1+o(1-x)\big)$. Moreover, $\frac1{k+l+2\rho}=\frac{1+o(1)}{k(1+x)}$ and $\frac1{k-l}-\frac\pi{2N}\cot\frac{\pi(k-l)}{2N}=o(\frac1k)$. We insert this into \cref{eq:Gdeg,eq:splitting} and find that
\begin{equation*}
2k\,(\Rdeg)_{kl}=\dot\alpha\,\Phi_\alpha(x)+(-1)^{k-l}\,\dot\beta\,\Phi_\beta(x)+o(1),
\end{equation*}
uniformly for these degrees. For two real numbers $y,y'$, the mean of $|y+y'|$ and $|y-y'|$ is $\max(|y|,|y'|)$. So when we average over the parity of $l$, the absolute value of the entry is $\frac1{2k}\Phi(x)$ with $\Phi=\max(|\dot\alpha\,\Phi_\alpha|,|\dot\beta\,\Phi_\beta|)$, up to an error of $o(\frac1k)$. We now use the vector with the entries $k^{-1/2}$ for the degrees between $P$ and $Pe^t$. Its squared norm is $t+o(1)$, and the expectation value of the matrix with the entries $|(\Rdeg)_{kl}|$ is
\begin{equation*}
\frac2t\sum_{k>l}\frac{\Phi(l/k)}{2k\sqrt{kl}}+o(1)=\frac1t\int_0^t\int_{e^{-y}}^1\Phi(x)\,\frac{\dd x}{\sqrt x}\,\dd y+o(1) .
\end{equation*}
This is a lower bound for $\absnorm{\Rdeg}$. When $t\to\infty$, the right side tends to the inner integral in \cref{eq:degreelength}. So we have proved (b).

\emph{The norms.} For (a), we consider a block of $W$ neighbouring labels, where $W$ is fixed. If the nodes of this block converge to an angle $\theta\in(0,\pi)$, then $(\Gnode)_{ij}\to-(-1)^{i-j}\psi(\theta)/(\pi(i-j))$ by \cref{eq:Gnode}. If the degrees of the block tend to infinity, then $(\Gdeg)_{kl}\to\frac12[\dot\alpha+(-1)^{k-l}\dot\beta]/(k-l)$ by \cref{eq:Gdeg}. The limits are Toeplitz matrices. For $W\to\infty$, their norms converge to the maximum of the modulus of the Fourier series $\sum_q\mathsf g_qe^{\ii qx}$ of their entries. With $\sum_{q\ge1}\frac{\sin qx}q=\frac{\pi-x}2$ for $0<x<2\pi$, we find that this maximum is $|\psi(\theta)|$ for the first matrix and $\sup_x|\psi(x)|=\frac\pi2\max(|\dot\alpha|,|\dot\beta|)$ for the second one. For the first matrix, we let $\theta\to0$ or $\theta\to\pi$ and obtain the same number. The integral of $\max(|\dot\alpha|,|\dot\beta|)$ over the path is at least $\max(|\alpha+\frac12|,|\beta+\frac12|)$, and we have proved (a).

\emph{The integrals.} For every function $\mathsf g\ge0$, $\int_0^1|\dot\alpha|\,\mathsf g(\alpha(s))\,\dd s\ge\mathsf g^*(\alpha)$ with the target $\alpha$ on the right side. Moreover, the integral of a maximum is at least the maximum of the integrals. We use this for $\mathsf v$, $\mathsf h$ and $\mathsf s$, and for $|\dot\alpha+\dot\beta|$. So we have proved (c).
\end{proof}

\paragraph{Explicit values.} For $a\le-\frac12$, we have $\mathsf v^*(a)=\frac\pi2-z_0(a)$, because the first node is the fastest one. For $a\ge0$, $\mathsf v^*(a)=\frac\pi2(a+\frac12)+0.0497$. If $a\ge0$ or $a\le-\frac12$, then $\Phi_a$ does not change its sign, and the formula $\int_0^1\frac{x^{y-1}-x^{y'-1}}{1-x^2}\,\dd x=\frac12\big[\digamma(\frac{y'}2)-\digamma(\frac y2)\big]$ with the digamma function $\digamma$ gives
\begin{equation*}
\mathsf s(a)=\Big|\digamma\Big(\frac{1+a}2\Big)+\mathsf c_1\Big|,\qquad\mathsf c_1=\gamma_{\mathrm E}+3\ln2=2.6567,
\end{equation*}
where $\gamma_{\mathrm E}$ is Euler's constant. Therefore,
\begin{equation*}
\begin{aligned}
\mathsf s^*(a)&=2\ln\frac{\Gamma(\frac{1+a}2)}{\Gamma(\frac14)}+\mathsf c_1\Big(a+\frac12\Big)&&\text{for }a\le-\tfrac12,\\
\mathsf s^*(a)&=2\ln\frac{\Gamma(\frac{1+a}2)}{\sqrt\pi}+\mathsf c_1\,a+0.3373&&\text{for }a\ge0 .
\end{aligned}
\end{equation*}
So the length grows like $a\ln a$ for a large parameter $a$, and like $2\ln\frac1{1+a}$ if a parameter $a$ approaches $-1$.

\subsection{The best path}\label{sec:bestpath}

In \cref{eq:everypath}, only the larger one of two numbers matters in most terms. So the parameter that is farther away from $-\frac12$ determines the length, and we can move the other one at the same time without an additional cost. We now use this observation to find the best path.

\paragraph{Both parameters on the same side of $-\frac12$.} We first follow the diagonal $\alpha=\beta$ until one of the parameters has its final value. After that, we change only the other parameter. On the first piece, the two entries of each maximum in \cref{eq:nodelength,eq:degreelength} that belong to $\alpha$ and $\beta$ are equal. On the second piece, one of them is zero. Therefore, this path attains the lower bound for $\Ideg^\infty$ and for the first term of $\Inode^\infty$ in \cref{eq:everypath}. The second term of $\Inode^\infty$ is the smallest one. For $-\frac12\le a\le3$, we find numerically that $\mathsf h(a)<\mathsf h_0$. So if both parameters lie between $-\frac12$ and $3$, then the second term is $\mathsf h_0\,|\dot\alpha+\dot\beta|$ on the whole path, and the path attains the bound for this term as well. In this case, no path is shorter. For the other targets on the same side, only the smallest term can lie above the bound. For example, at $(5,0)$, the sum of both lengths is $31.648$, while the bound is $31.633$. There, the straight line is even a little shorter, with a sum of $31.645$. If $\alpha=\beta$, then the path is the straight line.

\paragraph{One parameter on each side.} Suppose that $\alpha<-\frac12<\beta\le\frac12$ and $|\beta+\frac12|\le|\alpha+\frac12|$. Then the straight line attains the lower bound for $\Ideg^\infty$. The reason is that $\Phi_a(x)\ge\frac1{1+x}$ for $a\le-\frac12$ and $|\Phi_a(x)|\le\frac1{1+x}$ for $-\frac12\le a\le\frac12$. So $|\dot\alpha\,\Phi_\alpha|\ge|\dot\beta\,\Phi_\beta|$ on the whole line. In the other cases, we do not know the best path, but from the lower bound, we see how much we can gain at most.

\paragraph{The straight line.} We compute $\Inode^\infty$ and $\Ideg^\infty$ for the straight line in the plane of $\alpha$ and $\beta$, and we compare the sum with the sum of the lower bounds in \cref{eq:everypath}. For the seven targets in \cref{tab:paths}, the straight line is longer than the bound by at most $1.1\%$. We then compute the number \cref{eq:pathcount} from the lengths of the straight line, and we compute it again from the lower bounds. The two results are equal for all seven targets and for $\eps=10^{-3}$, $10^{-6}$ and $10^{-9}$. So in the limit of many qubits, we cannot save Fourier transforms in our circuits if we choose another path to one of these targets. We also consider a grid of $561$ targets with $-0.98\le\beta\le\alpha\le5$. The straight line is longer than the bound by $0.11\%$ in the median. If both parameters are on the same side of $-\frac12$, then the largest value is $1.4\%$. If they are on different sides, then the median is $2.1\%$, and the largest value is $22\%$ at $(2.4,-0.98)$. For $\eps=10^{-3}$, the number of Fourier transforms on the straight line is at most $1.23$ times the number that follows from the lower bounds. For $448$ of the $561$ targets, the two numbers are equal.

We also compare the lower bounds with the single step for these $561$ targets. For the single step, we take the smallest odd $M\ge3$ that is enough for $\Lambda_N$ at $20$ qubits and for $\Lambda_\infty$. For $\eps=10^{-3}$, the lower bound for our circuits along a path is between $12.3$ and $119$ times as large as this number, and the median is $86$.

All these numbers belong to the limit of many qubits. In \cref{prop:paths}(b), we prove that the lengths are not smaller than $\Inode^\infty$ and $\Ideg^\infty$ in this limit, but we do not prove that they approach these two numbers. In \cref{sec:finite}, we check this numerically for the straight line.

\begin{remark}[Other starting points]\label{rem:start}
At $(\frac12,\frac12)$, $(\frac12,-\frac12)$ and $(-\frac12,\frac12)$, the polynomials are trigonometric functions, too. However, the nodes at these points belong to uniform grids with $2N+2$ or $2N+1$ points on the circle. So for a path that starts there, we would need a Fourier transform of a size that is not a power of two. The bounds in \cref{eq:everypath} hold for such a path as well, if we take the integrals from the new starting point $(\alpha_0,\beta_0)$ to the target and replace the first term of $\Ideg^\infty$ by $\frac\pi2\max(|\alpha-\alpha_0|,|\beta-\beta_0|)$. Our circuits still contain at least $13$ Fourier transforms.
\end{remark}

\section{Numerical methods and further checks}\label{app:numerics}

In this appendix, we describe how we obtained the numbers in \cref{sec:factor,sec:path,sec:numerics}, and we report further checks. We ran all computations in Python with NumPy and SciPy in double precision, and we used mpmath where we state a number of digits.

\subsection{Methods}\label{sec:methods}

\paragraph{The exact transform.} The columns of $V$ are the unit eigenvectors of the Jacobi matrix, whose entries are the coefficients of the recurrence for the orthonormal polynomials~\cite{GW69}. We compute them with a routine for symmetric tridiagonal matrices, and we choose the signs such that the first row is positive. None of our formulas enters this calculation, so we can use it to test them.

\paragraph{The signal and the nodes (\cref{fig:signal,fig:remainder}).} We compute the average in \cref{eq:average} with the trapezoidal rule in the variable $\sqrt{\nu_k}\,v$. We solve \cref{eq:node} with Newton's method and the slope in \cref{eq:slope}. For the right half of the labels, we exchange the parameters and use the reflection. For large $N$, the displacements $\delta_j$ are small. We then add the values of $A$ at $v$ and at $-v$ before we take the average, so that the displacements keep their relative accuracy.

\paragraph{The normalization (\cref{tab:factor,fig:factor}).} We describe the method in \cref{sec:compute}. For $3$ to $10$ qubits, we use the exact matrices. For more qubits, we compute the entries from the tables and the two series of \cref{app:entries}, and we use classes of labels. For the map in \cref{fig:factor}b, we use $33$ values of each parameter between $-0.98$ and $5$. We divide each dyadic block into three intervals and take six labels from each class. The normalization does not change when we exchange the two parameters, so we compute it only for the $561$ targets with $\beta\le\alpha$. For the integral in \cref{eq:limitfactor}, we use Gauss--Legendre rules up to $y=4\times10^4$. Beyond this point, we use the leading term of $f_a(y)$ for large $y$.

\paragraph{All approximations at once (\cref{fig:tests}a).} We first compute the best phase encoding and the best weights for the exact matrices, and the smallest possible number $M$ for this size. In these tests, $M$ lies between $3$ and $11$. Then we replace all numbers in the circuit by approximations. They depend only on the parameters, on $n$ and on $\eps$, and we list their precision in \cref{tab:settings}.
\begin{itemize}[leftmargin=1.5em,topsep=2pt,itemsep=1pt]
\item \emph{Tables.} We store polynomials for $\delta_j$ and $\log|F_N(\theta_j)|$ as functions of the label, and for $\log g_k$ and $\log f_k$ as functions of the degree. We need them for both orders of the parameters. If a dyadic block contains only a few labels, then we store the values themselves. For $N\le512$, all labels belong to blocks of the tables, so the tables in these tests still grow with $n$.
\item \emph{Series.} We use the power series in \cref{eq:series} if $\nu_k\theta_j\le T$, and otherwise the series in \cref{eq:asymptotic}. For the first $\big\lfloor24+\frac12\big(1+\max(|\alpha|,|\beta|)\big)\ln\frac1\eps\big\rfloor$ degrees, we always use the power series. Its terms have different signs and can be much larger than their sum, so we add them with a higher precision.
\item \emph{Rounding.} We round the numbers in the tables, the vectors $X(k)$ and $Y(j)$, and the entries $R'_{k,\sigma i}$ to the number of bits in \cref{tab:settings}. We also use only this number of leading bits of the labels. These are numbers with a fixed binary point. The entries of $R'$ are only of the size $1/\sqrt N$, so the number of bits increases with $n$. The weights $P$ and $Q$ cancel in the encoded matrix, and we do not approximate them.
\end{itemize}
We multiply the matrices of all steps and obtain the block of one use. The amplification in \cref{eq:amplify} replaces each singular value $\sin\varphi$ of this block by $\sin M\varphi$. In this way, we compute the matrix that the complete circuit implements, and we compare it with the exact transform in operator norm.

\begin{table}[t]
\centering
\small
\caption{\textbf{Precision in the tests with all approximations.} The first five rows are simple functions of $\ln\frac1\eps$. In the last row, we count all stored numbers for the two orders of the parameters.}
\label{tab:settings}
\begin{tabular}{@{}lccc@{}}
\toprule
 & $\eps=10^{-3}$ & $10^{-6}$ & $10^{-9}$\\
\midrule
Boundary $T$ between the two series & 13.2 & 18.4 & 23.5\\
Terms of the power series & 64 & 88 & 112\\
Terms of the series for large products & 10 & 17 & 23\\
Degree of the polynomials in the tables & 8 & 12 & 17\\
Bits after the binary point & $n+11$ & $n+21$ & $n+31$\\
Numbers in all tables for $n=5$, $7$ and $9$ & 164, 308, 452 & 180, 388, 596 & 192, 472, 760\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Truncated Fourier transforms (\cref{fig:tests}b).} In this test, all other numbers are exact. For $N=512$, the Fourier transform acts on $10$ qubits. We keep the controlled phases $2\pi/2^r$ with $r\le r_0$, and we choose $r_0$ between $3$ and $10$. For $r_0=10$, the Fourier transform is exact. For the other values and for all seven targets, the error of the complete circuit is at most $1.035$ times the error of one use.

\paragraph{All qubits.} We store the state as an array with one axis for each register. There are three single qubits for the branch, for the entry of $R'$ and for the last rotation in step~7 of Algorithm~1. There is a small register for $s$ and for the index $c$ of the phase encoding, and there are two registers for labels. We use all basis states as inputs for $8$ and $16$ nodes, and six random orthonormal states for $32$ nodes. We apply the Fourier transform gate by gate. The preparations and the rotations that depend on a label are exact matrices. So we test the structure of the circuit, but not the reversible computation of the entries.

\paragraph{The lengths of paths (\cref{tab:paths,fig:paths}).} We compute the zeros $z_i(a)$ with Newton's method. For their derivatives, we use the formula $z_i'(a)=2z_i\int_0^\infty K_0(2z_i\sinh t)\,e^{-2at}\,\dd t$ with the modified Bessel function $K_0$~\cite[p.~508]{Wat44}. For $\mathsf h(a)$, we use the first $600$ zeros. We compute $\mathsf v(a)$ and $\mathsf h(a)$ at $70$ values of $a$, and we interpolate them with splines in the variable $\ln(1+a)$. For the integrals over the path, we use Gauss--Legendre rules with $60$ points that are dense near the target. To find the smallest number \cref{eq:pathcount}, we try all orders and the seven smallest possible numbers of segments for each flow.

\subsection{The straight line for finite sizes}\label{sec:finite}

For \cref{tab:paths}, we use the numbers $\Inode^\infty$ and $\Ideg^\infty$. In \cref{prop:paths}(b), we prove that the lengths are not smaller than these numbers in the limit of many qubits. For a finite number of qubits, they can be smaller. We now compute the lengths of the straight line for finite sizes. For $4$ to $12$ qubits, we use the complete matrices of the two generators. We obtain the velocities of the nodes from the differences of the angles for neighbouring parameters. For $20$, $40$ and $60$ qubits, we use classes of labels. We divide each dyadic block into at most $16$ intervals for the degrees and into at most $32$ intervals for the nodes, and we separate the even and the odd labels in each interval. For the nodes, four intervals are enough in the blocks that are far away both from the ends and from the middle. The entries of a remainder that belong to the same two classes have almost the same size, so we compute only one of them. For $12$ qubits and the targets $(2.3,1.1)$ and $(5,5)$, the norm of $|\Rnode|$ for the classes is at most $0.3\%$ larger than for the complete matrix. We integrate over the path with $24$ points.

\begin{table}[t]
\centering
\small
\caption{\textbf{The straight line for finite sizes.} We show the length, which is the sum over the two flows, and the number of Fourier transforms for an error of $10^{-3}$. The limits are the numbers in \cref{tab:paths}.}
\label{tab:finite}
\begin{tabular}{@{}lcccrrr@{}}
\toprule
 & \multicolumn{3}{c}{Length} & \multicolumn{3}{c}{Fourier transforms}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
Target $(\alpha,\beta)$ & 10 qubits & 60 qubits & limit & 10 qubits & 60 qubits & limit\\
\midrule
$(0,0)$ & 1.95 & 2.02 & 2.03 & 109 & 109 & 109\\
$(0.7,-0.6)$ & 4.79 & 5.14 & 5.17 & 241 & 241 & 241\\
$(2.3,1.1)$ & 12.66 & 14.20 & 14.29 & 673 & 745 & 745\\
$(5,5)$ & 27.62 & 31.79 & 32.00 & 1477 & 1693 & 1693\\
$(-0.9,-0.5)$ & 2.79 & 3.66 & 3.89 & 139 & 181 & 199\\
$(-0.9,0)$ & 2.97 & 3.86 & 4.08 & 139 & 199 & 199\\
$(-0.99,0)$ & 4.35 & 6.66 & 8.94 & 223 & 331 & 469\\
\bottomrule
\end{tabular}
\end{table}

In \cref{tab:finite}, we show the results. For all seven targets, the length increases with the number of qubits and approaches the limit from below. Most of the difference comes from the remainder of the degree flow. Many dyadic blocks contribute to its norm, so the limit is reached slowly. The difference is largest for parameters close to $-1$. For all sizes and for the three errors in \cref{tab:paths}, the number of Fourier transforms is never larger than in the limit. For $10$ qubits and an error of $10^{-3}$, the straight line still has at least $27$ times as many Fourier transforms as the single step for the same size.

\subsection{Checks of the formulas}\label{sec:checks}

In \cref{tab:checks}, we compare the formulas of this manuscript, as they are printed, with independent calculations. We use nine pairs of parameters, namely the seven targets and the pairs $(4,-0.8)$ and $(-0.7,1.5)$. If a formula contains an angle, then we use four angles between $0.05$ and $2.9$. For the formulas of \cref{app:signal,app:bounds} and for the closed forms, we calculate with at least $30$ digits. In all other rows, the precision of the computer determines the difference, unless we compare with a limit.

\begin{table}[t]
\centering
\small
\caption{\textbf{Checks of the formulas.} In each row, we compare one or several formulas with an independent calculation, and we show the largest relative difference. In the row for the nodes, we show the largest difference in units of the distance between neighbouring nodes. In the rows with ``limit'', we show the largest difference between a number for a finite size and its limit.}
\label{tab:checks}
\begin{tabular}{@{}llr@{}}
\toprule
Formula & Compared with & Difference\\
\midrule
\multicolumn{3}{@{}l}{\emph{Signal and nodes}}\\
\cref{eq:hk,eq:akbk} & moments of the weight, $k\le8$ & $1.1\times10^{-47}$\\
\cref{eq:C1} & integral in \cref{eq:qdef}, $k\le10$ & $6.7\times10^{-29}$\\
\cref{eq:C2,eq:signal} & hypergeometric function, $k\le40$ & $1.8\times10^{-23}$\\
\cref{thm:signal}(a), \cref{eq:hyper} & recurrence for the polynomials, $k\le200$ & $9.5\times10^{-22}$\\
\cref{eq:wronskian,eq:slope} & numerical derivatives, $k\le40$ & $1.1\times10^{-21}$\\
\cref{eq:reflect,eq:average,eq:gk} & numerical integrals, $k\le100$ & $2.3\times10^{-27}$\\
Nodes, \cref{eq:node} & zeros of $p_N$ from the recurrence, $N\le1024$ & $3.4\times10^{-24}$\\
Weights, \cref{eq:weights} & weights from the recurrence, $N\le1024$ & $2.3\times10^{-23}$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Remainder and entries}}\\
\cref{eq:phase,eq:reflectV} & exact transform, $N=64$ & $1.7\times10^{-13}$\\
\cref{eq:series} & recurrence for the polynomials, $k\le40$ & $1.7\times10^{-27}$\\
\cref{lem:bessel} (limit) & Bessel functions, $k=2^{20}$, $N=2^{40}$ & $1.8\times10^{-5}$\\
\cref{eq:entry} & exact transform, $N=16$ & $3.8\times10^{-14}$\\
\cref{eq:recurrence} & numerical derivatives, $m\le5$ & $3.0\times10^{-30}$\\
\cref{eq:asymptotic} with $16$ terms & integral in \cref{eq:Fk}, $k=400$ & $5.4\times10^{-24}$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Circuit}}\\
\cref{lem:cossin} & product of the matrices, $N\le64$ & $4.3\times10^{-15}$\\
\cref{eq:Lsum,eq:taylor,eq:Rprime} & \cref{eq:main} and exact transform, $N\le512$ & $3.1\times10^{-13}$\\
\cref{eq:amplify,eq:addphase} & random matrices of size $8$ & $4.2\times10^{-15}$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Paths}}\\
\cref{thm:product,eq:Gdeg,eq:Gnode} & derivative of the eigenvectors, $N=32$ & $2.7\times10^{-13}$\\
\cref{eq:Eraw,eq:Rnode} & \cref{eq:Gnode}, $N=32$ & $8.9\times10^{-14}$\\
\cref{eq:Tpm,eq:psi} & discrete Fourier transform, $N\le64$ & $3.9\times10^{-15}$\\
\cref{eq:corner} (limit) & nodes for $N\le2048$, extrapolated & $2.8\times10^{-7}$\\
Entries of $\Rdeg$ (limit) & \cref{eq:Gdeg,eq:splitting}, $k=2^{24}$, $N=2^{50}$ & $5.0\times10^{-7}$\\
Closed form of $\mathsf s(a)$ & numerical integral & $1.4\times10^{-17}$\\
\bottomrule
\end{tabular}
\end{table}

For the derivative of the eigenvectors in \cref{thm:product}, we use perturbation theory for the Jacobi matrix. We also test the inequalities in two lemmas. In \cref{lem:profile}, we use the smallest constant $C_R$ for $N=64$ and $N=512$. The entries then reach at most $0.59$ of their bound, and the sums reach at most $0.75$ of their bound. In \cref{lem:amplify}, we use random orthogonal matrices and errors $\xi$ up to $\frac14$. The error of the complete circuit is then at most $0.41$ times the bound $2\xi+2.1\,\xi^2$.

\subsection{The simplest choices in Algorithm~1}\label{sec:simple}

In the proof of \cref{thm:main}, we use the Taylor series in \cref{eq:taylor} for the phase and the profile in \cref{eq:profile} for the remainder. In \cref{tab:simple}, we show the resulting numbers of Fourier transforms for $10$ qubits. For the profile, we try the exponents $\gamma=0.05,0.1,\dots,1$, and we use the smallest possible constant for the exact remainder. If both parameters are at most zero, then these choices are not much worse than the best ones. For large parameters, the shift of the phase is large, and the Taylor series is not useful.

\begin{table}[t]
\centering
\small
\caption{\textbf{Simple choices and the best ones.} We show the normalizations of the two branches for $10$ qubits when we use the Taylor series and the profile in \cref{eq:profile}. In the last two columns, we show the number $M$ for these choices and the number from \cref{tab:factor}.}
\label{tab:simple}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & \multicolumn{2}{c}{Normalization} & \multicolumn{2}{c}{Fourier transforms}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Target $(\alpha,\beta)$ & Taylor series & profile & simple choices & best choices\\
\midrule
$(0,0)$ & 2.19 & 2.93 & 9 & 3\\
$(0.7,-0.6)$ & 6.57 & 3.69 & 17 & 5\\
$(2.3,1.1)$ & 80.27 & 10.47 & 143 & 9\\
$(5,5)$ & 5350 & 38.93 & 8465 & 15\\
$(-0.9,-0.5)$ & 1.87 & 5.83 & 13 & 5\\
$(-0.9,0)$ & 2.19 & 6.29 & 15 & 7\\
$(-0.99,0)$ & 2.19 & 11.56 & 23 & 7\\
\bottomrule
\end{tabular}
\end{table}

\end{document}